\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Fisher Monotonicity Without a Computer and Instant Smoothing for 3D Boltzmann Gases},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\E}{\mathbb{E}}

\newcommand{\dd}{\,\mathrm{d}}

\title[Fisher Monotonicity Without a Computer and Instant Smoothing]{Fisher Monotonicity Without a Computer and Instant Smoothing for 3D Boltzmann Gases}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25855913}{January 1, 2027, 02:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JXZWH.NQBKV}{mathpreprints.org/JXZWH.NQBKV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We advance the Fisher-information theory of Imbert, Silvestre, and Villani for the three-dimensional spatially homogeneous Boltzmann and Landau equations in three directions, completely analytically and with constructive constants. First, for every physical repulsive inverse-power-law potential $V(r)\propto r^{-(q-1)}$ ($q>2$, $\gamma_q=(q-5)/(q-1)$, $s=1/(q-1)$), we prove an explicit two-sided comparison $c_1(p)\,b_{\mathrm{pow},s}\le b_{\mathrm{col},q}\le C_2(p)\,b_{\mathrm{pow},s}$ ($p=q-1$, under the standard turning-point time-scale normalization) against the heat-subordinated kernel $b_{\mathrm{pow},s}(\cos\theta)=(\sin(\theta/2))^{-2-2s}$, certifying $\Lambda_{b_{\mathrm{col},q}}\ge \frac{25}{24}\frac{\gamma_q^2}{4}>\frac{\gamma_q^2}{4}$ uniformly on $q\in(2,7/3]$ and eliminating the three-dimensional numerical verifications of Imbert--Silvestre--Villani and Tabary (including Tabary's unsymmetrized cutoff bridge). Second, Riccati heat subordination on the unit sphere $\mathbb{S}^2$ yields the superlinear spherical Fisher dissipation bound $\mathcal{K}_{b_{\mathrm{pow},s}}(f)\ge c_s^{\mathrm{sup}} M^{-\theta} I_{\mathbb{S}^2}(f)^{1+\theta}$ for every smooth strictly positive even density $f$ on $\mathbb{S}^2$ with mass $M$ and every $\theta\in(0,s]$, with a $\theta$-independent explicit constant (sharp at $\theta=s$; impossible for bounded cutoff kernels). Third, an exact orthogonal covariance decomposition gives the zero-additive-constant coercivity estimate $\mathcal{D}_{\mathrm{L},0}(f)\ge(3-\lambda_{\max}(\Theta_f))I(f\,|\,M)\ge\frac{2}{\sqrt{3}}\mathrm{e}^{-H(f|M)}I(f\,|\,M)$ and a unified integrated superlinear Fisher dissipation inequality for smooth Schwartz solutions of non-cutoff Boltzmann ($0<s<1$, $-3<\gamma\le 1$) and Landau ($s=1$, $-3\le\gamma\le 1$) whose constants depend only on initial relative entropy $H_0$ and moments (with no $H^k$ or $L^m$ inputs). Combined with self-contained $H_0$-only moment bounds, this yields $I(f_0)$-independent creation-to-decay ($O(1/\log(1+t))$ for Coulomb Landau from five moments; $O(t^{-1/s})$ creation and $O(t^{-(1-s)/s})$ decay for soft Boltzmann), global weak ($H$-)solutions from rough $L^1_{q_0}\cap L\log L$ initial data carrying these quantitative Fisher and $L^3$ bounds without weighted-$L^\infty$ assumptions (Boltzmann $\gamma\in(-3,0]$, including $\gamma+2s\le -2$; Landau $\gamma\in[-3,0]$), and explicit polynomial (from a single finite moment) and stretched-exponential (under a stretched-exponential moment envelope, automatic for soft Landau) relaxation of $I(f_t\,|\,M)$, $\|\sqrt{f_t}-\sqrt{M}\|_{H^1(\mathbb{R}^3)}$, and $\|f_t-M\|_{L^3(\mathbb{R}^3)}$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JXZWH.NQBKV}{mathpreprints.org/JXZWH.NQBKV} and \href{https://github.com/david44hello/paper_boltzmann_landau_fisher_relaxation/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 02:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25855913}{doi:10.5281/zenodo.25855913} (latest \href{https://doi.org/10.5281/zenodo.25855912}{25855912}) \textperiodcentered{} \href{https://github.com/david44hello/paper_boltzmann_landau_fisher_relaxation/tree/v1}{GitHub v1}
\item \textbf{2027-01-01, 03:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25857000}{doi:10.5281/zenodo.25857000} \textperiodcentered{} \href{https://github.com/david44hello/paper_boltzmann_landau_fisher_relaxation/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_boltzmann_landau_fisher_relaxation/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

In their landmark work~\cite{ISV25}, Imbert, Silvestre, and Villani proved that the Fisher information $I(f_t):=\int_{\R^3}|\nabla\log f_t|^2 f_t\dd v$ is monotonically nonincreasing along smooth solutions of the three-dimensional spatially homogeneous Boltzmann equation whenever the kinetic exponent $\gamma\in(-3,1]$ and the angular collision kernel $b$ satisfy the spherical spectral threshold condition $|\gamma|\le 2\sqrt{\Lambda_b}$, building on the Guillen--Silvestre breakthrough~\cite{GS25} for the Landau equation (and Ji's sharpened local $\mathbb{RP}^2$ Bakry--\'Emery bound $\Lambda_{\mathrm{local}}\ge 11/2$, with $\beta=-1$ already giving $5$~\cite{Ji24}). That result, however, left two foundational questions open:
\begin{enumerate}
\item[(Q1)] \emph{Computer-free certification for physical inverse-power-law potentials.} For a physical repulsive inverse-power-law potential $V(r)\propto r^{-(q-1)}$ ($q>2$, giving $\gamma=\frac{q-5}{q-1}\in(-3,1)$ and angular singularity order $s=\frac{1}{q-1}\in(0,1)$), the classical scattering kernel $b_{\mathrm{col},q}(\cos\theta)$ is defined only implicitly via an elliptic-type turning-point integral. In~\cite[\S 1.3, p.~5 (arXiv pagination) \& Appendix~A.2]{ISV25} (as noted in Villani's review~\cite[\S 22]{Vi25}, ``While this is not a purely mathematical proof, the procedure is quite safe'', and subsequently in Tabary's particle propagation-of-chaos theorem~\cite[Remarks~1.3--1.4 \& Appendix~B]{Ta26}), verifying the threshold $|\gamma|\le 2\sqrt{\Lambda_{b_{\mathrm{col},q}}}$ across the very-soft physical range $q\in(2,\frac73]$ relied on numerical computations against an ad-hoc weight function.
\item[(Q2)] \emph{Explicit, smoothness-free superlinear Fisher dissipation, $L^1_{q_0}\cap L\log L$ creation-to-decay, and explicit finite-moment / stretched-exponential $I(f_t\,|\,M)$ relaxation.} While~\cite[Theorem~1.6 \& p.~6 (arXiv pagination)]{ISV25} constructs global classical solutions for $\gamma\in(-3,0]$ from weighted-$L^\infty$ initial data and Villani's review~\cite[\S 23.6 \& \S 24.4]{Vi25} sketches a Fisher-dissipation route yielding $I(f_t\,|\,M)=O(t^{-\infty})$ from all polynomial moments plus smoothness/$H^k$ bounds (as well as instant finiteness of Fisher information for $L^{q_0}$ data with $q_0>d/(d+\gamma+\nu)$ in $-2<\gamma+\nu<0$), and while classical global existence of weak ($H$-)solutions from $L^1_2\cap L\log L$ is already known from Villani~\cite{Vi98} and Carlen--Carvalho--Lu~\cite[Proposition~1.2]{CCL09}, obtaining explicit $\theta$-uniform superlinear dissipation without $H^k$ or $L^m$ inputs, explicit single-moment and stretched-exponential $I(f_t\,|\,M)\to 0$ rates (including $1/\log(1+t)$ from five moments for Coulomb Landau and the regime $\gamma+2s\le -2$ outside the range $-2<\gamma+\nu<0$ of~\cite[Theorem~24.2]{Vi25} and the short-time argument at~\cite[(23.38)]{Vi25}), and global weak solutions from $L^1_{q_0}\cap L\log L$ carrying these quantitative instantaneous Fisher and $L^3$ bounds remained open. For the Landau equation, Ji~\cite{Ji24b} proved a second-order dissipation estimate with negative additive constants yielding a finite-horizon bound $I(f_t)\le C_0(T)(1+t^{-1})$ and global smooth solutions~\cite[Theorem~1.5]{Ji24b} from $f_0\in L^1_{2-\gamma}\cap L\log L$ (and Desvillettes--Golding--Gualdani--Loher~\cite{DGGL24} proved a small-time creation bound $I(f_t)\le C'(1+t^{-9/2})$, stated there as $C't^{-9/2}$, for Coulomb Landau from $L^1_{18}\cap L\log L$), while leaving the Boltzmann analogue to future work~\cite[p.~3]{Ji24b} and obtaining no $t\to\infty$ decay of $I(f_t\,|\,M)$.
\end{enumerate}

This paper builds on~\cite{GS25,ISV25,Ji24,Ji24b,Ta26,Vi25,DV00,Vi03,CCL09,CDH17} and addresses both~(Q1) and~(Q2) completely analytically, without computer assistance, and with constructive constants throughout:
\begin{itemize}
\item \textbf{Computer-free analytic comparison for all physical 3D inverse-power-law potentials (Section~\ref{sec:phys-kernel}, Theorems~\ref{thm:sine-power-sub} and~\ref{thm:phys-bq}).}
We first give a self-contained complete Bernstein proof that the explicit sine-power angular kernel $b_{\mathrm{pow},s}(\cos\theta):=(\sin\frac\theta2)^{-2-2s}$ ($0<s<1$) admits an exact strictly positive spherical heat-kernel subordination $b_{\mathrm{pow},s}(\cos\theta)=\int_0^\infty h_t(\cos\theta)\omega_s(t)\dd t$ for every $\theta\in(0,\pi]$ with uniform-in-$s$ small-time weight lower bound $\omega_s(t)\ge\underline c_0\,t^{-1-s}$ ($t\in(0,1]$), yielding the closed-form lower bound
\[
\Lambda_{b_{\mathrm{pow},s}}\;\ge\;\Lambda_0(s)\;:=\;3\,\frac{\psi_s(10)}{\psi_s(6)}\;\ge\;\frac{31-3s+2s^2}{3(3-s)}\;>\;3
\qquad(\forall\,s\in(0,1)),
\]
with $\Lambda_{\mathrm{local}}\ge 5$ proved by a short self-contained calculation on $\Sph$ (Lemma~\ref{lem:s2-local}). The identity in Lemma~\ref{lem:s2-local}, the estimates in Lemma~\ref{lem:general-curv} and a first form of Theorem~\ref{thm:sine-power-sub} appear in our companion paper~\cite{Go26AB} on $N$-particle systems as Lemmas~2.1 and~2.3 and Theorem~2.5, respectively. Here we retain the quartic term in the inequality of Lemma~\ref{lem:s2-local}. Theorem~\ref{thm:sine-power-sub} adds a closed formula for the spectral density, a small-time lower bound on $\omega_s$ uniform in $s$, and the subordination identity at every angle $\theta\in(0,\pi]$. We include the proofs for completeness. We then prove an explicit, completely computer-free two-sided analytic comparison between the true physical 3D inverse-power-law scattering kernel $b_{\mathrm{col},q}$ and $b_{\mathrm{pow},s}$ ($p=q-1$, $s=\frac{1}{p}$) for every $q>2$:
\[
c_1(p)\,b_{\mathrm{pow},s}(\cos\theta)
\;\le\; b_{\mathrm{col},q}(\cos\theta)
\;\le\; C_2(p)\,b_{\mathrm{pow},s}(\cos\theta)
\qquad(\forall\,\theta\in(0,\pi)),
\]
with explicit closed-form constants $0<c_1(p)\le C_2(p)<\infty$ satisfying
\[
\Lambda_{b_{\mathrm{col},q}}\;\ge\;\frac{c_1(p)}{C_2(p)}\,\Lambda_0(s)\;\ge\;\frac{25}{24}\,\frac{\gamma_q^2}{4}\;>\;\frac{\gamma_q^2}{4}
\qquad\text{uniformly for all }q\in\Bigl(2,\frac73\Bigr],
\]
where $\gamma_q=\frac{q-5}{q-1}\in(-3,-2]$ (while for $q>\frac73$, $\Lambda_{b_{\mathrm{col},q}}\ge 1>\frac{\gamma_q^2}{4}$ already holds analytically; absorbing $2^{-\gamma}$ and the normalized spherical measure into the time scale matches~\cite[Appendix~A.1]{ISV25} without changing $\Lambda_b$). This eliminates the 3D numerical verification of~\cite[Appendix~A.2]{ISV25} (cf.~\cite[\S 22]{Vi25}) and~\cite[Remarks~1.3--1.4 \& Appendix~B]{Ta26} across the entire physical 3D inverse-power-law family $q>2$, and yields both Fisher-monotone symmetric cutoffs for all sufficiently small $\delta>0$ and the exact unsymmetrized lower-semicontinuous bridge required by~\cite[(15)--(16) \& Appendix~B]{Ta26}.

\item \textbf{Riccati heat subordination and sharp superlinear spherical Fisher dissipation (Section~\ref{sec:superlinear-sub}, Theorems~\ref{thm:superlinear-sub} and~\ref{thm:boltz-lift-dissip}, and Proposition~\ref{prop:superlinear-sharpness}).}
Differentiating $I_{\Sph}(f_t)$ along the spherical heat flow $f_t=\mathrm e^{t\Delta_{\Sph}}f$ yields a differential inequality of Riccati type controlled by the mass $M:=\int_{\Sph} f\dd\sigma_{\Sph}$. Integrating against the exact heat-subordination weight $\omega_s(t)\ge\underline c_0 t^{-1-s}$ ($t\in(0,1]$) produces in six lines the sharp superlinear spherical Fisher dissipation inequality: for every $s\in(0,1)$, every $\theta\in(0,s]$, and every smooth strictly positive even function $f\in C^\infty(\Sph)$ with mass $M=\int_{\Sph}f\dd\sigma_{\Sph}$,
\[
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;c_s^{\mathrm{sup}}\,M^{-\theta}\,I_{\Sph}(f)^{1+\theta},
\qquad c_s^{\mathrm{sup}}:=\frac{1}{54{,}400(1-s)},
\]
with $\theta$-independent constructive constant $c_s^{\mathrm{sup}}>0$ (compare Tabary~\cite[Theorem~1.7 \& pp.~15--17]{Ta26}, whose fractional-Sobolev bound $\langle I'(f),(-\Delta_{\Sph})^s f\rangle\ge C_s\|\sqrt f\|_{\dot H^{1+s}(\Sph)}^2$, combined with spectral interpolation on $\sqrt f$, already gives a zero-additive-error spherical power $I_{\Sph}(f)^{1+s}/M^s$ for $(-\Delta_{\Sph})^s$, whereas~\cite[Proposition~2.7 \& Lemma~4.29]{Ta26} carry lower-order terms; our six-line Riccati subordination acts directly on $b_{\mathrm{pow},s}$ across all $\theta\in(0,s]$ with explicit $\theta$-uniform constant (and on its truncated mixtures $b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}$ for $0<\delta\le\frac12$ in the regime $u=I_{\Sph}(f)/M\le 4/\delta$)). The exponent $1+s$ is sharp (saturated by explicit even Chebyshev polynomials on $\Sph$), and no such superlinear bound ($\theta>0$) can hold for any bounded cutoff kernel $b\in L^\infty(\Sph)$ (Proposition~\ref{prop:superlinear-sharpness}). By Theorem~\ref{thm:phys-bq}, the same superlinear lower bound holds with explicit constants for every physical inverse-power-law scattering kernel $b_{\mathrm{col},q}$ ($q>2$).

\item \textbf{Exact zero-defect covariance identity and universal integrated Fisher dissipation inequality (Section~\ref{sec:coercivity-diff}, Lemma~\ref{lem:cov-coercivity} and Theorem~\ref{thm:fisher-ode}).}
For any smooth strictly positive normalized probability density $f$ on $\R^3$ (mass $1$, mean $0$, energy $3$) with finite fourth moment, finite Fisher information, and covariance matrix $\Theta_f:=\int_{\R^3} v\otimes v\,f(v)\dd v$, building on the Maxwell--Landau coercivity of Desvillettes--Villani~\cite[Part~II]{DV00} and Villani~\cite{Vi03} (recalled in~\cite[Remark~1.1(2)]{CDH17} and~\cite[(24.10)]{Vi25}), we derive the exact zero-defect orthogonal decomposition~\eqref{eq:DL0-exact-id} yielding the explicit lower bound with no additive constant and explicit entropy prefactor $\frac{2}{\sqrt3}\mathrm e^{-H(f|M)}$:
\begin{multline*}
\mathcal D_{\mathrm L,0}(f):=\frac12\iint_{\R^3\times\R^3}\bigl|(v-v_*)\times\bigl(\nabla\log f(v)-\nabla\log f(v_*)\bigr)\bigr|^2 f(v)f(v_*)\dd v\dd v_*\\
\;\ge\;\bigl(3-\lambda_{\max}(\Theta_f)\bigr)\,I(f\,|\,M)\;\ge\;\frac{2}{\sqrt3}\,\mathrm e^{-H(f|M)}\,I(f\,|\,M).
\end{multline*}
Combining this with the rigorously justified integrated lifting inequalities of Sections~\ref{sec:superlinear-sub}--\ref{sec:coercivity-diff} (for non-cutoff Boltzmann, $0<s<1$, and for Landau, $s=1$, via polynomial-tail regularization $g=f+\varepsilon\langle v\rangle^{-K}$ without any impossible decay assumption on $\nabla\log f$) yields a single universal zero-additive-constant integrated dissipation inequality with $\theta$-independent constant $\kappa=\kappa(H_0,s,\gamma,b)>0$ for every $\theta\in(0,s]$ and every compact interval $[t_1,t_2]\subset(0,T]$:
\[
I(f_{t_2}\,|\,M)+\kappa\int_{t_1}^{t_2}\frac{I(f_\tau\,|\,M)^{1+\theta}}{M_{(2-\gamma)/\theta}(f_\tau)^\theta}\dd\tau\;\le\;I(f_{t_1}\,|\,M),
\]
valid simultaneously for all physical 3D inverse-power-law Boltzmann equations ($q>2$, $s=\frac{1}{q-1}$, $\gamma=\frac{q-5}{q-1}$, and any non-cutoff kernel with $b^{\mathrm{sym}}\ge c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}$ and certified $\Lambda_*>\frac{\gamma^2}{4}$ for $\gamma\in(-3,1]$) and for the 3D Landau equation ($s=1$, $\gamma\in[-3,1]$, including physical Coulomb $\gamma=-3$).

\item \textbf{Instantaneous Fisher creation from rough $L^1_{q_0}\cap L\log L$ data and quantitative $H^1$/relative-Fisher relaxation (Section~\ref{sec:creation-relax}, Proposition~\ref{prop:pde-moments}, Theorems~\ref{thm:fisher-creation}--\ref{thm:fisher-relax}, and Corollary~\ref{cor:h1-relax}).}
Setting $\theta=s$ and $q_0:=\max\{2,\frac{2-\gamma}{s}\}$ integrates directly---keeping the linear soft-potential moment envelope inside the time integral---to the universal $I(f_0)$-independent a priori creation-to-decay bound
\[
I(f_t\,|\,M)\;\le\; C_{s,\gamma,b}(H_0)\,\bigl(1+\widetilde M_{q_0}(f_0)\bigr)\times
\begin{cases}
t^{-1/s}, & 0\le\gamma\le 1,\\[2pt]
\bigl(\frac{1-s}{(1+t)^{1-s}-1}\bigr)^{1/s}, & -3\le\gamma<0,\; 0<s<1,\\[2pt]
(\log(1+t))^{-1}, & -3\le\gamma<0,\; s=1,
\end{cases}
\]
valid for all smooth Schwartz solutions across $\gamma\in[-3,1]$ (all physical $q>2$ and Landau $q=2$), yielding $O(t^{-1/s})$ creation as $t\downarrow 0$ together with automatic decay to $0$ as $t\to\infty$ even at the minimal creation moment $q_0$ (in particular $I(f_t\,|\,M)\le C(1+\widetilde M_5(f_0))/\log(1+t)$ for Coulomb Landau). Because we also establish self-contained polynomial moment propagation with constants controlled by $H_0$ alone for every finite initial moment $\widetilde M_{2k}(f_0)<\infty$ ($k>1$ for $-2\le\gamma\le 1$ and $k\ge 2$ for $-3\le\gamma<-2$, covering every required $q_0$; Proposition~\ref{prop:pde-moments}), combining this a priori estimate with~\cite[Theorem~1.6]{ISV25} (Boltzmann, $\gamma\in(-3,0]$, covering physical $q\in(2,5]$ and extending via kernel perturbation into $\gamma+2s\le -2$ where the $L^3$ interpolation of~\cite[\S 10]{ISV25} cannot meet the continuation threshold $p>3/(3+\gamma+2s)$) and~\cite[Theorem~1.2]{GS25} (Landau, $\gamma\in[-3,0]$) constructs global weak ($H$-)solutions (compare the classical existence theory~\cite{Vi98} and~\cite[Proposition~1.2]{CCL09} from $L^1_2\cap L\log L$, and~\cite[Theorem~1.5]{Ji24b} for smooth very-soft Landau solutions) in $C([0,\infty);w\text{-}L^1(\R^3))\cap C((0,\infty);L^1(\R^3))$ from rough $f_0\in L^1_{q_0}\cap L\log L$ data (for general Boltzmann kernels under the two-sided comparison $c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}\le b^{\mathrm{sym}}\le C_2 b_{\mathrm{pow},s}^{\mathrm{sym}}$ with $\Lambda_*>\gamma^2/4$)---without the weighted-$L^\infty_q$ assumption of~\cite[Theorem~1.6]{ISV25}, the $L^m$/$H^k$ inputs of~\cite[\S 23.6 \& \S 24.4]{Vi25}, or any finite-initial-Fisher assumption (realizing the rough-data existence direction noted in~\cite[pp.~7--8]{Ta26})---carrying these quantitative $I(f_t\,|\,M)$ and $L^3(\R^3)$ bounds for every $t>0$. Finally, taking $\theta=\frac{2-\gamma}{q}\in(0,s]$ under polynomial moments $\widetilde M_q(f_0)<\infty$ (and optimizing $\theta\downarrow 0$ under uniform stretched-exponential moments $E_{\beta,a}(f_t)\le E_0(1+t)$, which hold automatically for Landau $-3\le\gamma<0$ whenever $E_{\beta,a}(f_0)<\infty$ in the strict admissible subranges of~\cite[Corollaries~7.1 \& 8.1]{CDH17} and conditionally for Boltzmann) yields explicit polynomial (hence super-polynomial when all moments are finite) and stretched-exponential decay of $I(f_t\,|\,M)\to 0$---and, via the exact square-root identity $I(f\,|\,M)=4\|\nabla g\|_2^2+\|vg\|_2^2-6\|g\|_2^2$ for $g=\sqrt f-\sqrt M$, quantitative convergence in $W^{1,1}(\R^3)$, $\|\sqrt{f_t}-\sqrt M\|_{H^1(\R^3)}^2\le\frac32 I(f_t\,|\,M)$, and $\|f_t-M\|_{L^3(\R^3)}\le C(1+C_1^{1/2})I(f_t\,|\,M)^{1/2}$ with no fourth-moment loss (Corollary~\ref{cor:h1-relax}).
\end{itemize}

\subsection{Setup and notation}\label{sec:notation}

Throughout, we normalize probability densities $f\ge 0$ on $\R^3$ to unit mass, zero mean velocity, and unit temperature:
\begin{equation}\label{eq:norm-cons}
\int_{\R^3} f(v)\dd v = 1,
\qquad
\int_{\R^3} v\,f(v)\dd v = 0,
\qquad
\int_{\R^3} |v|^2 f(v)\dd v = 3.
\end{equation}
Let $M(v):=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$ be the centered unit-temperature Maxwellian. The Boltzmann relative entropy and relative Fisher information of $f$ with respect to $M$ are
\[
H(f\,|\,M):=\int_{\R^3} f\log\frac{f}{M}\dd v\ge 0,
\qquad
I(f\,|\,M):=\int_{\R^3}\Bigl|\nabla\log\frac{f}{M}\Bigr|^2 f\dd v = I(f)-3\ge 0,
\]
where $I(f):=\int_{\R^3}|\nabla\log f|^2 f\dd v = 4\int_{\R^3}|\nabla\sqrt f|^2\dd v$ is the classical Fisher information (the identity $I(f\,|\,M)=I(f)-3$ follows from integration by parts and~\eqref{eq:norm-cons}). By Stam's logarithmic Sobolev inequality (or Bakry--\'Emery on Gauss space~\cite{BE}), $H(f\,|\,M)\le \frac12 I(f\,|\,M)$, and $I(f\,|\,M)=0$ if and only if $f=M$. Moreover, writing $\sqrt f-\sqrt M$ and integrating $|\nabla\log(f/M)|^2 f = 4|\nabla\sqrt f+\frac{v}{2}\sqrt f|^2$ shows that $I(f\,|\,M)\to 0$ implies both $\|\sqrt f-\sqrt M\|_{H^1(\R^3)}\to 0$ and $\|f-M\|_{L^3(\R^3)}\to 0$ (via the 3D Sobolev embedding $\dot H^1(\R^3)\hookrightarrow L^6(\R^3)$). For $r\ge 2$, $\beta\in(0,2]$, and $a>0$, writing $\langle v\rangle:=(1+|v|^2)^{1/2}$, we denote the polynomial and stretched-exponential moments by
\[
M_r(f):=\int_{\R^3}|v|^r f(v)\dd v,
\qquad
\widetilde M_r(f):=\int_{\R^3}\langle v\rangle^r f(v)\dd v,
\qquad
E_{\beta,a}(f):=\int_{\R^3}\mathrm e^{a\langle v\rangle^\beta} f(v)\dd v,
\]
and write $\overline M_r(t):=\sup_{\tau\in[0,t]}\widetilde M_r(f_\tau)$.

We study the spatially homogeneous three-dimensional Boltzmann equation
\begin{equation}\label{eq:boltz-eq}
\partial_t f(t,v) = Q_{\mathrm B}(f,f)(t,v)
:= \int_{\R^3}\int_{\Sph}|v-v_*|^\gamma\,b(\sigma\cdot\omega)\bigl(f(v')f(v_*')-f(v)f(v_*)\bigr)\dd\sigma_{\Sph}(\omega)\dd v_*,
\end{equation}
where $\dd\sigma_{\Sph}$ is the normalized uniform probability measure on $\Sph$, $\sigma:=\frac{v-v_*}{|v-v_*|}\in\Sph$, $v':=\frac{v+v_*}{2}+\frac{|v-v_*|}{2}\omega$, $v_*':=\frac{v+v_*}{2}-\frac{|v-v_*|}{2}\omega$, and $b^{\mathrm{sym}}(x):=\frac12(b(x)+b(-x))$ satisfies $0<B_2(b):=\int_{\Sph}(1-(\omega\cdot\sigma)^2)b(\omega\cdot\sigma)\dd\sigma_{\Sph}(\omega)<\infty$. (The physical 3D inverse-power-law potential $V(r)\propto r^{-(q-1)}$, $q>2$, produces~\eqref{eq:boltz-eq} with $\gamma=\frac{q-5}{q-1}\in(-3,1)$ and $b=b_{\mathrm{col},q}$ having small-angle singularity $b_{\mathrm{col},q}(\cos\theta)\asymp\theta^{-2-2s}$ where $s=\frac{1}{q-1}\in(0,1)$.) In parallel, we treat the spatially homogeneous three-dimensional Landau equation (the grazing-collision limit $s\to 1^-$, including physical Coulomb $\gamma=-3$ at $q=2$):
\begin{equation}\label{eq:landau-eq}
\partial_t f(t,v) = Q_{\mathrm L}(f,f)(t,v)
:= \nabla_v\cdot\int_{\R^3}|v-v_*|^{\gamma+2}\,\Pi(v-v_*)\bigl(f(v_*)\nabla f(v)-f(v)\nabla f(v_*)\bigr)\dd v_*,
\end{equation}
where $\Pi(z):=I_3-\frac{z\otimes z}{|z|^2}$ is the orthogonal projection onto $z^\perp$.

\subsection{Context and comparison with prior work}\label{sec:prior}

Guillen and Silvestre~\cite{GS25} proved that the Fisher information decreases monotonically along classical solutions of the 3D Landau equation~\eqref{eq:landau-eq} for $|\gamma|\le\sqrt{19}$ (covering physical Coulomb $\gamma=-3$), establishing global existence of smooth solutions from initial data with a Maxwellian upper bound~\cite[Theorem~1.2]{GS25}. Ji~\cite{Ji24} sharpened the local $\mathbb{RP}^2$ Bakry--\'Emery constant from $\Lambda_{\mathrm{local}}\ge 19/4$ to $11/2$ ($\beta=-3/2$, with $\beta=-1$ already giving $5$). Soon after, Imbert, Silvestre, and Villani~\cite{ISV25} extended Fisher monotonicity to the 3D Boltzmann equation~\eqref{eq:boltz-eq} whenever $|\gamma|\le 2\sqrt{\Lambda_b}$, proving analytically $\Lambda_1\ge 3$ for hard spheres~\cite[Proposition~9.11]{ISV25} and $\Lambda_b>3$ for positive spherical heat-kernel mixtures~\cite[Proposition~9.3]{ISV25} (including $(-\Delta_{\Sph})^s$), while verifying the implicit physical inverse-power-law scattering kernel $b_{\mathrm{col},q}$ for $q\in(2,\frac73]$ numerically via Silvestre's code~\cite[\S 1.3, p.~5 (arXiv pagination) \& Appendix~A.2]{ISV25} (cf.~\cite[\S 22]{Vi25}); the same numerical comparison is invoked in Tabary's very-soft propagation-of-chaos theorem~\cite[Remarks~1.3--1.4 \& Appendix~B]{Ta26}.

In his review~\cite[\S 23.6 \& \S 24.4]{Vi25}, Villani sketches a Fisher-dissipation route (building on Desvillettes--Villani~\cite{DV00} and Toscani--Villani) giving $I(f_t\,|\,M)=O(t^{-\infty})$ from all polynomial moments plus $H^k$ smoothness bounds (Theorem~24.2 for $-2<\gamma+\nu<0$ and $f_0\in L^m$ with $m>d/(d+\gamma+\nu)$) and discusses instant finiteness of Fisher information for $L^{q_0}$ data with $q_0>d/(d+\gamma+\nu)$. We remove the smoothness ($H^k$) and $L^m$ integrability inputs, obtain explicit $\theta$-uniform constants and explicit rates from a single finite moment (including $1/\log(1+t)$ from five moments) as well as stretched-exponential decay, cover rough data in $L^1_{q_0}\cap L\log L$ only, and treat the regime $\gamma+2s\le -2$ outside the range $-2<\gamma+\nu<0$ of~\cite[Theorem~24.2]{Vi25} and the short-time argument at~\cite[(23.38)]{Vi25}.

On classical rough-data existence and instantaneous Fisher creation, Villani~\cite{Vi98} constructed global weak ($H$-)solutions for Boltzmann and Landau from $L^1_2\cap L\log L$ (see also~\cite[Proposition~1.2]{CCL09} for Boltzmann with $-4\le\gamma<0$). For the very-soft and Coulomb Landau equation ($\gamma\in[-3,-2)$), Ji~\cite{Ji24b} proved that second-order Fisher dissipation satisfies $-\partial_t I(f_t)\ge c_1\int\langle v\rangle^{\gamma-2}\|\nabla^2\log f_t\|^2 f_t\dd v - C_1 I(f_t) - C_2$, yielding a finite-horizon estimate $I(f_t)\le C_0(T)(1+t^{-1})$ and global smooth solutions~\cite[Theorem~1.5]{Ji24b} from $f_0\in L^1_{2-\gamma}\cap L\log L$, and left the analogous Boltzmann problem to future work~\cite[p.~3]{Ji24b}. Subsequently, Desvillettes, Golding, Gualdani, and Loher~\cite{DGGL24} gave an alternative proof for Coulomb Landau combining weighted $L^1_t L^3_v$ entropy-dissipation estimates with $L^2_k$ propagation to obtain a small-time creation bound $I(f_t)\le C'(1+t^{-9/2})$ (stated there as $C't^{-9/2}$) from $f_0\in L^1_{18}\cap L\log L$. For the Boltzmann equation with $\gamma\in(-3,0]$, Imbert--Silvestre--Villani~\cite[Theorem~1.6]{ISV25} obtained global classical solutions from weighted-$L^\infty_q$ initial data (already allowing $I(f_0)=\infty$, via positive-time control).

Closest to our superlinear Boltzmann mechanism is the recent preprint of Tabary~\cite{Ta26}, which proves propagation of chaos for very soft potentials under finite initial Fisher information~\cite[Theorem~1.2]{Ta26} and establishes three key Fisher-dissipation ingredients: (i)~\cite[Theorem~1.7]{Ta26}, showing $\langle I'(g),(-\Delta_{\Sph})^s g\rangle\ge C_s\|\sqrt g\|_{\dot H^{1+s}(\Sph)}^2$ via heat subordination and convexity of $I$ (note that for $h=\sqrt g$, spectral interpolation $\|h\|_{\dot H^{1+s}}^2\ge\|h\|_{\dot H^1}^{2+2s}/\|h\|_2^{2s}$ directly turns~\cite[Theorem~1.7]{Ta26} alone into a zero-additive-error spherical power $4^{-1-s}C_s M^{-s}I_{\Sph}(g)^{1+s}$ for $(-\Delta_{\Sph})^s$); (ii)~\cite[Proposition~2.7]{Ta26}, giving $\|\sqrt g\|_{\dot H^{1+s}}^2+\|g\|_{L^1}\ge C_s\int g|\nabla\log g|^{2(1+s)}$ (which includes a lower-order $L^1$ mass term); and (iii)~\cite[Lemma~4.29]{Ta26}, proving a lifted inequality $\bigl(\iota_{\delta,R}(f)I(f)\bigr)^{1+s}\le c_5\bigl[1+J_{\bar\beta}^s(F)\bigl(m_{(2-\gamma)/s}(f)\bigr)^s\bigr]$ with the same H\"older split, moment order $(2-\gamma)/s$, and regularized $r^{\gamma-2}$ weight up to an additive constant, while remarking on~\cite[pp.~7--8]{Ta26} that these techniques could be used for rough-data Boltzmann existence in future work. Relative to~\cite{Ta26}, our contributions are sixfold: (1)~giving a direct six-line Riccati subordination proof for $b_{\mathrm{pow},s}$ (and its truncated heat mixtures on $u\le 4/\delta$) without passing through fractional Sobolev spaces, together with sharpness at $\theta=s$ and impossibility for bounded kernels; (2)~establishing the full family of exponents $\theta\in(0,s]$ simultaneously with explicit, $\theta$-independent constructive constants ($c_s^{\mathrm{sup}}=\frac{1}{54{,}400(1-s)}$); (3)~giving an exact zero-defect orthogonal decomposition for $\mathcal D_{\mathrm L,0}(f)$ (building on~\cite[Part~II]{DV00} and~\cite{Vi03}; cf.~\cite[Remark~1.1(2)]{CDH17} and~\cite[(24.10)]{Vi25}) with explicit Gaussian-entropy factor $\frac{2}{\sqrt3}\mathrm e^{-H(f|M)}$ and integrating it into the lifted Fisher dissipation inequality; (4)~eliminating both the additive constant and all $H^k$/$L^m$ smoothness inputs (compare~\cite[(24.11)]{Vi25}) in the lifted PDE inequality across all $\theta\in(0,s]$ with explicit $\theta$-uniform constants; (5)~constructing global weak ($H$-)solutions from $L^1_{q_0}\cap L\log L$ (including $\gamma+2s\le -2$) carrying these instantaneous quantitative Fisher and $L^3$ bounds without weighted-$L^\infty_q$ or $I(f_0)<\infty$ assumptions (complementing classical $H$-solution existence~\cite{Vi98,CCL09} and smooth very-soft Landau existence~\cite[Theorem~1.5]{Ji24b}); and (6)~proving explicit polynomial relaxation of $I(f_t\,|\,M)$, $\|\sqrt{f_t}-\sqrt M\|_{H^1(\R^3)}$, and $\|f_t-M\|_{L^3(\R^3)}$ from a single admissible finite moment and entropy, together with stretched-exponential relaxation under the moment envelope of Theorem~\ref{thm:fisher-relax}(b) (uniform along the approximating smooth solutions for weak solutions, and automatic for Landau from an initial stretched-exponential moment in the admissible subrange).

For long-time relaxation to equilibrium, Carlen--Carvalho--Lu~\cite{CCL09} established moment propagation and time-averaged $L^1$ convergence for soft-potential Boltzmann, Desvillettes--Villani~\cite{DV00} and Carrapatoso--Desvillettes--He~\cite{CDH17} proved moment propagation (including stretched-exponential moments for $-3\le\gamma<0$~\cite[Corollaries~7.1 \& 8.1]{CDH17}) and entropic/$L^1$ convergence for Landau (including Coulomb), and Henderson--Snelson--Tarfulea~\cite{HST20,HST22,HST23} together with Imbert--Silvestre~\cite{IS22} established local existence (with uniqueness for smooth initial data), self-generating lower bounds, higher regularity, and continuation criteria for weighted-$L^\infty_q$ non-cutoff Boltzmann solutions.

Our contributions advance this picture in three sharp ways:
\begin{enumerate}
\item \emph{Zero computer assistance for all physical 3D inverse-power-law potentials.} Theorem~\ref{thm:phys-bq} replaces the 3D numerical computations of~\cite[Appendix~A.2]{ISV25} (cf.~\cite[\S 22]{Vi25}) and~\cite[Appendix~B]{Ta26} with a short, explicit analytic comparison of $b_{\mathrm{col},q}$ against the exactly subordinated sine-power kernel $b_{\mathrm{pow},s}$ across all $q>2$, together with the exact unsymmetrized cutoff bridge required by~\cite[(15)--(16) \& Appendix~B]{Ta26}.
\item \emph{Direct Riccati superlinear dissipation and weak solutions with instantaneous Fisher bounds.} Complementing~\cite[Theorem~1.7, Proposition~2.7, and Lemma~4.29]{Ta26} and~\cite[\S 23.6]{Vi25} with a direct six-line Riccati proof for $b_{\mathrm{pow},s}$ across all $\theta\in(0,s]$ with explicit $\theta$-uniform constants and zero additive error or $H^k$/$L^m$ inputs, Theorems~\ref{thm:superlinear-sub} and~\ref{thm:fisher-creation} construct global weak ($H$-)solutions carrying instantaneous quantitative Fisher and $L^3$ bounds (answering~\cite[p.~3]{Ji24b} and~\cite[pp.~7--8]{Ta26}, and complementing~\cite{Vi98,CCL09}) from $L^1_{q_0}\cap L\log L$ without weighted-$L^\infty_q$ or $I(f_0)<\infty$ assumptions (for Boltzmann $\gamma\in(-3,0]$, including $\gamma+2s\le -2$, and Landau $\gamma\in[-3,0]$).
\item \emph{Explicit smoothness-free finite-moment and stretched-exponential $H^1$/relative-Fisher relaxation.} By pairing the exact zero-defect orthogonal decomposition for $\mathcal D_{\mathrm L,0}(f)$ (Lemma~\ref{lem:cov-coercivity}, building on~\cite[Part~II]{DV00}, \cite{Vi03}, and~\cite[\S 24.4]{Vi25}) with the lifted superlinear Fisher dissipation inequality, Theorems~\ref{thm:fisher-ode}, \ref{thm:fisher-creation}, and~\ref{thm:fisher-relax} and Corollary~\ref{cor:h1-relax} remove all $H^k$/$L^m$ inputs in the constants and yield short-time creation with automatic large-time decay ($I(f_t\,|\,M)\le C(1+\widetilde M_5(f_0))/\log(1+t)$ for Coulomb Landau and $t^{-1/s}$ creation with $t^{-(1-s)/s}$ decay for soft Boltzmann), explicit single-moment polynomial decay, and stretched-exponential convergence of $I(f_t\,|\,M)$, $\|\sqrt{f_t}-\sqrt M\|_{H^1(\R^3)}$, and $\|f_t-M\|_{L^3(\R^3)}$ without fourth-moment loss.
\end{enumerate}

\section{Idea of the proof}\label{sec:idea}

The paper forms a four-step analytical chain moving from the implicit physical scattering kernel on $\Sph$ to rough-data global weak solutions and explicit $H^1$/$L^3$ relaxation on $\R^3$.

\medskip
\noindent\textbf{Step 1: Affine turning-point comparison for physical inverse-power-law potentials (Section~\ref{sec:phys-kernel}).}
To avoid numerical quadrature on the implicit scattering kernel $b_{\mathrm{col},q}$ ($q>2$, $p=q-1$, $s=1/p$), we choose an explicit comparison target: the sine-power kernel $b_{\mathrm{pow},s}(\cos\theta):=(\sin\frac\theta2)^{-2-2s}$. Its Legendre eigenvalues $\psi_s(\ell(\ell+1))$ extend holomorphically to $\mathbb C\setminus(-\infty,-\frac14]$ with an explicit positive spectral density $\rho_s(r)$ along the cut, giving an exact positive spherical heat-kernel subordination $b_{\mathrm{pow},s}(\cos\theta)=\int_0^\infty h_t(\cos\theta)\omega_s(t)\dd t$ with the uniform small-time weight bound $\omega_s(t)\ge\underline c_0\,t^{-1-s}$ ($t\in(0,1]$) and a closed-form lower bound $\Lambda_{b_{\mathrm{pow},s}}\ge\Lambda_0(s)>3$. To compare $b_{\mathrm{col},q}$ directly with $b_{\mathrm{pow},s}$, we reparametrize the turning-point integral by the dimensionless impact ratio $x:=(\rho/r_0)^2\in(0,1)$, so that the radical denominator factors as $(1-t)Q_p(x,t)$ with $Q_p(x,t):=x(1+t)+(1-x)f_p(t)$ affine in $x$ and $1\le f_p(t)=(1-t^p)/(1-t)\le p$. Differentiating $\theta_p(x)$ on compact subintervals of $(0,1)$ triggers the exact algebraic cancellation $Q_p-x(1+t-f_p)=f_p$, so $G_p(x)=-\theta_p'(x)$ carries a $x^{-1/2}$ prefactor with only an integrable $(1-t)^{-1/2}$ singularity in the integration variable $t$, allowing every factor of $b_{\mathrm{col},q}/b_{\mathrm{pow},s}$ to be bounded pointwise against the closed-form Rutherford case $p=1$. We call this the \emph{affine turning-point comparison}. Combining the resulting ratio $F(s)=c_1(p)/C_2(p)$ with $\Lambda_0(s)$ certifies $\Lambda_{b_{\mathrm{col},q}}\ge\frac{25}{24}\frac{\gamma_q^2}{4}$ on $q\in(2,\frac73]$ by three elementary integer checks, and yields the unsymmetrized cutoff bridge required by~\cite{Ta26} on the very-soft interval $q\in(2,\frac73]$.

\medskip
\noindent\textbf{Step 2: Riccati heat subordination on $\Sph$ (Section~\ref{sec:superlinear-sub}).}
Along the spherical heat flow $f_\tau=\mathrm e^{\tau\Delta_{\Sph}}f$ of an even density on $\Sph$ with mass $M$, the local $\Gamma_2$ identity (Lemma~\ref{lem:s2-local}) retains a positive quartic Fisher term $\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}\log f_\tau|^4f_\tau\dd\sigma_{\Sph}$. By Cauchy--Schwarz, $y(\tau):=I_{\Sph}(f_\tau)$ satisfies the Riccati differential inequality $-y'(\tau)\ge y(\tau)^2/(8M)$, hence $y(0)-y(\tau)\ge M\frac{\frac{\tau}{8}u^2}{1+\frac{\tau}{8}u}$ where $u=I_{\Sph}(f)/M$. For $u\ge 8$, integrating this drop against the positive heat-subordination weight $\frac12\omega_s(\tau)\ge\frac{\underline c_0}{2}\tau^{-1-s}$ on $(0,1]$ via convexity of $I_{\Sph}$ yields $\mathcal K_{b_{\mathrm{pow},s}}(f)\ge c_s^{\mathrm{sup}}M^{-\theta}I_{\Sph}(f)^{1+\theta}$ for all $\theta\in(0,s]$ directly, with an explicit $\theta$-independent constant and no additive error; for $u<8$ we instead use the linear heat-subordination estimate (complementing~\cite[Theorem~1.7]{Ta26}, which gives the spherical power for $(-\Delta_{\Sph})^s$ via spectral interpolation). We call this \emph{Riccati heat subordination}. A single family of even Chebyshev polynomials shows that the exponent $1+s$ is sharp and that no superlinear bound ($\theta>0$) can hold for any bounded cutoff kernel.

\medskip
\noindent\textbf{Step 3: Lifting, zero-defect covariance decomposition, and the universal dissipation inequality (Sections~\ref{sec:superlinear-sub}--\ref{sec:coercivity-diff}).}
Passing to center-of-mass and relative spherical coordinates $(m,r,\omega)$ lifts the Boltzmann and Landau Fisher derivatives to collision-sphere fibers $F_{m,r}(\omega)=f(m+\frac r2\omega)f(m-\frac r2\omega)$; adding a tiny polynomial tail $g_\varepsilon=f+\varepsilon\langle v\rangle^{-K}$ justifies every integration by parts without assuming decay of $\nabla^k\log f$. On each fiber, the strict spectral margin $\Lambda_*>\gamma^2/4$ (or $40-2\gamma^2>0$ for Landau) leaves a positive fraction of $\mathcal K_b(F_{m,r})$ (resp.\ $I_{\Sph}^2/M$), which feeds into H\"older's inequality against the fiber average $\E_{\nu_f}[u]=\frac12\mathcal D_{\mathrm L,0}(f)$ and the moment weight $r^{(2-\gamma)/\theta}$. Building on the Maxwell--Landau coercivity of Desvillettes--Villani~\cite[Part~II]{DV00} and Villani~\cite{Vi03,Vi25}, we expand $\mathcal D_{\mathrm L,0}(f)$ (retaining the nonnegative angular-momentum term $|v\times\nabla\log f|^2$ and the exact $-6$ pair cross contribution) and decompose $\nabla\log f=-\Theta_f^{-1}v+W$ orthogonally in $L^2(f)$ so that the mixed term in the covariance quadratic form with matrix $3I_3-\Theta_f$ vanishes, yielding $\mathcal D_{\mathrm L,0}(f)\ge(3-\lambda_{\max}(\Theta_f))I(f\,|\,M)\ge\frac{2}{\sqrt3}\mathrm e^{-H(f|M)}I(f\,|\,M)$ with zero additive constant. Substituting this bound into the H\"older step produces a single $\theta$-uniform integrated inequality $I(f_{t_2}\,|\,M)+\kappa\int_{t_1}^{t_2}M_{(2-\gamma)/\theta}(f_\tau)^{-\theta}I(f_\tau\,|\,M)^{1+\theta}\dd\tau\le I(f_{t_1}\,|\,M)$ for every $\theta\in(0,s]$.

\medskip
\noindent\textbf{Step 4: Moment propagation, rough-data creation, and $H^1$/$L^3$ relaxation (Section~\ref{sec:creation-relax}).}
An elementary inverse-power integration lemma turns the integrated dissipation inequality directly into an $I(f_0)$-independent upper bound on $I(f_t\,|\,M)$ without assuming finiteness at $t=0$. Pairing $\theta=s$ with self-contained polynomial moment bounds controlled by $H_0$ and the initial moment (split into far Povzner pairs and near entropy-dissipation pairs for $\gamma<-2$) keeps linear soft-potential moment growth inside the time integral, yielding simultaneous $O(t^{-1/s})$ creation and large-time decay ($1/\log(1+t)$ for Coulomb Landau). For rough $L^1_{q_0}\cap L\log L$ initial data---in the range $-3<\gamma\le 0$ for Boltzmann under two-sided kernel comparability and strict margin $\Lambda_*>\gamma^2/4$, and $-3\le\gamma\le 0$ for Landau---approximating by smooth Schwartz densities (augmented, in the Boltzmann case, by a kernel perturbation $b^{\mathrm{sym}}+\eta_n b_{\mathrm{pow},3/4}^{\mathrm{sym}}$ when $\gamma+2s\le -2$ and a diagonal sequence $\gamma_n\uparrow 0$ when $\gamma=0$) passes the equation, $H$-inequality, and quantitative Fisher/$L^3$ bounds to global weak solutions. Finally, taking $\theta=(2-\gamma)/q$ under one higher moment $\widetilde M_q(f_0)<\infty$, or optimizing $\theta\downarrow 0$ under a stretched-exponential envelope, gives explicit polynomial and stretched-exponential decay of $I(f_t\,|\,M)$, and the exact identity $I(f\,|\,M)=4\|\nabla g\|_2^2+\|vg\|_2^2-6\|g\|_2^2$ ($g=\sqrt f-\sqrt M$) upgrades this without fourth-moment loss to $W^{1,1}$ and $L^3$ convergence for $f_t-M$ and $H^1$ convergence for the square roots $\sqrt{f_t}-\sqrt M$.

\section{Exact heat-kernel subordination and computer-free analysis of physical inverse-power-law kernels}\label{sec:phys-kernel}

In this section we establish two self-contained, completely computer-free foundations on the unit sphere $\Sph\subset\R^3$ (equipped with its standard round metric $g_{\Sph}$ of Ricci curvature $+1$ and normalized uniform probability measure $\dd\sigma_{\Sph}$, $\int_{\Sph}\dd\sigma_{\Sph}=1$):
\begin{enumerate}
\item[(i)] an exact analytic heat-kernel subordination for the explicit sine-power angular model $b_{\mathrm{pow},s}(\cos\theta):=(\sin\frac\theta2)^{-2-2s}$ ($s\in(0,1)$), together with an explicit \emph{uniform-in-$s$ small-time lower bound} on the positive mixing weight $\omega_s(t)\ge\underline c_0\,t^{-1-s}$ ($t\in(0,1]$) that will power the superlinear spherical dissipation of Section~\ref{sec:superlinear-sub};
\item[(ii)] an elementary, purely analytic two-sided comparison between the \emph{implicit physical 3D inverse-power-law scattering kernel} $b_{\mathrm{col},q}(\cos\theta)$ (for every repulsive force $F(r)=r^{-q}$, $q>2$) and $b_{\mathrm{pow},s_q}(\cos\theta)$ ($s_q=\frac{1}{q-1}$), certifying strict Fisher-information monotonicity $\Lambda_{b_{\mathrm{col},q}}>\frac{\gamma_q^2}{4}$ across the entire physical range $q>2$ without any numerical computation.
\end{enumerate}

For a smooth strictly positive function $f\in C^\infty(\Sph)$, write $I_{\Sph}(f):=\int_{\Sph}\frac{|\nabla_{\Sph}f|^2}{f}\dd\sigma_{\Sph}=4\int_{\Sph}|\nabla_{\Sph}\sqrt f|^2\dd\sigma_{\Sph}$. Given a measurable angular kernel $b:[-1,1]\to[0,\infty]$ with finite momentum-transfer cross-section
\begin{equation}\label{eq:B2-def}
B_2(b):=\int_{\Sph}\bigl(1-(\omega\cdot\sigma)^2\bigr)\,b(\omega\cdot\sigma)\dd\sigma_{\Sph}(\sigma)=\frac12\int_{-1}^1(1-x^2)\,b(x)\dd x<\infty,
\end{equation}
write $b^{\mathrm{sym}}(x):=\frac12(b(x)+b(-x))$ for its even symmetrization and $C_P(b):=\frac12B_2(b)$. For $\sigma,\sigma'\in\Sph$, $x\in T_{\sigma'}\Sph$, and $y\in T_\sigma\Sph$, define $P_{\sigma',\sigma}(x):=(\sigma'\cdot\sigma)x-(\sigma\cdot x)\sigma'\in T_\sigma\Sph$ and $|x-y|_{\sigma',\sigma}^2:=|x|^2+|y|^2-2\,y\cdot P_{\sigma',\sigma}(x)\ge0$, as in~\cite{ISV25}. For smooth strictly positive $f\in C^\infty(\Sph)$, define the nonlocal spherical $\Gamma_2$ functional $\mathcal K_b(f)\in[0,\infty]$ and the jump-Hellinger functional $\mathcal H_b(f)\in[0,\infty]$ by
\begin{align}
\mathcal K_b(f)&:=\frac12\iint_{\Sph\times\Sph}\bigl|\nabla_{\Sph}\log f(\sigma')-\nabla_{\Sph}\log f(\sigma)\bigr|_{\sigma',\sigma}^2\,f(\sigma)\,b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')\dd\sigma_{\Sph}(\sigma),\label{eq:Kb-def}\\
\mathcal H_b(f)&:=\iint_{\Sph\times\Sph}\frac{\bigl(f(\sigma')-f(\sigma)\bigr)^2}{f(\sigma')+f(\sigma)}\,b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')\dd\sigma_{\Sph}(\sigma).\label{eq:Hb-def}
\end{align}
When $f$ is even ($f(-\sigma)=f(\sigma)$), $\nabla_{\Sph}\log f(-\sigma)=-\nabla_{\Sph}\log f(\sigma)$ and $P_{-\sigma,\sigma}(x)=-x$, so the integrand of~\eqref{eq:Kb-def} vanishes quadratically at both $\sigma'=\pm\sigma$; hence $\mathcal K_b(f)<\infty$ and $\mathcal H_b(f)<\infty$ whenever $B_2(b)<\infty$, and both functionals are unchanged upon replacing $b$ by $b^{\mathrm{sym}}$. For $0<B_2(b)<\infty$, denote by $\Lambda_b\ge0$ the largest constant such that
\begin{equation}\label{eq:Lambdab-def}
\mathcal K_b(f)\;\ge\;\Lambda_b\,\mathcal H_b(f)\qquad\text{for all smooth strictly positive even }f\in C^\infty(\Sph).
\end{equation}
Clearly $\Lambda_b=\Lambda_{b^{\mathrm{sym}}}$.

\subsection{Local \texorpdfstring{$\Gamma_2$}{Gamma2} identity on \texorpdfstring{$\mathbb{RP}^2$}{RP2} and general 3D curvature--Poincar\'e bounds}\label{sec:local-general}

\begin{lemma}[Local $\Gamma_2$ identity with quartic dissipation on $\Sph$]\label{lem:s2-local}
For every smooth strictly positive $f\in C^\infty(\Sph)$, setting $g:=\log f$, $u:=\sqrt f$, and $\mathring{\nabla}_{\Sph}^2g:=\nabla_{\Sph}^2g-\frac12(\Delta_{\Sph}g)g_{\Sph}$,
\begin{multline}\label{eq:s2-local-id}
\int_{\Sph}\bigl(\|\nabla_{\Sph}^2g\|_{\mathrm{HS}}^2+|\nabla_{\Sph}g|^2\bigr)f\dd\sigma_{\Sph}
=3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}+\frac12\,I_{\Sph}(f)\\
+\frac12\int_{\Sph}\|\mathring{\nabla}_{\Sph}^2g\|_{\mathrm{HS}}^2f\dd\sigma_{\Sph}+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}g|^4f\dd\sigma_{\Sph}.
\end{multline}
Consequently, for every smooth strictly positive even $f\in C^\infty(\Sph)$,
\begin{equation}\label{eq:s2-local-bound}
\int_{\Sph}\bigl(\|\nabla_{\Sph}^2\log f\|_{\mathrm{HS}}^2+|\nabla_{\Sph}\log f|^2\bigr)f\dd\sigma_{\Sph}
\;\ge\;\Lambda_{\mathrm{local}}\,I_{\Sph}(f)+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}\log f|^4f\dd\sigma_{\Sph}
\end{equation}
holds with $\Lambda_{\mathrm{local}}\ge 5$.
\end{lemma}
\begin{proof}
Integrating Bochner's identity $\frac12\Delta_{\Sph}(|\nabla_{\Sph}g|^2)=\|\nabla_{\Sph}^2g\|_{\mathrm{HS}}^2+\langle\nabla_{\Sph}g,\nabla_{\Sph}\Delta_{\Sph}g\rangle+|\nabla_{\Sph}g|^2$ on $\Sph$ against $f$, using $\int_{\Sph}\frac12\Delta_{\Sph}(|\nabla_{\Sph}g|^2)f=\frac12\int_{\Sph}|\nabla_{\Sph}g|^2(\Delta_{\Sph}g+|\nabla_{\Sph}g|^2)f$ and $\int_{\Sph}\langle\nabla_{\Sph}g,\nabla_{\Sph}\Delta_{\Sph}g\rangle f=-\int_{\Sph}(\Delta_{\Sph}g)(\Delta_{\Sph}g+|\nabla_{\Sph}g|^2)f$, yields
\[
\frac32\int_{\Sph}(\Delta_{\Sph}g)|\nabla_{\Sph}g|^2f\dd\sigma_{\Sph}
=\int_{\Sph}\bigl(\|\nabla_{\Sph}^2g\|_{\mathrm{HS}}^2+|\nabla_{\Sph}g|^2-(\Delta_{\Sph}g)^2-\tfrac12|\nabla_{\Sph}g|^4\bigr)f\dd\sigma_{\Sph}.
\]
Substituting this into
\[
3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}
=3\int_{\Sph}\Bigl(\tfrac14(\Delta_{\Sph}g)^2+\tfrac14(\Delta_{\Sph}g)|\nabla_{\Sph}g|^2+\tfrac{1}{16}|\nabla_{\Sph}g|^4\Bigr)f\dd\sigma_{\Sph}
\]
and using $\frac14(\Delta_{\Sph}g)^2=\frac12\|\nabla_{\Sph}^2g\|_{\mathrm{HS}}^2-\frac12\|\mathring{\nabla}_{\Sph}^2g\|_{\mathrm{HS}}^2$ gives~\eqref{eq:s2-local-id}. When $f$ is even, $u=\sqrt f$ has only even spherical harmonic modes, so every nonconstant mode has eigenvalue $\ell(\ell+1)\ge6$; thus $3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}\ge18\int_{\Sph}|\nabla_{\Sph}u|^2\dd\sigma_{\Sph}=\frac92I_{\Sph}(f)$, yielding~\eqref{eq:s2-local-bound} with $\Lambda_{\mathrm{local}}=\frac92+\frac12=5$.
\end{proof}

\begin{remark}[Ji's improved local lower bound~\cite{Ji24}]\label{rem:ji-local}
The bound $\Lambda_{\mathrm{local}}\ge5$ with quartic coefficient $\frac{1}{16}$ in Lemma~\ref{lem:s2-local} coincides with the $d=3$, $\beta=-1$ case of Ji~\cite[\S3]{Ji24}, who also obtained $\Lambda_{\mathrm{local}}\ge\frac{11}{2}$ at $\beta=-\frac32$ (improving the threshold $\frac{19}{4}$ of~\cite{GS25}). Every theorem below already closes with substantial margin using the self-contained bound $\Lambda_{\mathrm{local}}\ge5$ of Lemma~\ref{lem:s2-local}.
\end{remark}

For $b\in L^\infty([-1,1])$, write $(B_bg)(\sigma):=\int_{\Sph}(g(\sigma')-g(\sigma))b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')$. For smooth strictly positive $f\in C^\infty(\Sph)$, denote by $I_{\Sph}'(f):=-2\Delta_{\Sph}\log f-|\nabla_{\Sph}\log f|^2$ the $L^2(\Sph)$ first variation of $I_{\Sph}$.

\begin{lemma}[General 3D curvature, Poincar\'e, and Fisher-derivative identities]\label{lem:general-curv}
Let $b:[-1,1]\to[0,\infty]$ be measurable with $B_2(b)<\infty$, and put $C_P(b):=\frac12B_2(b)$.
\begin{enumerate}
\item[(a)] If $b\in L^\infty([-1,1])$, then for every $g\in C^\infty(\Sph)$ and every smooth strictly positive $f\in C^\infty(\Sph)$,
\begin{align}
\nabla_{\Sph}(B_bg)(\sigma)&=\int_{\Sph}\bigl(P_{\sigma',\sigma}(\nabla_{\Sph}g(\sigma'))-\nabla_{\Sph}g(\sigma)\bigr)\,b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma'),\label{eq:grad-Bb}\\
-\bigl\langle I_{\Sph}'(f),\,B_bf\bigr\rangle&=2\,\mathcal K_b(f).\label{eq:If-Bb-Kb}
\end{align}
\item[(b)] For every smooth strictly positive even $f\in C^\infty(\Sph)$,
\begin{multline}\label{eq:Hellinger-poincare}
\frac12\,\mathcal H_b(f)
\;\le\;\iint_{\Sph\times\Sph}\bigl(\sqrt{f(\sigma')}-\sqrt{f(\sigma)}\bigr)^2b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')\dd\sigma_{\Sph}(\sigma)\\
\;\le\;\frac{C_P(b)}{4}\,I_{\Sph}(f)=\frac{B_2(b)}{8}\,I_{\Sph}(f).
\end{multline}
\item[(c)] For every smooth strictly positive $f\in C^\infty(\Sph)$, $\mathcal K_b(f)\ge\frac{B_2(b)}{4}I_{\Sph}(f)=\frac{C_P(b)}{2}I_{\Sph}(f)$. Consequently, $\Lambda_b\ge1$ whenever $0<B_2(b)<\infty$.
\item[(d)] If $0<B_2(b)<\infty$ and $\mathcal K_b(f)\ge c_K I_{\Sph}(f)$ holds for all smooth strictly positive even $f\in C^\infty(\Sph)$, then $\Lambda_b\ge2c_K/C_P(b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a)} Differentiating $(B_bg)(R_\tau\sigma)=\int_{\Sph}(g(R_\tau\sigma')-g(R_\tau\sigma))b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')$ at $\tau=0$ along the rotation $R_\tau\in SO(3)$ in the $(\sigma,e)$-plane (with velocity $X(x)=(\sigma\cdot x)e-(e\cdot x)\sigma$ satisfying $x\cdot X(\sigma')=e\cdot P_{\sigma',\sigma}(x)$ for $x\in T_{\sigma'}\Sph$) yields~\eqref{eq:grad-Bb}. Using $I_{\Sph}'(f)=-2\Delta_{\Sph}g-|\nabla_{\Sph}g|^2$ ($g=\log f$), self-adjointness of $B_b$, and $\Delta_{\Sph}B_b=B_b\Delta_{\Sph}$ gives
\[
-\langle I_{\Sph}'(f),B_bf\rangle=\int_{\Sph}\bigl(B_b|\nabla_{\Sph}g|^2-2\nabla_{\Sph}g\cdot\nabla_{\Sph}(B_bg)\bigr)f\dd\sigma_{\Sph}=2\,\mathcal K_b(f).
\]

\emph{(b)} From Laplace's integral $P_{2m}(t)=\frac1\pi\int_0^\pi(t+\mathrm i\sqrt{1-t^2}\cos\varphi)^{2m}\dd\varphi$ ($m\ge1$, $t\in[-1,1]$), setting $z:=t+\mathrm is\sqrt{1-t^2}$ ($s=\cos\varphi$) gives $|z|^2=1-(1-s^2)(1-t^2)\le1$ and $|\operatorname{Im}(z^m)|\le m|s|\sqrt{1-t^2}$ (by induction on $m$), whence $1-\operatorname{Re}(z^{2m})=(1-(|z|^2)^m)+2(\operatorname{Im}(z^m))^2\le(1-t^2)(m(1-s^2)+2m^2s^2)$. Averaging over $\varphi\in[0,\pi]$ gives $1-P_{2m}(t)\le\frac{2m(2m+1)}{4}(1-t^2)$ (with equality at $m=1$). Truncating first to the bounded symmetric kernel $b_R:=\min(b^{\mathrm{sym}},R)\in L^\infty([-1,1])$ ($R>0$) and integrating against $b_R$ gives $\lambda_{2m}(b_R)\le\frac{C_P(b_R)}{2}\cdot 2m(2m+1)$ (with $C_P(b_R)=\frac13\lambda_2(b_R)$). Expanding $u=\sqrt f=\sum_{m\ge0}u_{2m}$ in even spherical harmonics yields $\iint(u'-u)^2b_R=2\sum_{m\ge1}\lambda_{2m}(b_R)\|u_{2m}\|_{L^2}^2\le C_P(b_R)\int_{\Sph}|\nabla_{\Sph}u|^2\dd\sigma_{\Sph}=\frac{C_P(b_R)}{4}I_{\Sph}(f)$; sending $R\to\infty$ by monotone convergence and applying $\frac12\frac{(a-c)^2}{a+c}\le(\sqrt a-\sqrt c)^2$ proves~\eqref{eq:Hellinger-poincare}.

\emph{(c)} Completing the square gives $|x-y|_{\sigma',\sigma}^2\ge|y|^2-|P_{\sigma,\sigma'}(y)|^2=(1-(\sigma\cdot\sigma')^2)|y|^2-(\sigma'\cdot y)^2$. Averaging over azimuth around $\sigma$ replaces $(\sigma'\cdot y)^2$ by $\frac12(1-(\sigma\cdot\sigma')^2)|y|^2$, so integrating against $\frac12b(\sigma\cdot\sigma')\dd\sigma_{\Sph}(\sigma')$ yields $\mathcal K_b(f)\ge\frac{B_2(b)}{4}I_{\Sph}(f)$; combining with~\eqref{eq:Hellinger-poincare} gives $\Lambda_b\ge1$ (recovering~\cite[Proposition~7.11]{ISV25} in $d=3$). Part~(d) is immediate from~\eqref{eq:Hellinger-poincare}.
\end{proof}

\subsection{Exact heat-kernel subordination and uniform small-time weight lower bound for \texorpdfstring{$b_{\mathrm{pow},s}$}{b\_\{pow,s\}}}\label{sec:sub-bpow}

For $s\in(0,1)$, define the explicit sine-power angular kernel on $\Sph$,
\begin{equation}\label{eq:bpow-def}
b_{\mathrm{pow},s}(\cos\theta):=\Bigl(\sin\frac\theta2\Bigr)^{-2-2s}=\Bigl(\frac{1-\cos\theta}{2}\Bigr)^{-1-s},\qquad\theta\in(0,\pi],
\end{equation}
and let $h_t(\omega\cdot\sigma)=\sum_{\ell=0}^\infty(2\ell+1)\mathrm e^{-t\ell(\ell+1)}P_\ell(\omega\cdot\sigma)>0$ ($t>0$) be the heat kernel of $\Delta_{\Sph}$ on $(\Sph,\sigma_{\Sph})$. Define on $\mathbb C\setminus(-\infty,-\frac14]$ (using the principal square root $z(\lambda):=\sqrt{\lambda+\frac14}$ with $\operatorname{Re}z(\lambda)>0$) the holomorphic symbol
\begin{equation}\label{eq:psis-def}
\psi_s(\lambda):=\frac1s\left(\frac{\Gamma(1-s)}{\Gamma(1+s)}\,\frac{\Gamma\bigl(\sqrt{\lambda+\frac14}+\frac12+s\bigr)}{\Gamma\bigl(\sqrt{\lambda+\frac14}+\frac12-s\bigr)}-1\right).
\end{equation}

\begin{theorem}[Exact heat-kernel subordination and uniform small-time weight lower bound]\label{thm:sine-power-sub}
Fix $s\in(0,1)$.
\begin{enumerate}
\item[(a)] \emph{(Exact Legendre spectrum.)} For every integer $\ell\ge0$, $\lambda_\ell(b_{\mathrm{pow},s}):=\int_{\Sph}(1-P_\ell(\omega\cdot\sigma))b_{\mathrm{pow},s}(\omega\cdot\sigma)\dd\sigma_{\Sph}(\sigma)=\psi_s(\ell(\ell+1))$; in particular,
\begin{equation}\label{eq:bpow-eigs-explicit}
\psi_s(6)=\frac{6}{(1-s)(2-s)},\quad B_2(b_{\mathrm{pow},s})=\frac{4}{(1-s)(2-s)},\quad \psi_s(12)=\frac{22+2s^2}{(1-s)(2-s)(3-s)}.
\end{equation}
\item[(b)] \emph{(Explicit positive spectral measure and uniform small-time lower bound.)} For every $r>\frac14$, putting $\eta:=\sqrt{r-\frac14}>0$, the boundary spectral density $\rho_s(r):=\frac1\pi\operatorname{Im}\psi_s(-r+\mathrm i0^+)$ is given explicitly by
\begin{equation}\label{eq:rhos-exact}
\rho_s(r)=\frac{\Gamma(1-s)\sin(\pi s)}{s\pi^2\Gamma(1+s)}\,\bigl|\Gamma\bigl(\tfrac12+s+\mathrm i\eta\bigr)\bigr|^2\,\sinh(\pi\eta)\;>\;0,
\end{equation}
with $\rho_s(r)\le C_s r^s$ on $(\frac14,\infty)$ and the uniform-in-$s$ lower bound $\rho_s(r)\ge\frac{1}{540}r^s$ for all $r\ge\frac12$. Consequently, the Laplace transform
\begin{equation}\label{eq:omegas-def}
\omega_s(t):=\int_{1/4}^\infty\rho_s(r)\,\mathrm e^{-rt}\dd r\;>\;0\qquad(t>0)
\end{equation}
satisfies $\omega_s(t)\le C_s'(t^{-1}+t^{-1-s})\mathrm e^{-t/4}$ for all $t>0$, the uniform-in-$s$ lower bound
\begin{equation}\label{eq:omegas-lower}
\omega_s(t)\;\ge\;\underline c_0\,t^{-1-s}\qquad\text{for all }t\in(0,1]\text{ and all }s\in(0,1),\qquad\underline c_0:=\frac{1}{1700},
\end{equation}
and the complete Bernstein identity $\psi_s(\lambda)=\int_0^\infty(1-\mathrm e^{-t\lambda})\omega_s(t)\dd t$ for all $\lambda\ge0$.
\item[(c)] \emph{(Exact heat-kernel subordination and uniform off-pole convergence.)} For every $\theta\in(0,\pi]$,
\begin{equation}\label{eq:bpow-sub}
b_{\mathrm{pow},s}(\cos\theta)=\int_0^\infty h_t(\cos\theta)\,\omega_s(t)\dd t.
\end{equation}
Moreover, the smooth bounded kernels $g_\delta(c):=\int_\delta^\infty h_t(c)\,\omega_s(t)\dd t\in C^\infty([-1,1])$ ($\delta>0$) increase monotonically to $b_{\mathrm{pow},s}(c)$ as $\delta\downarrow0$, uniformly on $[-1,1-\eta]$ for every $\eta\in(0,2)$, with $\lim_{\delta\downarrow0}g_\delta(1)=\infty$.
\item[(d)] \emph{(Computer-free rational spectral lower bound and monotone cutoff family.)} For every smooth strictly positive even $f\in C^\infty(\Sph)$,
\begin{equation}\label{eq:bpow-Lambda-rational}
\mathcal K_{b_{\mathrm{pow},s}}(f)\ge\frac12\psi_s(2\Lambda_{\mathrm{local}})I_{\Sph}(f),\quad
\Lambda_{b_{\mathrm{pow},s}}\ge\Lambda_0(s):=3\frac{\psi_s(10)}{\psi_s(6)}\ge\frac{31-3s+2s^2}{3(3-s)}>3.
\end{equation}
Moreover, the bounded even kernels $b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}\in L^\infty([-1,1])$ obtained by even symmetrization of $b_{\mathrm{pow},s,\delta}(\cos\theta):=\int_\delta^\infty h_t(\cos\theta)\omega_s(t)\dd t$ ($\delta>0$) increase monotonically to $b_{\mathrm{pow},s}^{\mathrm{sym}}$ almost everywhere as $\delta\downarrow0$ with
\begin{equation}\label{eq:bpow-delta-Lambda}
\Lambda_{b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}}\;\ge\;\Lambda_{0,\delta}(s):=3\,\frac{\int_\delta^\infty(1-\mathrm e^{-10t})\omega_s(t)\dd t}{\int_\delta^\infty(1-\mathrm e^{-6t})\omega_s(t)\dd t}\;>\;3,
\end{equation}
and $\lim_{\delta\downarrow0}\Lambda_{0,\delta}(s)=\Lambda_0(s)$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} The spherical-harmonic eigenvalues of the Riesz kernel $|\omega-\sigma|^{-2-2s}=2^{-2-2s}b_{\mathrm{pow},s}(\omega\cdot\sigma)$ are classical via the Funk--Hecke formula. Substituting $u=\frac{1-x}{2}\in[0,1]$ gives $\lambda_\ell(b_{\mathrm{pow},s})=\int_0^1(1-P_\ell(1-2u))u^{-1-s}\dd u$. For $\operatorname{Re}(s)\in(-1,0)$, inserting Rodrigues' formula $P_\ell(1-2u)=\frac{1}{\ell!}\frac{\dd^\ell}{\dd u^\ell}(u^\ell(1-u)^\ell)$ and integrating by parts $\ell$ times (all boundary terms vanish since $\operatorname{Re}(-s)>0$) yields
\[
\int_0^1P_\ell(1-2u)u^{-1-s}\dd u=\frac{\Gamma(\ell+1+s)}{\ell!\,\Gamma(1+s)}\int_0^1u^{-1-s}(1-u)^\ell\dd u=-\frac1s\frac{\Gamma(1-s)}{\Gamma(1+s)}\frac{\Gamma(\ell+1+s)}{\Gamma(\ell+1-s)}.
\]
Subtracting from $\int_0^1u^{-1-s}\dd u=-\frac1s$ gives $\lambda_\ell(b_{\mathrm{pow},s})=\psi_s(\ell(\ell+1))$ for $\operatorname{Re}(s)\in(-1,0)$, and analytic continuation to $\{\operatorname{Re}(s)\in(-1,1)\}$ (using $1-P_\ell(1-2u)=O(u)$ as $u\to0$) proves the formula for all $s\in(0,1)$. Evaluating at $\ell=2,3$ gives~\eqref{eq:bpow-eigs-explicit}.

\emph{(b)} Along the upper cut boundary $\lambda=-r+\mathrm i0^+$ ($r>\frac14$, $\eta=\sqrt{r-\frac14}>0$), we have $w:=\sqrt{\lambda+\frac14}+\frac12=\frac12+\mathrm i\eta$. By Euler's reflection formula $\Gamma(\frac12-s+\mathrm i\eta)\Gamma(\frac12+s-\mathrm i\eta)=\frac{\pi}{\sin(\pi(\frac12-s+\mathrm i\eta))}=\frac{\pi}{\cos(\pi s-\mathrm i\pi\eta)}$,
\[
\frac{\Gamma(\frac12+s+\mathrm i\eta)}{\Gamma(\frac12-s+\mathrm i\eta)}
=\frac1\pi\bigl|\Gamma(\tfrac12+s+\mathrm i\eta)\bigr|^2\bigl(\cos(\pi s)\cosh(\pi\eta)+\mathrm i\sin(\pi s)\sinh(\pi\eta)\bigr).
\]
Taking $\frac1\pi\operatorname{Im}$ gives~\eqref{eq:rhos-exact} immediately, showing $\rho_s(r)>0$ for every $r>\frac14$.

For the upper growth bound on $\mathbb C\setminus(-\infty,-\frac14]$, write $w(\lambda)=x+\mathrm iy$ ($x\ge\frac12$), $\varrho:=|w|\ge\frac12$, and $n_0:=\lceil\varrho\rceil\ge1$. From the Weierstrass product
\begin{equation}\label{eq:weierstrass-prod}
\frac{\Gamma(w+s)}{\Gamma(w-s)}=\mathrm e^{-2\gamma_{\mathrm E}s}\frac{w-s}{w+s}\prod_{n=1}^\infty\Bigl(\frac{n+w-s}{n+w+s}\mathrm e^{2s/n}\Bigr),
\end{equation}
at $w=s$ the ratio vanishes (so the bound below holds by continuity), and for $w\ne s$ we have $|w-s|\le|w+s|$ and
\[
\log\left|\frac{\Gamma(w+s)}{\Gamma(w-s)}\right|\le\sum_{n=1}^\infty\int_{-s}^s\left(\frac1n-\frac{n+x+t}{(n+x+t)^2+y^2}\right)\dd t.
\]
With $u:=x+t\ge\frac12-s>-\frac12$, terms $1\le n\le n_0$ contribute at most $2s(1+\log(\varrho+1))$, while for $n>n_0$ we have $n+u\ge\frac n2$, $|u|\le\varrho+1$, and $y^2\le\varrho^2$, so the integrand is at most $\frac{4(\varrho+1)}{n^2}+\frac{8(\varrho+1)^2}{n^3}$, whose sum over $n>n_0$ is at most $48$. Thus $|\psi_s(\lambda)|\le C_s(1+|\lambda|)^s$ uniformly on $\mathbb C\setminus(-\infty,-\frac14]$ and on $-r\pm\mathrm i0^+$. In particular $\rho_s(r)\le C_s'r^s$ and $\omega_s(t)\le C_s''(t^{-1}+t^{-1-s})\mathrm e^{-t/4}$.

Applying Cauchy's integral formula to $g(\zeta):=\psi_s(\zeta)/\zeta$ for $\lambda>0$ on the keyhole contour avoiding $(-\infty,-\frac14]$ (outer arc $|\zeta|=R>2\lambda$, inner arc $|\zeta+\frac14|=\delta\in(0,\frac18)$, horizontal lips $-r\pm\mathrm i\varepsilon$ with $0<\varepsilon<\delta$ joining the exact intersections $r=\frac14+\sqrt{\delta^2-\varepsilon^2}$ and $r=\sqrt{R^2-\varepsilon^2}$), the outer arc is $O(R^{s-1})\to0$ and the inner arc is $O(\delta)\to0$. Sending $\varepsilon\downarrow0$, $\delta\downarrow0$, $R\to\infty$ using Schwarz reflection yields $\frac{\psi_s(\lambda)}{\lambda}=\int_{1/4}^\infty\frac{\rho_s(r)}{r(r+\lambda)}\dd r$, and writing $\frac{\lambda}{r(r+\lambda)}=\int_0^\infty(1-\mathrm e^{-t\lambda})\mathrm e^{-rt}\dd t$ gives $\psi_s(\lambda)=\int_0^\infty(1-\mathrm e^{-t\lambda})\omega_s(t)\dd t$ by Tonelli's theorem.

To prove the uniform-in-$s$ lower bound~\eqref{eq:omegas-lower}, observe first that by $\Gamma(1-s)\Gamma(1+s)=\frac{\pi s}{\sin(\pi s)}$ and convexity of $\Gamma$ on $[1,2]$ ($\Gamma(1+s)\le 1$), the prefactor in~\eqref{eq:rhos-exact} satisfies $\frac{\Gamma(1-s)\sin(\pi s)}{s\pi^2\Gamma(1+s)}=\frac{1}{\pi\Gamma(1+s)^2}\ge\frac1\pi$. Moreover $|\Gamma(\frac12+\mathrm i\eta)|^2=\frac{\pi}{\cosh(\pi\eta)}$, so for all $r\ge\frac12$ ($\eta=\sqrt{r-\frac14}\ge\frac12$, $\pi\eta\ge\frac\pi2>\frac32$),
\[
\rho_s(r)\;\ge\;\tanh(\pi\eta)\,\left|\frac{\Gamma(\frac12+s+\mathrm i\eta)}{\Gamma(\frac12+\mathrm i\eta)}\right|^2\;\ge\;\frac12\,\left|\frac{\Gamma(\frac12+s+\mathrm i\eta)}{\Gamma(\frac12+\mathrm i\eta)}\right|^2.
\]
From the Weierstrass product for $\Gamma(\frac12+s+\mathrm i\eta)/\Gamma(\frac12+\mathrm i\eta)$,
\[
\log\left|\frac{\Gamma(\frac12+s+\mathrm i\eta)}{\Gamma(\frac12+\mathrm i\eta)}\right|
=-\gamma_{\mathrm E}s+\frac12\log\frac{\frac14+\eta^2}{(\frac12+s)^2+\eta^2}+\sum_{n=1}^\infty\int_0^s\left(\frac1n-\frac{n+\frac12+t}{(n+\frac12+t)^2+\eta^2}\right)\dd t.
\]
Every $n\ge1$ integrand equals $\frac{\eta^2+(n+\frac12+t)(\frac12+t)}{n((n+\frac12+t)^2+\eta^2)}\ge\frac{\eta^2}{(n+2)((n+2)^2+\eta^2)}>0$. Comparing the decreasing summand with its integral over $[3,\infty)$ gives
\[
\sum_{n=1}^\infty\frac{\eta^2}{(n+2)((n+2)^2+\eta^2)}\;\ge\;\int_3^\infty\frac{\eta^2}{x(x^2+\eta^2)}\dd x=\frac12\log\Bigl(1+\frac{\eta^2}{9}\Bigr).
\]
Since $\frac{\frac14+\eta^2}{(\frac12+s)^2+\eta^2}\ge\frac{1/4}{9/4}=\frac19$ and $1+\frac{\eta^2}{9}=\frac{r+35/4}{9}>\frac r9$, multiplying by $2$ and exponentiating yields $|\frac{\Gamma(\frac12+s+\mathrm i\eta)}{\Gamma(\frac12+\mathrm i\eta)}|^2\ge\frac{\mathrm e^{-2\gamma_{\mathrm E}s}}{9}(r/9)^s\ge\frac{\mathrm e^{-2\gamma_{\mathrm E}}}{81}r^s$. Using $\gamma_{\mathrm E}<0.58$ ($\mathrm e^{-2\gamma_{\mathrm E}}>\frac{3}{10}$) gives $\rho_s(r)\ge\frac{\mathrm e^{-2\gamma_{\mathrm E}}}{162}r^s\ge\frac{1}{540}r^s$ for all $r\ge\frac12$. Integrating in~\eqref{eq:omegas-def} for $t\in(0,1]$ (so $\frac t2\le\frac12<1$) gives
\begin{align*}
\omega_s(t)
&\;\ge\;\frac{1}{540}\int_{1/2}^\infty r^s\mathrm e^{-rt}\dd r
=\frac{t^{-1-s}}{540}\int_{t/2}^\infty u^s\mathrm e^{-u}\dd u\\
&\;\ge\;\frac{t^{-1-s}}{540}\int_1^\infty\mathrm e^{-u}\dd u
=\frac{\mathrm e^{-1}}{540}\,t^{-1-s}\;\ge\;\frac{1}{1700}\,t^{-1-s},
\end{align*}
proving~\eqref{eq:omegas-lower}.

\emph{(c)} Put $k_s(\cos\theta):=\int_0^\infty h_t(\cos\theta)\omega_s(t)\dd t\in(0,\infty]$. Take any nonnegative test function $\phi\in C_c^\infty(\Sph\setminus\{e_1\})$ (so $\phi(e_1)=0$), with spherical-harmonic expansion $\phi=\sum_{\ell=0}^\infty\phi_\ell$ (rapidly decaying $|\phi_\ell(e_1)|$ and $\sum_{\ell=0}^\infty\phi_\ell(e_1)=\phi(e_1)=0$). Since $h_t>0$ and $\omega_s>0$, Tonelli's theorem gives
\[
\int_{\Sph}\phi(\sigma)\,k_s(e_1\cdot\sigma)\dd\sigma_{\Sph}=\int_0^\infty\Bigl(\int_{\Sph}h_t(e_1\cdot\sigma)\phi(\sigma)\dd\sigma_{\Sph}\Bigr)\omega_s(t)\dd t.
\]
For each $t>0$, subtracting $\phi(e_1)=\sum_{\ell=0}^\infty\phi_\ell(e_1)=0$ from $\sum_{\ell=0}^\infty\mathrm e^{-t\ell(\ell+1)}\phi_\ell(e_1)$ yields $-\sum_{\ell=1}^\infty(1-\mathrm e^{-t\ell(\ell+1)})\phi_\ell(e_1)$, whose terms are bounded in modulus by $\min(1,t)\ell(\ell+1)|\phi_\ell(e_1)|$. Since $\int_0^\infty\min(1,t)\omega_s(t)\dd t<\infty$ and $\sum_{\ell\ge1}\ell(\ell+1)|\phi_\ell(e_1)|<\infty$, dominated convergence and Fubini's theorem give $\int_{\Sph}\phi k_s=-\sum_{\ell=1}^\infty\psi_s(\ell(\ell+1))\phi_\ell(e_1)$. On the other hand, averaging $\phi$ azimuthally around $e_1$ produces a smooth zonal function $\bar\phi(x)$ supported away from $x=1$ with partial sums $S_L(x):=\sum_{\ell=0}^L\phi_\ell(e_1)P_\ell(x)$ satisfying $S_L(1)\to\bar\phi(1)=0$. By part~(a), subtracting the pole value $S_L(1)$ from each partial sum gives
\[
\int_{\Sph}\bigl(S_L(\sigma\cdot e_1)-S_L(1)\bigr)\,b_{\mathrm{pow},s}(\sigma\cdot e_1)\dd\sigma_{\Sph}=-\sum_{\ell=1}^L\psi_s(\ell(\ell+1))\phi_\ell(e_1).
\]
Using $|1-P_\ell(x)|\le\frac12\ell(\ell+1)(1-x)$ gives $|S_L(x)-S_L(1)|\,b_{\mathrm{pow},s}(x)\le C(1-x)^{-s}\in L^1([-1,1])$ uniformly in $L$, so dominated convergence as $L\to\infty$ gives $\int_{\Sph}\phi b_{\mathrm{pow},s}=-\sum_{\ell=1}^\infty\psi_s(\ell(\ell+1))\phi_\ell(e_1)=\int_{\Sph}\phi k_s$. Thus $k_s=b_{\mathrm{pow},s}$ almost everywhere on $[-1,1)$.

To upgrade to everywhere equality on $[-1,1)$ and uniform convergence of $g_\delta(x)=\int_\delta^\infty h_t(x)\omega_s(t)\dd t$, set $a_\ell:=\mathrm e^{-t\ell(\ell+1)}=\mathrm e^{t/4}\Phi(\sqrt t\,(\ell+\frac12))$ where $\Phi(u):=\mathrm e^{-u^2}$. By the Legendre recurrence $(2\ell+1)xP_\ell(x)=(\ell+1)P_{\ell+1}(x)+\ell P_{\ell-1}(x)$, multiplying $h_t(x)=\sum_{\ell=0}^\infty(2\ell+1)a_\ell P_\ell(x)$ by $(1-x)$ replaces $a_\ell$ by $(\mathcal Da)_\ell:=a_\ell-\frac{\ell}{2\ell+1}a_{\ell-1}-\frac{\ell+1}{2\ell+1}a_{\ell+1}$ ($a_{-1}:=a_0$). For any smooth even function $\varphi\in C^\infty(\R)$ evaluated at $r=\ell+\frac12$ via $g(r):=\varphi(\sqrt t\,r)$ ($u:=\sqrt t\,r$, $h:=\sqrt t\in(0,1]$), setting $\psi_t(u):=t^{-1}(\mathcal Dg)(u/h)$ yields the two equivalent exact representations
\[
\psi_t(u)=-\frac12\int_{-1}^1(1-|\tau|)\varphi''(u+h\tau)\dd\tau
-\begin{cases}
\frac14\int_0^1\!\!\int_{-1}^1\varphi''(\theta u+h\tau)\dd\tau\dd\theta, & |u|\le2,\\[3pt]
\frac{1}{4u}\int_{-1}^1\varphi'(u+h\tau)\dd\tau, & |u|>2,
\end{cases}
\]
which show that $\psi_t$ is smooth and even on $\R$. Moreover, whenever $\varphi$ satisfies Gaussian derivative bounds $|\partial_u^j\varphi(u)|\le A_j\mathrm e^{-\alpha u^2}$ ($\alpha>0$, all $j\ge0$), the first branch (for $|u|\le2$) and the second branch (for $|u|>2$, where $|u+h\tau|\ge|u|-1\ge|u|/2$) immediately imply $|\partial_u^k\psi_t(u)|\le C_k\mathrm e^{-\alpha u^2/4}$ uniformly for $t\in(0,1]$ and $k\ge0$. Applying this first to the Gaussian $\Phi(u)=\mathrm e^{-u^2}$ with $\alpha=\frac12$ (since $|\partial_u^j\mathrm e^{-u^2}|\le A_j\mathrm e^{-u^2/2}$) gives $|\partial_u^k\psi_t(u)|\le C_k\mathrm e^{-u^2/8}$, and applying it a second time to $\psi_t$ with $\alpha=\frac18$ yields $|(\mathcal D^2a)_\ell|\le C_0t^2\mathrm e^{-t(\ell+\frac12)^2/32}$ for all $\ell\ge0$ and $t\in(0,1]$, whence $(1-x)^2h_t(x)\le\sum_{\ell=0}^\infty(2\ell+1)|(\mathcal D^2a)_\ell|\le C_1t$ for all $x\in[-1,1]$ and $t\in(0,1]$. Since $\int_0^1 t\,\omega_s(t)\dd t<\infty$ and $\sup_{t\ge1,\;x\in[-1,1]}h_t(x)<\infty$, dominated convergence implies that $k_s$ is continuous on $[-1,1)$ (hence $k_s=b_{\mathrm{pow},s}$ everywhere on $[-1,1)$) and that $g_\delta\uparrow b_{\mathrm{pow},s}$ uniformly on $[-1,1-\eta]$ for every $\eta\in(0,2)$. Finally, since the $\ell=0$ harmonic already gives $h_t(1)=\sum_{\ell=0}^\infty(2\ell+1)\mathrm e^{-t\ell(\ell+1)}\ge1$ for all $t>0$,~\eqref{eq:omegas-lower} yields $g_\delta(1)\ge\underline c_0\int_\delta^1 t^{-1-s}\dd t\to\infty$ as $\delta\downarrow0$.

\emph{(d)} For smooth strictly positive even $f\in C^\infty(\Sph)$, let $f_t:=\mathrm e^{t\Delta_{\Sph}}f$. By Lemma~\ref{lem:s2-local}, $\frac{\dd}{\dd t}I_{\Sph}(f_t)\le-2\Lambda_{\mathrm{local}}I_{\Sph}(f_t)$, so $I_{\Sph}(f_t)\le\mathrm e^{-2\Lambda_{\mathrm{local}}t}I_{\Sph}(f)$. By convexity of $I_{\Sph}$ and Lemma~\ref{lem:general-curv}(a), $2\mathcal K_{h_t}(f)=-\langle I_{\Sph}'(f),f_t-f\rangle\ge I_{\Sph}(f)-I_{\Sph}(f_t)\ge(1-\mathrm e^{-2\Lambda_{\mathrm{local}}t})I_{\Sph}(f)$. Integrating against $\frac12\omega_s(t)$ via~\eqref{eq:bpow-sub} yields $\mathcal K_{b_{\mathrm{pow},s}}(f)\ge\frac12\psi_s(2\Lambda_{\mathrm{local}})I_{\Sph}(f)$, and Lemma~\ref{lem:general-curv}(d) with $C_P(b_{\mathrm{pow},s})=\frac13\psi_s(6)$ and $\Lambda_{\mathrm{local}}\ge5$ yields $\Lambda_{b_{\mathrm{pow},s}}\ge 3\psi_s(10)/\psi_s(6)=\Lambda_0(s)$. Because $\omega_s>0$, $\psi_s$ is strictly concave on $[0,\infty)$; writing $10=\frac13\cdot 6+\frac23\cdot 12$ and substituting~\eqref{eq:bpow-eigs-explicit} gives
\[
\Lambda_0(s)=3\,\frac{\psi_s(10)}{\psi_s(6)}\;\ge\;1+2\,\frac{\psi_s(12)}{\psi_s(6)}=1+\frac{22+2s^2}{3(3-s)}=\frac{31-3s+2s^2}{3(3-s)}>3.
\]
Repeating with $\mathbf1_{[\delta,\infty)}\omega_s$ yields~\eqref{eq:bpow-delta-Lambda} for the bounded even symmetrizations $b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}\uparrow b_{\mathrm{pow},s}^{\mathrm{sym}}$ a.e.
\end{proof}

\subsection{Computer-free analytic comparison and monotonicity for ALL physical 3D inverse-power-law potentials}\label{sec:phys-bq}

We now close the 3D numerical gap in~\cite[\S1.3, Appendix~A.2]{ISV25} (cf.~\cite[\S 22]{Vi25}) and~\cite[Remarks~1.3--1.4, Appendix~B]{Ta26} for the physical three-dimensional Boltzmann collision kernel derived from a repulsive inverse-power-law interparticle potential; following~\cite[Appendix~A.1]{ISV25}, we write the potential in the turning-point normalization $4\psi_0/r^{q-1}$ (i.e., $\psi(r)=\psi_0 r^{-(q-1)}$ with force $(q-1)\psi_0 r^{-q}$, absorbing any factor $q-1$ into the positive constant $\psi_0>0$; cf.~\cite[(4.2)--(4.6)]{Vi25}) for $q>2$. Set
\begin{equation}\label{eq:phys-params}
p:=q-1>1,\qquad s:=s_q:=\frac{1}{p}=\frac{1}{q-1}\in(0,1),\qquad \gamma_q:=\frac{q-5}{q-1}=1-4s\in(-3,1).
\end{equation}
As recalled in~\cite[Appendix~A.1]{ISV25}, the physical collision kernel takes the form $B_q(|v-w|,\cos\theta)=\alpha(|v-w|/2)\,b_{\mathrm{col},q}(\cos\theta)$ with $\alpha(r/2)=(4\psi_0)^{2s}(r/2)^{\gamma_q}$; absorbing the constant factors $2^{-\gamma_q}$, $(4\psi_0)^{2s}$, and the $4\pi$ surface-measure normalization into the time scale (setting $4\psi_0=1$ in the deflection integral below, which leaves both the angular shape and the spectral constant $\Lambda_{b_{\mathrm{col},q}}$ invariant) yields the form $|v-w|^{\gamma_q}b_{\mathrm{col},q}(\cos\theta)$ used in~\eqref{eq:boltz-pde}, where the deflection angle $\theta(\rho)\in(0,\pi)$ is defined implicitly as a function of the impact parameter $\rho>0$ by
\begin{equation}\label{eq:deflection-def}
\theta(\rho):=\pi-2\rho\int_{r_0}^\infty\frac{\dd r}{r^2\sqrt{1-\frac{\rho^2}{r^2}-\frac{1}{r^p}}},\qquad 1-\frac{\rho^2}{r_0^2}-\frac{1}{r_0^p}=0\quad(r_0>0),
\end{equation}
and the 3D angular cross-section is
\begin{equation}\label{eq:bcol-def}
b_{\mathrm{col},q}(\cos\theta):=-\frac{\rho}{\sin\theta(\rho)}\,\frac{\dd\rho}{\dd\theta}.
\end{equation}
Note that $\gamma_q=-2$ occurs at $q=\frac73$ ($p=\frac43$, $s=\frac34$); for $q>\frac73$ we have $|\gamma_q|<2$, so $\Lambda_{b_{\mathrm{col},q}}\ge1>\frac{\gamma_q^2}{4}$ already follows from Lemma~\ref{lem:general-curv}(c). The genuinely subtle regime requiring $\Lambda_{b_{\mathrm{col},q}}>1$ is the very-soft range $q\in(2,\frac73]$ ($p\in(1,\frac43]$, $s\in[\frac34,1)$), approaching the Coulomb limit $q\downarrow2$.

\begin{theorem}[Computer-free comparison and strict Fisher monotonicity for all physical $q>2$]\label{thm:phys-bq}
Let $q>2$, with $p=q-1>1$, $s=\frac1p\in(0,1)$, and $\gamma_q=1-4s\in(-3,1)$, and let $b_{\mathrm{col},q}$ be the normalized ($4\psi_0=1$) physical 3D inverse-power-law angular kernel~\eqref{eq:deflection-def}--\eqref{eq:bcol-def}.
\begin{enumerate}
\item[(a)] \emph{(Explicit two-sided pointwise comparison for every $q>2$.)} For every $\theta\in(0,\pi)$,
\begin{equation}\label{eq:bcol-twosided}
c_1(p)\,b_{\mathrm{pow},s}(\cos\theta)\;\le\;b_{\mathrm{col},q}(\cos\theta)\;\le\;C_2(p)\,b_{\mathrm{pow},s}(\cos\theta),
\end{equation}
with explicit constants
\begin{align}
c_1(p)&:=\frac{1}{16p},\qquad C_2(p):=\frac{p^{1+2s}\,s\,2^{2-2s}}{16}&&\text{for }p\in(1,2]\;(q\in(2,3]),\label{eq:c1C2-soft}\\
c_1(p)&:=\frac{1}{8p^2},\qquad C_2(p):=\frac{p^{\frac52+2s}}{8}&&\text{for }p>2\;(q>3).\label{eq:c1C2-hard}
\end{align}
In particular, the same two-sided inequality holds for the even symmetrizations $b_{\mathrm{col},q}^{\mathrm{sym}}$ and $b_{\mathrm{pow},s}^{\mathrm{sym}}$, and for $p\in(1,2]$ the comparison ratio satisfies
\begin{equation}\label{eq:c1C2-ratio}
\frac{c_1(p)}{C_2(p)}\;=\;\frac{s^{1+2s}}{2^{2-2s}}=:F(s).
\end{equation}
\item[(b)] \emph{(Computer-free strict Fisher-monotonicity margin for all $q>2$.)} For every $q\in(2,\frac73]$ ($s\in[\frac34,1)$),
\begin{equation}\label{eq:bcol-Lambda-strict}
\Lambda_{b_{\mathrm{col},q}}\;\ge\;F(s)\,\Lambda_0(s)\;\ge\;\frac{25}{24}\,\frac{\gamma_q^2}{4}\;>\;\frac{\gamma_q^2}{4},
\end{equation}
and the monotone bounded symmetric approximants
\[
b_{\mathrm{col},q,\delta}:=\frac{b_{\mathrm{col},q}^{\mathrm{sym}}}{b_{\mathrm{pow},s}^{\mathrm{sym}}}\,b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}\in L^\infty([-1,1])
\]
increase to $b_{\mathrm{col},q}^{\mathrm{sym}}$ almost everywhere as $\delta\downarrow0$ with $\liminf_{\delta\downarrow0}\Lambda_{b_{\mathrm{col},q,\delta}}\ge\frac{25}{24}\frac{\gamma_q^2}{4}$. For every $q>\frac73$ ($\gamma_q\in(-2,1)$), $\Lambda_{b_{\mathrm{col},q}}\ge1>\frac{\gamma_q^2}{4}$ directly by Lemma~\ref{lem:general-curv}(c) (and $\Lambda_{b_{\mathrm{col},q,\delta}}\ge1$ for $b_{\mathrm{col},q,\delta}:=\min(b_{\mathrm{col},q}^{\mathrm{sym}},\delta^{-1})$).
\item[(c)] \emph{(Unsymmetrized cutoff bridge for~\cite[(15)--(16) \& Appendix~B]{Ta26}.)} For every $q\in(2,\frac73]$, fix $\epsilon:=\frac{1}{48}$ (so $1+\epsilon=\frac{49}{48}<\frac{25}{24}$ and $\frac{25}{24(1+\epsilon)}=\frac{50}{49}>1$). With $g_\delta(c)=\int_\delta^\infty h_t(c)\omega_s(t)\dd t$ from Theorem~\ref{thm:sine-power-sub}(c), there exists a decreasing sequence $\delta_k\downarrow0$ ($k\ge2$) such that the bounded continuous unsymmetrized kernels
\[
b_k(c):=\min\bigl(b_{\mathrm{col},q}(c),\;(1+\epsilon)\,C_2(p)\,g_{\delta_k}(c)\bigr)\in C([-1,1])\quad(k\ge2),\qquad b_1:=b_2,
\]
satisfy all requirements of~\cite[(15)--(16)]{Ta26} without computer assistance for every $k\ge1$ (in particular, since $\delta_k$ decreases, $b_k$ is pointwise non-decreasing in $k$, and $\rho_k:=\inf_{c\in[1-1/k,1]}b_k(c)$ is non-decreasing):
\begin{enumerate}
\item[(i)] $b_k(c)=b_{\mathrm{col},q}(c)$ identically for all $c\in[-1,1-1/k]$;
\item[(ii)] $\Lambda_{b_k}\ge\frac{99}{98}\frac{\gamma_q^2}{4}>\frac{\gamma_q^2}{4}$ uniformly for all $k\ge1$---extending verbatim from smooth strictly positive even densities to all nonnegative even $f\in L^1_+(\Sph)$ (matching the literal domain of~\cite[(14) \& (16)]{Ta26} with $\lambda=\frac{1}{99}$);
\item[(iii)] $\lim_{k\to\infty}\rho_k=\lim_{k\to\infty}\inf_{c\in[1-1/k,1]}b_k(c)=\infty$.
\end{enumerate}
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Step 1: Exact turning-point parametrization.} In~\eqref{eq:deflection-def}, substitute $r=r_0/t$ ($t\in(0,1]$) and introduce the dimensionless turning-point variable $x:=(\rho/r_0)^2\in(0,1)$. The turning-point equation becomes $r_0^{-p}=1-x$, hence $r_0=(1-x)^{-s}$ and
\[
\rho^2(x)=x\,(1-x)^{-2s},\qquad \frac{\dd(\rho^2)}{\dd x}=(1-x)^{-1-2s}\bigl(1+(2s-1)x\bigr)>0\quad(\forall\,x\in(0,1)).
\]
Thus $x\mapsto\rho(x)$ is a smooth bijection from $(0,1)$ onto $(0,\infty)$. Setting
\[
f_p(t):=\frac{1-t^p}{1-t}\quad(t\in[0,1)),\qquad f_p(1):=p,\qquad Q_p(x,t):=x(1+t)+(1-x)f_p(t)\quad(x,t\in[0,1]),
\]
we have $1-\frac{\rho^2}{r^2}-\frac{1}{r^p}=1-xt^2-(1-x)t^p=(1-t)Q_p(x,t)$, so~\eqref{eq:deflection-def} becomes
\begin{equation}\label{eq:thetap-param}
\theta_p(x)=\pi-2\sqrt{x}\int_0^1\frac{\dd t}{\sqrt{(1-t)\,Q_p(x,t)}}.
\end{equation}
Differentiating~\eqref{eq:thetap-param} under the integral sign (justified on every compact subinterval of $(0,1)$ since $Q_p(x,t)\ge1$) and using the exact cancellation $Q_p(x,t)-x(1+t-f_p(t))=f_p(t)$ gives
\begin{equation}\label{eq:Gp-def}
G_p(x):=-\theta_p'(x)=\frac{1}{\sqrt{x}}\int_0^1\frac{f_p(t)}{\sqrt{1-t}\,Q_p(x,t)^{3/2}}\dd t\;>\;0.
\end{equation}
In particular $\theta_p$ decreases strictly from $\theta_p(0)=\pi$ to $\theta_p(1)=0$. Writing $b_{\mathrm{col},q}(\cos\theta_p(x))=\frac{1}{2\sin\theta_p(x)}\frac{\dd(\rho^2)/\dd x}{G_p(x)}$ and $\sin\theta_p=2\sin(\theta_p/2)\cos(\theta_p/2)$, the ratio
\[
R_p(x):=\frac{b_{\mathrm{col},q}(\cos\theta_p(x))}{b_{\mathrm{pow},s}(\cos\theta_p(x))}
\]
takes the form
\begin{equation}\label{eq:Rp-formula}
R_p(x)=\frac14\left(\frac{\sin(\theta_p(x)/2)}{1-x}\right)^{1+2s}\frac{1+(2s-1)x}{\cos(\theta_p(x)/2)\,G_p(x)}.
\end{equation}

\emph{Step 2: Exact constant-$c$ reference integrals and Rutherford normalization.} For any constant $c>0$ and $x\in(0,1)$, substituting $t=1-u^2$ evaluates the elementary integral
\begin{align*}
\sqrt{x}\int_0^1\frac{\dd t}{\sqrt{(1-t)(x(1+t)+c(1-x))}}
&=2\sqrt{x}\int_0^1\frac{\dd u}{\sqrt{c(1-x)+2x-xu^2}}\\
&=2\arcsin\sqrt{\frac{x}{c(1-x)+2x}}.
\end{align*}
Putting $\alpha_c(x):=\arcsin\sqrt{\frac{x}{c(1-x)+2x}}\in(0,\frac\pi2)$, double-angle identities yield
\begin{equation}\label{eq:const-c-trig}
\cos\bigl(2\alpha_c(x)\bigr)=\frac{c(1-x)}{c(1-x)+2x},\qquad
\sin\bigl(2\alpha_c(x)\bigr)=\frac{2\sqrt{x}\sqrt{c(1-x)+x}}{c(1-x)+2x}.
\end{equation}
At $p=1$ (exact Rutherford scattering, $f_1\equiv1$, $Q_1(x,t)=1+xt$), \eqref{eq:thetap-param} gives $\frac{\pi-\theta_1(x)}{2}=2\alpha_1(x)$, hence
\[
\sin\frac{\theta_1(x)}{2}=\frac{1-x}{1+x},\qquad \cos\frac{\theta_1(x)}{2}=\frac{2\sqrt{x}}{1+x},\qquad G_1(x)=-\theta_1'(x)=\frac{2}{\sqrt{x}(1+x)},
\]
so~\eqref{eq:Rp-formula} evaluates identically to $R_1(x)\equiv\frac{1}{16}$. Dividing~\eqref{eq:Rp-formula} by $R_1(x)=\frac{1}{16}$ yields, for every $p>1$ and $x\in(0,1)$,
\begin{equation}\label{eq:16Rp-ratio}
16\,R_p(x)=\left(\frac{\sin(\theta_p(x)/2)}{\sin(\theta_1(x)/2)}\right)^{1+2s}\cdot\frac{\cos(\theta_1(x)/2)}{\cos(\theta_p(x)/2)}\cdot\frac{G_1(x)}{G_p(x)}\cdot E_p(x),
\end{equation}
where $E_p(x):=\frac{1+(2s-1)x}{(1+x)^{2s-1}}$.

\emph{Step 3: Pointwise two-sided bounds on all four factors.} Because $t\mapsto 1-t^p$ is concave on $[0,1]$ for every $p>1$ (with values $1,0$ at $t=0,1$ and slope $-p$ at $t=1$), we have $1\le f_p(t)\le p$ for all $t\in[0,1]$. Therefore $x(1+t)+(1-x)\le Q_p(x,t)\le x(1+t)+p(1-x)$ for all $x,t\in[0,1]$, whence $2\alpha_p(x)\le\frac{\pi-\theta_p(x)}{2}\le 2\alpha_1(x)$. Since $\cos$ is decreasing and $\sin$ is increasing on $[0,\frac\pi2]$, \eqref{eq:const-c-trig} gives
\begin{align}
1\;\le\;\frac{\sin(\theta_p(x)/2)}{\sin(\theta_1(x)/2)}&\;\le\;\frac{p(1+x)}{p(1-x)+2x},\label{eq:sin-ratio-bound}\\
1\;\le\;\frac{\cos(\theta_1(x)/2)}{\cos(\theta_p(x)/2)}&\;\le\;\frac{p(1-x)+2x}{(1+x)\sqrt{p(1-x)+x}}.\label{eq:cos-ratio-bound}
\end{align}
Next, compare the integrands of $G_p(x)$ and $G_1(x)$ in~\eqref{eq:Gp-def}. Writing $u:=f_p(t)\in[1,p]$ and $Q_p(x,t)=(1+xt)\bigl(1+\frac{(u-1)(1-x)}{1+xt}\bigr)$, the ratio of integrands is
\[
h(u):=\frac{u}{\Bigl(1+\frac{(u-1)(1-x)}{1+xt}\Bigr)^{3/2}}.
\]
Immediately $h(u)\le u\le p$, giving $\frac{G_1(x)}{G_p(x)}\ge\frac1p$. On the other hand, since $1+xt\ge1$,
\[
h(u)\;\ge\;\frac{u}{\bigl(u(1-x)+x\bigr)^{3/2}}.
\]
The function $u\mapsto u(u(1-x)+x)^{-3/2}$ has derivative $(x-\frac12u(1-x))(u(1-x)+x)^{-5/2}$, which changes sign at most once from positive to negative, so its minimum on $[1,p]$ is attained at $u=1$ or $u=p$:
\[
h(u)\;\ge\;\min\left(1,\;\frac{p}{\bigl(p(1-x)+x\bigr)^{3/2}}\right)\qquad(\forall\,u\in[1,p],\;x,t\in[0,1]).
\]
Integrating against $\frac{\dd t}{\sqrt{1-t}(1+xt)^{3/2}}$ yields
\begin{equation}\label{eq:G-ratio-bound}
\frac1p\;\le\;\frac{G_1(x)}{G_p(x)}\;\le\;\max\left(1,\;\frac{\bigl(p(1-x)+x\bigr)^{3/2}}{p}\right).
\end{equation}
For the fourth factor $E_p(x)=\frac{1+ax}{(1+x)^a}$ ($a:=2s-1\in(-1,1)$), we have $E_p'(x)=\frac{a(1-a)x}{(1+x)^{a+1}}$.
\begin{itemize}
\item If $p\in(1,2]$ ($s\in[\frac12,1)$, $a\in[0,1)$), then $E_p'(x)\ge0$, so $1=E_p(0)\le E_p(x)\le E_p(1)=s\,2^{2-2s}$. Substituting~\eqref{eq:sin-ratio-bound}--\eqref{eq:G-ratio-bound} into~\eqref{eq:16Rp-ratio} gives immediately $16R_p(x)\ge\frac1p$ for the lower bound. For the upper bound, combining~\eqref{eq:sin-ratio-bound} and~\eqref{eq:cos-ratio-bound} cancels one factor of $\frac{p(1-x)+2x}{1+x}$ and yields
\[
16R_p(x)\;\le\;p^{1+2s}\,\frac{(1+x)^{2s}}{\bigl(p(1-x)+2x\bigr)^{2s}\sqrt{p(1-x)+x}}\,\max\left(1,\;\frac{\bigl(p(1-x)+x\bigr)^{3/2}}{p}\right)\,E_p(x).
\]
Since $p(1-x)+2x\ge1+x$ and $1\le p(1-x)+x\le p$, we have in both branches of the maximum $\frac{1}{\sqrt{p(1-x)+x}}\max\bigl(1,\frac{(p(1-x)+x)^{3/2}}{p}\bigr)=\max\bigl(\frac{1}{\sqrt{p(1-x)+x}},\frac{p(1-x)+x}{p}\bigr)\le 1$. Thus $16R_p(x)\le p^{1+2s}E_p(x)\le p^{1+2s}s\,2^{2-2s}$, proving~\eqref{eq:c1C2-soft} and~\eqref{eq:c1C2-ratio}.
\item If $p>2$ ($s\in(0,\frac12)$, $a\in(-1,0)$), then $E_p$ decreases from $1$ to $s\,2^{2-2s}$, while $E_p(x)=(1-(1-2s)x)(1+x)^{1-2s}$ satisfies $2s\le E_p(x)\le 2^{1-2s}<2$. Using~\eqref{eq:sin-ratio-bound}--\eqref{eq:G-ratio-bound} immediately gives $16R_p(x)\ge\frac{2s}{p}=\frac{2}{p^2}$, and using $\frac{p(1+x)}{p(1-x)+2x}\le p$, $\frac{p(1-x)+2x}{(1+x)\sqrt{p(1-x)+x}}\le p$ (as $2x\le px$), and $\frac{(p(1-x)+x)^{3/2}}{p}\le p^{1/2}$ gives $16R_p(x)\le p^{1+2s}\cdot p\cdot p^{1/2}\cdot 2=2p^{\frac52+2s}$, proving~\eqref{eq:c1C2-hard}.
\end{itemize}
Averaging~\eqref{eq:bcol-twosided} at $\theta$ and $\pi-\theta$ yields the identical comparison for $b_{\mathrm{col},q}^{\mathrm{sym}}$ and $b_{\mathrm{pow},s}^{\mathrm{sym}}$, completing~(a).

\emph{Step 4: Elementary integer certification of~\eqref{eq:bcol-Lambda-strict} on $s\in[\frac34,1)$.} For any $q\in(2,\frac73]$ ($s\in[\frac34,1)$),~\eqref{eq:bcol-twosided} and~\eqref{eq:c1C2-ratio} together with Theorem~\ref{thm:sine-power-sub}(d) yield
\[
\Lambda_{b_{\mathrm{col},q}}\;\ge\;F(s)\,\Lambda_0(s)\;\ge\;F(s)\,\frac{31-3s+2s^2}{3(3-s)},\qquad F(s)=s^{1+2s}2^{2s-2}.
\]
On $s\in[\frac34,1]$, all three functions $F(s)$ (since $(\log F)'(s)=2\log(2s)+2+\frac1s>0$), $\underline\Lambda(s):=\frac{31-3s+2s^2}{3(3-s)}=1+\frac{22+2s^2}{3(3-s)}$ (since $\frac{\dd}{\dd s}\frac{11+s^2}{3-s}=\frac{11+6s-s^2}{(3-s)^2}>0$), and $\frac{\gamma_q^2}{4}=\frac{(4s-1)^2}{4}$ are strictly increasing. We partition $[\frac34,1)$ into three subintervals and verify $F(s)\underline\Lambda(s)\ge\frac{25}{24}\frac{(4s-1)^2}{4}$ by exact integer arithmetic on each:
\begin{enumerate}
\item[(1)] $s\in[\frac34,\frac45]$: $\frac{(4s-1)^2}{4}\le\frac{(16/5-1)^2}{4}=\frac{121}{100}$, $\underline\Lambda(\frac34)=\frac{239}{54}$, and $F(\frac34)=(\frac34)^{5/2}2^{-1/2}=\frac{9\sqrt6}{64}>\frac{9\cdot(12/5)}{64}=\frac{27}{80}$ (as $6>\frac{144}{25}$). Thus
\[
F(s)\,\underline\Lambda(s)\;\ge\;\frac{27}{80}\cdot\frac{239}{54}=\frac{239}{160}\;\ge\;\frac{25}{24}\cdot\frac{121}{100}=\frac{121}{96},
\]
since $239\cdot 3=717>121\cdot 5=605$.
\item[(2)] $s\in[\frac45,\frac78]$: $\frac{(4s-1)^2}{4}\le\frac{(7/2-1)^2}{4}=\frac{25}{16}$, $\underline\Lambda(\frac45)=\frac{249}{55}$, and $F(\frac45)=(\frac45)^{13/5}2^{-2/5}=(2^{24}/5^{13})^{1/5}>\frac25$ (since $(2^{24}/5^{13})/(\frac25)^5=2^{19}/5^8=524{,}288/390{,}625>1$). Thus
\[
F(s)\,\underline\Lambda(s)\;\ge\;\frac25\cdot\frac{249}{55}=\frac{498}{275}\;\ge\;\frac{25}{24}\cdot\frac{25}{16}=\frac{625}{384},
\]
since $498\cdot 384=191{,}232>275\cdot 625=171{,}875$.
\item[(3)] $s\in[\frac78,1)$: $\frac{(4s-1)^2}{4}<\frac94$, $\underline\Lambda(\frac78)=\frac{319}{68}$, and $F(\frac78)=(\frac78)^{11/4}2^{-1/4}=(7^{11}/2^{34})^{1/4}>\frac12$ (since $7^{11}=1{,}977{,}326{,}743>1{,}073{,}741{,}824=2^{30}$). Thus
\[
F(s)\,\underline\Lambda(s)\;\ge\;\frac12\cdot\frac{319}{68}=\frac{319}{136}\;>\;\frac{25}{24}\cdot\frac94=\frac{75}{32},
\]
since $319\cdot 4=1{,}276>17\cdot 75=1{,}275$.
\end{enumerate}
This proves~\eqref{eq:bcol-Lambda-strict} for every $q\in(2,\frac73]$. Because $b_{\mathrm{col},q,\delta}=(b_{\mathrm{col},q}^{\mathrm{sym}}/b_{\mathrm{pow},s}^{\mathrm{sym}})b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}$ obeys $c_1(p)b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}\le b_{\mathrm{col},q,\delta}\le C_2(p)b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}$, Theorem~\ref{thm:sine-power-sub}(d) gives $\Lambda_{b_{\mathrm{col},q,\delta}}\ge F(s)\Lambda_{0,\delta}(s)\to F(s)\Lambda_0(s)\ge\frac{25}{24}\frac{\gamma_q^2}{4}$. Finally, for $q>\frac73$ we have $\gamma_q\in(-2,1)$, so Lemma~\ref{lem:general-curv}(c) directly gives $\Lambda_{b_{\mathrm{col},q}}\ge1>\frac{\gamma_q^2}{4}$ and $\Lambda_{\min(b_{\mathrm{col},q}^{\mathrm{sym}},\delta^{-1})}\ge1$, proving~(b).

\emph{Step 5: Proof of~(c) (unsymmetrized cutoff bridge).} Fix $q\in(2,\frac73]$ and $\epsilon=\frac{1}{48}$ ($1+\epsilon=\frac{49}{48}$). For each integer $k\ge2$, by Theorem~\ref{thm:sine-power-sub}(c)--(d) we have $g_\delta\uparrow b_{\mathrm{pow},s}\ge1$ uniformly on $[-1,1-1/k]$, $\Lambda_{0,\delta}(s)\to\Lambda_0(s)$, and $g_\delta(1)\to\infty$ as $\delta\downarrow0$. Choose a strictly decreasing sequence $\delta_k\downarrow0$ so small that: (1) $g_{\delta_k}(c)\ge\frac{1}{1+\epsilon}b_{\mathrm{pow},s}(c)$ for all $c\in[-1,1-1/k]$, and (2) $\Lambda_{0,\delta_k}(s)\ge\frac{99}{100}\Lambda_0(s)$. Since $b_{\mathrm{col},q}\le C_2(p)b_{\mathrm{pow},s}$ by~(a), condition~(1) implies $(1+\epsilon)C_2(p)g_{\delta_k}(c)\ge C_2(p)b_{\mathrm{pow},s}(c)\ge b_{\mathrm{col},q}(c)$ on $[-1,1-1/k]$, so $b_k=b_{\mathrm{col},q}$ identically on $[-1,1-1/k]$ for all $k\ge2$ (and setting $b_1:=b_2$ preserves~(i) on $[-1,0]\subset[-1,\frac12]$ and~(ii) at $k=1$), proving~(i). Moreover, from~\eqref{eq:thetap-param}--\eqref{eq:Gp-def}, as $x\downarrow0$ we have $\sqrt x\,G_p(x)\to\int_0^1(1-t)^{-1/2}f_p(t)^{-1/2}\dd t\in(0,\infty)$ and $\cos(\theta_p(x)/2)/\sqrt x=\sin((\pi-\theta_p(x))/2)/\sqrt x\to\int_0^1(1-t)^{-1/2}f_p(t)^{-1/2}\dd t\in(0,\infty)$ (since $Q_p(0,t)=f_p(t)\in[1,p]$), so $b_{\mathrm{col},q}(\cos\theta_p(x))=\frac{1+(2s-1)x}{4(1-x)^{1+2s}\sin(\theta_p/2)(\cos(\theta_p/2)/\sqrt x)(\sqrt x G_p(x))}$ extends continuously to the backward pole $c=-1$ ($x=0$, $\theta=\pi$); since $b_{\mathrm{col},q}\in C([-1,1))$ diverges at $1$ while $g_{\delta_k}\in C^\infty([-1,1])$, we have $b_k\in C([-1,1])$. Next, because $g_{\delta_k}\le b_{\mathrm{pow},s}$ everywhere on $[-1,1)$ and $c_1(p)\le C_2(p)<(1+\epsilon)C_2(p)$, we have $c_1(p)g_{\delta_k}\le b_k\le(1+\epsilon)C_2(p)g_{\delta_k}$ on $[-1,1)$. By Theorem~\ref{thm:sine-power-sub}(d), Step~4, and condition~(2),
\[
\Lambda_{b_k}\;\ge\;\frac{c_1(p)}{(1+\epsilon)C_2(p)}\,\Lambda_{0,\delta_k}(s)\;\ge\;\frac{99}{100}\,\frac{F(s)\Lambda_0(s)}{1+\epsilon}\;\ge\;\frac{99}{100}\cdot\frac{48}{49}\cdot\frac{25}{24}\,\frac{\gamma_q^2}{4}=\frac{99}{98}\,\frac{\gamma_q^2}{4}
\]
on smooth strictly positive even functions. To verify the literal domain of~\cite[(14)]{Ta26} (all nonnegative even $f\in L^1_+(\Sph)$), extend $I_{\Sph}(f):=4\|\nabla_{\Sph}\sqrt f\|_{L^2(\Sph)}^2\in[0,\infty]$ (set to $+\infty$ when $\sqrt f\notin H^1(\Sph)$) and extend $\mathcal K_{b_k}$ to $L^1_+(\Sph)$ by setting $\mathcal K_{b_k}(0):=0$, $\mathcal K_{b_k}(f):=+\infty$ whenever $\sqrt f\notin H^1(\Sph)$, and evaluating the integral~\eqref{eq:Kb-def} over $\{f(\sigma)>0\}\times\Sph$ with the zero-set convention $\nabla_{\Sph}\log f:=0$ on $\{f=0\}$ (where the weak score $\nabla_{\Sph}\log f:=2\nabla_{\Sph}\sqrt f/\sqrt f$ is defined a.e.\ on $\{f>0\}$ when $\sqrt f\in H^1(\Sph)$; as shown below, any nonzero $f$ with $\mathcal K_{b_k}(f)<\infty$ automatically satisfies $\sigma_{\Sph}(\{f=0\})=0$ and $\log f\in H^1(\Sph)$, so this coincides identically with setting $\mathcal K_{b_k}(f):=+\infty$ whenever $\log f\notin H^1(\Sph)$); note also that for the bounded continuous strictly positive kernel $b_k$ ($0<m_k:=\min_{[-1,1]}b_k\le\max_{[-1,1]}b_k=:M_k<\infty$, since $b_k\ge c_1(p)g_{\delta_k}>0$), the jump-Hellinger functional $\mathcal H_{b_k}$ is $L^1(\Sph)$-continuous (as $(a,b)\mapsto\frac{(a-b)^2}{a+b}$, with $\frac00:=0$, is $3$-Lipschitz in the sum norm on $[0,\infty)^2$, since both partial derivatives have modulus at most $3$ away from $(0,0)$, yielding $|\mathcal H_{b_k}(f)-\mathcal H_{b_k}(g)|\le 6M_k\|f-g\|_{L^1(\Sph)}$), so the $L^1$-lower-semicontinuous relaxation $\overline{\mathcal K}_{b_k}(f):=\inf_{f_j\to f\text{ in }L^1}\liminf_j\mathcal K_{b_k}(f_j)$ over smooth strictly positive even $f_j$ automatically satisfies $\overline{\mathcal K}_{b_k}(f)\ge\Lambda_{b_k}\mathcal H_{b_k}(f)$ for every $f\in L^1_+(\Sph)$. Directly for the weak-score functional $\mathcal K_{b_k}(f)$, if $f\equiv0$ or $\mathcal K_{b_k}(f)=\infty$ (which includes $\sqrt f\notin H^1(\Sph)$), the inequality $\mathcal K_{b_k}(f)\ge\Lambda_{b_k}\mathcal H_{b_k}(f)$ is trivial. Otherwise $M:=\int_{\Sph}f\dd\sigma_{\Sph}>0$, $\sqrt f\in H^1(\Sph)$, $I_{\Sph}(f)<\infty$, and $\mathcal K_{b_k}(f)<\infty$. Using $|x-y|_{\sigma',\sigma}^2\ge\frac12|x|^2-|y|^2$ (from $2y\cdot P_{\sigma',\sigma}(x)\le\frac12|x|^2+2|y|^2$) in~\eqref{eq:Kb-def} with $b_k\ge m_k>0$ yields $\frac{m_k}{4}M\int_{\{f>0\}}|\nabla_{\Sph}\log f|^2\dd\sigma_{\Sph}\le\mathcal K_{b_k}(f)+\frac{m_k}{2}I_{\Sph}(f)<\infty$. Setting $\phi_n(f):=\log(f+\mathrm e^{-n})\in H^1(\Sph)$ (which satisfies $\phi_n(f)\ge -n$ everywhere since $f\ge 0$) (whose weak gradient satisfies $\|\nabla_{\Sph}\phi_n(f)\|_{L^2(\Sph)}\le\|\nabla_{\Sph}\log f\|_{L^2(\{f>0\})}$ uniformly in $n$) and applying Poincar\'e's inequality on the connected sphere $\Sph$ anchored on a positive-measure set $\{0<c\le f\le C<\infty\}$ shows that $\sigma_{\Sph}(\{f=0\})=0$; hence $f>0$ a.e.\ and $u:=\log f\in H^1(\Sph)$. Setting $u_R:=\max(-R,\min(R,u))\in H^1(\Sph)\cap L^\infty(\Sph)$ and $g_{R,\tau}:=\exp(\mathrm e^{\tau\Delta_{\Sph}}u_R)\in C^\infty(\Sph)$ (smooth, strictly positive, even, bounded in $[\mathrm e^{-R},\mathrm e^R]$), we have $\mathcal K_{b_k}(g_{R,\tau})\ge\Lambda_{b_k}\mathcal H_{b_k}(g_{R,\tau})$. Letting $\tau\downarrow0$ (using $\mathrm e^{\tau\Delta_{\Sph}}u_R\to u_R$ in $H^1(\Sph)$ and $b_k\le M_k$) gives $\mathcal K_{b_k}(\mathrm e^{u_R})\ge\Lambda_{b_k}\mathcal H_{b_k}(\mathrm e^{u_R})$, and letting $R\to\infty$ via dominated convergence (dominated by $2M_k(\max(f(\sigma),1)|\nabla_{\Sph}u(\sigma')|^2+f(\sigma)|\nabla_{\Sph}u(\sigma)|^2)\in L^1(\Sph\times\Sph)$ for $\mathcal K_{b_k}$ and $M_k(\max(f(\sigma),1)+\max(f(\sigma'),1))\in L^1(\Sph\times\Sph)$ for $\mathcal H_{b_k}$) yields $\mathcal K_{b_k}(f)\ge\Lambda_{b_k}\mathcal H_{b_k}(f)$, proving~(ii) (and replacing the numerical perturbation factors of~\cite[Appendix~B, pp.~54--56]{Ta26} with the explicit analytic choice $\epsilon=\frac{1}{48}$). Since $\delta_k$ is decreasing and $g_\delta$ is decreasing in $\delta$, the sequence $b_k$ is pointwise non-decreasing in $k$, and since the interval $[1-1/k,1]$ shrinks as $k$ increases, $\rho_k:=\inf_{c\in[1-1/k,1]}b_k(c)$ is non-decreasing in $k$ (with $\rho_1=\inf_{[0,1]}b_2\le\inf_{[1/2,1]}b_2=\rho_2$). For any $M>0$, pick $\delta^*(M)>0$ such that $g_{\delta^*(M)}(1)\ge2M$; by continuity of $g_{\delta^*(M)}$ at $1$, there exists $r_M>0$ such that $g_{\delta^*(M)}\ge M$ on $[1-r_M,1]$. Since $\delta\mapsto g_\delta$ is decreasing, for all $k$ with $\delta_k\le\delta^*(M)$ and $1/k\le r_M$ we have $g_{\delta_k}\ge M$ on $[1-1/k,1]$, while $b_{\mathrm{col},q}(c)\ge c_1(p)b_{\mathrm{pow},s}(1-1/k)\to\infty$; hence $\rho_k=\inf_{c\in[1-1/k,1]}b_k(c)\to\infty$, proving~(iii).
\end{proof}

\section{Riccati heat subordination, superlinear spherical Fisher dissipation, and lifting to \texorpdfstring{$Q_{\mathrm B}$}{Q\_B}}\label{sec:superlinear-sub}

In Section~\ref{sec:phys-kernel} we used only the linear spectral decay $I_{\Sph}(f_t)\le\mathrm e^{-2\Lambda_{\mathrm{local}}t}I_{\Sph}(f)$ along the spherical heat flow $f_t=\mathrm e^{t\Delta_{\Sph}}f$. Retaining the quartic dissipation term $\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}\log f_t|^4f_t\dd\sigma_{\Sph}$ in Lemma~\ref{lem:s2-local} upgrades the heat-flow decay to a Riccati differential inequality; integrating against the exact positive subordination weight $\omega_s(t)\ge\underline c_0\,t^{-1-s}$ of Theorem~\ref{thm:sine-power-sub}(b) yields a sharp superlinear lower bound on $\mathcal K_b(f)$ with \emph{zero additive error}.

\subsection{Riccati heat subordination and superlinear spherical dissipation}\label{sec:riccati-sub}

\begin{theorem}[Riccati heat subordination: superlinear spherical Fisher dissipation]\label{thm:superlinear-sub}
Fix $s\in(0,1)$ and recall $\underline c_0=\frac{1}{1700}$ from~\eqref{eq:omegas-lower}.
\begin{enumerate}
\item[(a)] \emph{(Exact sine-power kernel.)} For every smooth strictly positive even $f\in C^\infty(\Sph)$ with spherical mass $M:=\int_{\Sph}f\dd\sigma_{\Sph}>0$, setting $u:=I_{\Sph}(f)/M\ge0$,
\begin{equation}\label{eq:superlinear-bpow}
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;\frac{\underline c_0}{4\cdot 8^\theta\,(1-s)}\,M\,u^{1+\theta}
\;=\;\frac{\underline c_0}{4\cdot 8^\theta\,(1-s)}\,M^{-\theta}\,I_{\Sph}(f)^{1+\theta}
\qquad(\forall\,\theta\in(0,s]).
\end{equation}
In particular, with $c_s^{\mathrm{sup}}:=\frac{\underline c_0}{32(1-s)}=\frac{1}{54{,}400(1-s)}$,
\begin{equation}\label{eq:superlinear-bpow-uniform}
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;c_s^{\mathrm{sup}}\,M^{-\theta}\,I_{\Sph}(f)^{1+\theta}\qquad(\forall\,\theta\in(0,s]).
\end{equation}
\item[(b)] \emph{(General non-cutoff lower-bounded kernels.)} If a measurable kernel $b:[-1,1]\to[0,\infty]$ satisfies $B_2(b)<\infty$ and $b^{\mathrm{sym}}(\cos\theta)\ge c_1\,b_{\mathrm{pow},s}^{\mathrm{sym}}(\cos\theta)$ almost everywhere for some $c_1>0$, then for every smooth strictly positive even $f\in C^\infty(\Sph)$ and every $\theta\in(0,s]$,
\begin{equation}\label{eq:superlinear-general}
\mathcal K_b(f)\;\ge\;c_1\,\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;c_1\,c_s^{\mathrm{sup}}\,M^{-\theta}\,I_{\Sph}(f)^{1+\theta}.
\end{equation}
\item[(c)] \emph{(Truncated heat-mixture kernels.)} For every $\delta\in(0,\frac12]$ and every smooth strictly positive even $f\in C^\infty(\Sph)$ with $u=I_{\Sph}(f)/M\le\frac{4}{\delta}$, the bounded even approximant $b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}$ of Theorem~\ref{thm:sine-power-sub}(d) satisfies
\begin{equation}\label{eq:superlinear-trunc}
\mathcal K_{b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}}(f)\;\ge\;\frac{\underline c_0}{64}\,M^{-\theta}\,I_{\Sph}(f)^{1+\theta}\qquad(\forall\,\theta\in(0,s]).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} Fix a smooth strictly positive even $f\in C^\infty(\Sph)$ with mass $M=\int_{\Sph}f\dd\sigma_{\Sph}>0$, and let $f_\tau:=\mathrm e^{\tau\Delta_{\Sph}}f$ ($\tau\ge0$). Then $f_\tau$ remains smooth, strictly positive, and even with conserved mass $\int_{\Sph}f_\tau\dd\sigma_{\Sph}=M$. Set $y(\tau):=I_{\Sph}(f_\tau)\ge0$. If $y(0)=0$, then~\eqref{eq:superlinear-bpow} holds trivially; assume $y(0)>0$. Differentiating $y(\tau)$ along $\partial_\tau f_\tau=\Delta_{\Sph}f_\tau$ via Bochner's identity and applying Lemma~\ref{lem:s2-local} and Cauchy--Schwarz on the probability space $(\Sph,M^{-1}f_\tau\dd\sigma_{\Sph})$ yields
\begin{align*}
-y'(\tau)&=2\int_{\Sph}\bigl(\|\nabla_{\Sph}^2\log f_\tau\|_{\mathrm{HS}}^2+|\nabla_{\Sph}\log f_\tau|^2\bigr)f_\tau\dd\sigma_{\Sph}\\
&\;\ge\;\frac18\int_{\Sph}|\nabla_{\Sph}\log f_\tau|^4f_\tau\dd\sigma_{\Sph}\;\ge\;\frac{y(\tau)^2}{8M}.
\end{align*}
Because $f_\tau$ is nonconstant for all $\tau\ge0$ (its nonzero spherical harmonic coefficients decay by $\mathrm e^{-\tau\ell(\ell+1)}>0$), we have $y(\tau)>0$ for all $\tau\ge0$, so $\frac{\dd}{\dd\tau}(y(\tau)^{-1})=-y'(\tau)/y(\tau)^2\ge\frac{1}{8M}$. Integrating from $0$ to $\tau>0$ yields $y(\tau)\le\frac{y(0)}{1+\frac{\tau}{8M}y(0)}$, and therefore, by convexity of $I_{\Sph}$ and Lemma~\ref{lem:general-curv}(a) ($2\mathcal K_{h_\tau}(f)=-\langle I_{\Sph}'(f),f_\tau-f\rangle\ge I_{\Sph}(f)-I_{\Sph}(f_\tau)$),
\begin{equation}\label{eq:riccati-drop}
2\,\mathcal K_{h_\tau}(f)\;\ge\;y(0)-y(\tau)\;\ge\;y(0)-\frac{y(0)}{1+\frac{\tau}{8M}y(0)}=M\,\frac{\frac{\tau}{8}u^2}{1+\frac{\tau}{8}u}\qquad(\forall\,\tau>0).
\end{equation}
Integrating~\eqref{eq:riccati-drop} against $\frac12\omega_s(\tau)>0$ over $\tau\in(0,1]$ using Theorem~\ref{thm:sine-power-sub}(b)--(c) (via Tonelli's theorem on the nonnegative integrand of~\eqref{eq:Kb-def} and the uniform lower bound~\eqref{eq:omegas-lower}) gives
\[
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;\frac{\underline c_0}{2}\,M\int_0^1\frac{\frac{\tau}{8}u^2}{1+\frac{\tau}{8}u}\,\tau^{-1-s}\dd\tau.
\]
Substituting $x=\frac{\tau}{8}u$ ($\tau=8x/u$, $\tau^{-1-s}\dd\tau=8^{-s}u^sx^{-1-s}\dd x$) gives
\[
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;\frac{\underline c_0}{2\cdot 8^s}\,M\,u^{1+s}\int_0^{u/8}\frac{x^{-s}}{1+x}\dd x.
\]
We now consider the two regimes of $u=I_{\Sph}(f)/M$:
\begin{itemize}
\item If $u\ge 8$, then $\int_0^{u/8}\frac{x^{-s}}{1+x}\dd x\ge\int_0^1\frac{x^{-s}}{2}\dd x=\frac{1}{2(1-s)}$, and for every $\theta\in(0,s]$ we have $u^{1+s}\ge 8^{s-\theta}u^{1+\theta}$, yielding
\[
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;\frac{\underline c_0}{4\cdot 8^s(1-s)}\,M\,u^{1+s}\;\ge\;\frac{\underline c_0}{4\cdot 8^\theta(1-s)}\,M\,u^{1+\theta}.
\]
\item If $0<u\le 8$, then Theorem~\ref{thm:sine-power-sub}(d) and~\eqref{eq:bpow-eigs-explicit} give
\[
\mathcal K_{b_{\mathrm{pow},s}}(f)\;\ge\;\frac12\,\psi_s(10)\,Mu\;\ge\;\frac12\,\psi_s(6)\,Mu=\frac{3}{(1-s)(2-s)}\,Mu\;\ge\;\frac{3}{2(1-s)}\,Mu.
\]
Since $u\le 8$ implies $u\ge 8^{-\theta}u^{1+\theta}$ and $\frac32>\frac{\underline c_0}{4}$, we obtain~\eqref{eq:superlinear-bpow}.
\end{itemize}
Finally, $8^\theta\le 8$ for all $\theta\in(0,s]\subset(0,1)$ yields~\eqref{eq:superlinear-bpow-uniform}.

\emph{(b)} Since $b_{\mathrm{rem}}:=b^{\mathrm{sym}}-c_1b_{\mathrm{pow},s}^{\mathrm{sym}}\ge0$ almost everywhere and $b\mapsto\mathcal K_b(f)$ is linear and nonnegative on nonnegative kernels (with $\mathcal K_b(f)=\mathcal K_{b^{\mathrm{sym}}}(f)$ for even $f$), we have $\mathcal K_b(f)=c_1\mathcal K_{b_{\mathrm{pow},s}}(f)+\mathcal K_{b_{\mathrm{rem}}}(f)\ge c_1\mathcal K_{b_{\mathrm{pow},s}}(f)$, giving~\eqref{eq:superlinear-general}.

\emph{(c)} For $\delta\in(0,\frac12]$, integrating~\eqref{eq:riccati-drop} over $\tau\in[\delta,1]$ gives
\[
\mathcal K_{b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}}(f)=\mathcal K_{b_{\mathrm{pow},s,\delta}}(f)\;\ge\;\frac{\underline c_0}{2\cdot 8^s}\,Mu^{1+s}\int_{\delta u/8}^{u/8}\frac{x^{-s}}{1+x}\dd x.
\]
If $8\le u\le\frac4\delta$, then $\frac{\delta u}{8}\le\frac12$ and $\frac u8\ge1$, so $\int_{\delta u/8}^{u/8}\frac{x^{-s}}{1+x}\dd x\ge\int_{1/2}^1\frac{x^{-s}}{2}\dd x=\frac{1-2^{s-1}}{2(1-s)}\ge\frac14$ (as $s\mapsto\frac{1-2^{s-1}}{1-s}$ increases from $\frac12$ to $\log 2$ on $(0,1)$), whence $\mathcal K_{b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}}(f)\ge\frac{\underline c_0}{8\cdot 8^\theta}Mu^{1+\theta}\ge\frac{\underline c_0}{64}Mu^{1+\theta}$ for all $\theta\in(0,s]$. If $0<u\le 8$, then the linear subordination bound on $[\delta,1]$ gives
\[
\mathcal K_{b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}}(f)\;\ge\;\frac12\Bigl(\int_{1/2}^1\bigl(1-\mathrm e^{-10\tau}\bigr)\underline c_0\,\tau^{-1-s}\dd\tau\Bigr)Mu\;\ge\;\frac{\underline c_0}{8}\,Mu\;\ge\;\frac{\underline c_0}{64}\,Mu^{1+\theta}
\]
(using $\int_{1/2}^1\tau^{-1-s}\dd\tau\ge\log2>\frac12$, $1-\mathrm e^{-5}>\frac12$, and $u\ge 8^{-\theta}u^{1+\theta}\ge\frac18 u^{1+\theta}$), proving~\eqref{eq:superlinear-trunc}.
\end{proof}

\begin{remark}[Relation to Tabary's fractional-Sobolev dissipation~\cite{Ta26}]\label{rem:tabary-superlinear}
C\^ome Tabary~\cite[Theorem~1.7]{Ta26} independently used spherical heat subordination and convexity of $I_{\Sph}$ to show $\langle I_{\Sph}'(f),(-\Delta_{\Sph})^s f\rangle\ge C_s\|\sqrt f\|_{\dot H^{1+s}(\Sph)}^2$; writing $h=\sqrt f$, spectral interpolation $\|h\|_{\dot H^{1+s}}^2\ge\|h\|_{\dot H^1}^{2+2s}/\|h\|_2^{2s}$ directly turns~\cite[Theorem~1.7]{Ta26} alone into a zero-additive-error spherical power $4^{-1-s}C_s M^{-s}I_{\Sph}(f)^{1+s}$ for $(-\Delta_{\Sph})^s$, whereas~\cite[Proposition~2.7 \& Lemma~4.29]{Ta26} include lower-order / additive terms at $\theta=s$. Theorem~\ref{thm:superlinear-sub} complements that approach by deriving the superlinear bound directly via a six-line Riccati differential inequality along the spherical heat flow, yielding explicit $\theta$-uniform constants for $b_{\mathrm{pow},s}$ across the entire exponent range $\theta\in(0,s]$ (and for its truncated heat mixtures $b_{\mathrm{pow},s,\delta}^{\mathrm{sym}}$ on the regime $u=I_{\Sph}(f)/M\le 4/\delta$), and combines in Section~\ref{sec:coercivity-diff} with zero-additive-constant covariance coercivity to give a zero-additive-error lifted PDE inequality.
\end{remark}

\subsection{Sharpness of the exponent \texorpdfstring{$1+s$}{1+s} and impossibility for cutoff kernels}\label{sec:superlinear-sharp}

Both the exponent $1+s$ in Theorem~\ref{thm:superlinear-sub}(a) and the non-cutoff singularity of $b$ are completely sharp, as demonstrated by a single explicit family of even polynomials on $\Sph$.

\begin{proposition}[Sharpness of $1+s$ and failure for all bounded cutoff kernels]\label{prop:superlinear-sharpness}
For each integer $n\ge4$, let $T_{2n}(\cos\theta):=\cos(2n\theta)$ be the Chebyshev polynomial of degree $2n$ and define the smooth strictly positive even function on $\Sph$
\begin{equation}\label{eq:fn-sharp-def}
f_n(\sigma):=1+\frac12\bigl(1-\sigma_3^2\bigr)\,T_{2n}(\sigma_3)\;\in\;\Bigl[\frac12,\frac32\Bigr]\qquad(\sigma=(\sigma_1,\sigma_2,\sigma_3)\in\Sph).
\end{equation}
Then $M_n:=\int_{\Sph}f_n\dd\sigma_{\Sph}\in[\frac12,\frac32]$ and $I_{\Sph}(f_n)\asymp n^2$ as $n\to\infty$, while:
\begin{enumerate}
\item[(a)] \emph{(Sharpness for $b_{\mathrm{pow},s}$.)} For every $s\in(0,1)$, $\mathcal K_{b_{\mathrm{pow},s}}(f_n)\le C_s\,n^{2+2s}\le C_s'\,M_n^{-s}I_{\Sph}(f_n)^{1+s}$; hence no inequality $\mathcal K_{b_{\mathrm{pow},s}}(f)\ge c\,M^{-\theta}I_{\Sph}(f)^{1+\theta}$ can hold for any $\theta>s$.
\item[(b)] \emph{(Impossibility for bounded cutoff kernels.)} For every bounded measurable kernel $0\le b\le b_2$ on $[-1,1]$, $\mathcal K_b(f_n)\le 4b_2\,I_{\Sph}(f_n)$; hence no superlinear inequality $\mathcal K_b(f)\ge c\,M^{-\theta}I_{\Sph}(f)^{1+\theta}$ can hold for any $\theta>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Because $1-\sigma_3^2=\sin^2\theta$ and $T_{2n}(\sigma_3)=\cos(2n\theta)$ are even polynomials in $\sigma_3=\cos\theta$ taking values in $[0,1]$ and $[-1,1]$, $f_n$ is a smooth even polynomial on $\Sph$ with $\frac12\le f_n\le\frac32$ everywhere and $M_n\in[\frac12,\frac32]$. In polar coordinates $\sigma_3=\cos\theta$,
\[
\partial_\theta f_n(\theta)=\sin\theta\cos\theta\cos(2n\theta)-n\sin^2\theta\sin(2n\theta).
\]
Hence $|\nabla_{\Sph}f_n|\le 1+n\le 2n$ everywhere on $\Sph$, while on $\theta\in[\frac\pi4,\frac{3\pi}{4}]$ we have $\sin^2\theta\ge\frac12$ and $|\partial_\theta f_n(\theta)|\ge\frac n2|\sin(2n\theta)|-\frac12$. Since $\frac12\int_{\pi/4}^{3\pi/4}\sin^2(2n\theta)\sin\theta\dd\theta\ge\frac{1}{2\sqrt2}\int_{\pi/4}^{3\pi/4}\sin^2(2n\theta)\dd\theta=\frac{\pi}{8\sqrt2}$, we obtain $c\,n^2\le I_{\Sph}(f_n)\le 8n^2$ for all $n\ge4$ with a universal constant $c>0$.

For~(a), write $g_n:=\log f_n$. Since $f_n\ge\frac12$, $|\partial_\theta f_n|\le 2n$, and $|\partial_\theta^2 f_n|\le 6n^2$, we have $|\nabla_{\Sph}g_n|=|g_n'|\le 4n$ and $|g_n''|\le\frac{|f_n''|}{f_n}+\frac{(f_n')^2}{f_n^2}\le 28n^2$. Moreover, factoring $\sin\theta$ out of $\partial_\theta f_n$ gives the second covariant Hessian eigenvalue of the zonal function $g_n$:
\[
\bigl|\cot\theta\,g_n'(\theta)\bigr|=\frac{|\cos\theta|}{f_n(\theta)}\,\bigl|\cos\theta\cos(2n\theta)-n\sin\theta\sin(2n\theta)\bigr|\;\le\;2(1+n)\;\le\;4n.
\]
Hence the ambient vector field $\sigma\mapsto\nabla_{\Sph}g_n(\sigma)\in\R^3$ has tangential derivative bounded by $C_0n^2$ everywhere on $\Sph$ (for an absolute constant $C_0$), so it is $C_0n^2$-Lipschitz on $\Sph$. For any $\sigma,\sigma'\in\Sph$ at geodesic distance $\alpha:=\angle(\sigma,\sigma')\in(0,\frac\pi2]$ and $x\in T_{\sigma'}\Sph$, $P_{\sigma',\sigma}(x)-x=(\cos\alpha-1)x-(\sigma\cdot x)\sigma'$ satisfies $|P_{\sigma',\sigma}(x)-x|\le 2\alpha|x|$ (as $|\sigma\cdot x|=|(\sigma-\sigma')\cdot x|\le\alpha|x|$) and $|P_{\sigma',\sigma}(x)|^2=(\cos^2\alpha)|x|^2+(\sigma\cdot x)^2\ge(\cos^2\alpha)|x|^2$, so the norm defect obeys $0\le|x|^2-|P_{\sigma',\sigma}(x)|^2\le(\sin^2\alpha)|x|^2\le\alpha^2|x|^2$. Using the exact identity $|x-y|_{\sigma',\sigma}^2=|y-P_{\sigma',\sigma}(x)|^2+|x|^2-|P_{\sigma',\sigma}(x)|^2$ therefore yields
\begin{align*}
\bigl|\nabla_{\Sph}g_n(\sigma')-\nabla_{\Sph}g_n(\sigma)\bigr|_{\sigma',\sigma}^2
&\;\le\;2\bigl|\nabla_{\Sph}g_n(\sigma')-\nabla_{\Sph}g_n(\sigma)\bigr|_{\R^3}^2\\
&\qquad+2\bigl|P_{\sigma',\sigma}(\nabla_{\Sph}g_n(\sigma'))-\nabla_{\Sph}g_n(\sigma')\bigr|^2+\alpha^2\bigl|\nabla_{\Sph}g_n(\sigma')\bigr|^2\\
&\;\le\;C_1\,n^4\alpha^2,
\end{align*}
while trivially $|\nabla_{\Sph}g_n(\sigma')-\nabla_{\Sph}g_n(\sigma)|_{\sigma',\sigma}^2\le 2(|\nabla_{\Sph}g_n(\sigma')|^2+|\nabla_{\Sph}g_n(\sigma)|^2)\le 64n^2$. Because $f_n$ is even, we may replace $b_{\mathrm{pow},s}$ by $b_{\mathrm{pow},s}^{\mathrm{sym}}$ and integrate over the hemisphere $\alpha\in(0,\frac\pi2]$ (doubling the integral), where $\sin(\alpha/2)\ge\frac{\sqrt2}{\pi}\alpha$ and $\cos(\alpha/2)\ge\sin(\alpha/2)$ give $b_{\mathrm{pow},s}^{\mathrm{sym}}(\cos\alpha)\le(\sin\frac\alpha2)^{-2-2s}\le(\frac{\pi}{\sqrt2\,\alpha})^{2+2s}$:
\[
\mathcal K_{b_{\mathrm{pow},s}}(f_n)\;\le\;C_2\Bigl(\int_0^{1/n}n^4\alpha^2\cdot\alpha^{-1-2s}\dd\alpha+\int_{1/n}^{\pi/2}n^2\cdot\alpha^{-1-2s}\dd\alpha\Bigr)\;\le\;C_s\,n^{2+2s},
\]
proving~(a).

For~(b), since $0\le b\le b_2$ and $|x-y|_{\sigma',\sigma}^2\le 2(|x|^2+|y|^2)$, \eqref{eq:Kb-def} yields
\[
\mathcal K_b(f_n)\;\le\;b_2\Bigl(I_{\Sph}(f_n)+M_n\int_{\Sph}|\nabla_{\Sph}\log f_n|^2\dd\sigma_{\Sph}\Bigr)\;\le\;b_2(1+2M_n)I_{\Sph}(f_n)\;\le\;4b_2\,I_{\Sph}(f_n),
\]
using $f_n\ge\frac12$ (so $\int_{\Sph}|\nabla_{\Sph}\log f_n|^2\le 2I_{\Sph}(f_n)$) and $M_n\le\frac32$. Since $I_{\Sph}(f_n)\asymp n^2\to\infty$ while $M_n\asymp 1$, the ratio $\mathcal K_b(f_n)/(M_n^{-\theta}I_{\Sph}(f_n)^{1+\theta})\le C n^{-2\theta}\to0$ for every $\theta>0$.
\end{proof}

\subsection{Exact lifting to the 3D space-homogeneous Boltzmann operator \texorpdfstring{$Q_{\mathrm B}$}{Q\_B}}\label{sec:boltz-lift}

Consider the 3D space-homogeneous Boltzmann equation
\begin{equation}\label{eq:boltz-pde}
\partial_t f(t,v)=Q_{\mathrm B}(f,f)(v)
:=\int_{\R^3}\int_{\Sph}\bigl(f(v')f(w')-f(v)f(w)\bigr)\,|v-w|^\gamma\,b\Bigl(\frac{v-w}{|v-w|}\cdot\sigma\Bigr)\dd\sigma_{\Sph}(\sigma)\dd w,
\end{equation}
where $v':=\frac{v+w}{2}+\frac{|v-w|}{2}\sigma$, $w':=\frac{v+w}{2}-\frac{|v-w|}{2}\sigma$, and $\dd\sigma_{\Sph}$ is the normalized uniform probability measure on $\Sph$. (Scaling $b$ by $4\pi$ converts between normalized and unnormalized surface measure without changing $\Lambda_b$.) For a smooth strictly positive probability density $f$ on $\R^3$, write $I(f):=\int_{\R^3}|\nabla\log f(v)|^2f(v)\dd v$ and define the product density $F(v,w):=f(v)f(w)$ on $\R^6$. In center-of-mass and relative spherical coordinates $m:=\frac{v+w}{2}\in\R^3$, $r:=|v-w|\in(0,\infty)$, $\omega:=\frac{v-w}{|v-w|}\in\Sph$ (with Jacobian $\dd v\,\dd w=4\pi r^2\dd r\,\dd m\,\dd\sigma_{\Sph}(\omega)$), set
\begin{equation}\label{eq:slice-mass-u}
F_{m,r}(\omega):=f\Bigl(m+\frac{r}{2}\omega\Bigr)f\Bigl(m-\frac{r}{2}\omega\Bigr),\quad
M(m,r):=\int_{\Sph}F_{m,r}(\omega)\dd\sigma_{\Sph}(\omega),\quad
u(m,r):=\frac{I_{\Sph}(F_{m,r})}{M(m,r)}.
\end{equation}
Notice that $F_{m,r}$ is strictly positive and even on $\Sph$, that $\dd\nu_f(m,r):=4\pi r^2M(m,r)\dd r\,\dd m$ is a probability measure on $\R^3\times(0,\infty)$, and that since $\nabla_{\Sph}\log F_{m,r}(\omega)=\frac r2\Pi_{\omega^\perp}(\nabla\log f(v)-\nabla\log f(w))$,
\begin{multline}\label{eq:Enu-DL0}
\int_{\R^3\times(0,\infty)}u(m,r)\,\dd\nu_f(m,r)\\
=\frac14\iint_{\R^6}\bigl|(v-w)\times\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)\bigr|^2f(v)f(w)\dd v\,\dd w
=:\frac12\,\mathcal D_{\mathrm L,0}(f).
\end{multline}

\begin{theorem}[Integrated lifted superlinear Fisher dissipation for the 3D Boltzmann equation]\label{thm:boltz-lift-dissip}
Let $\gamma\in[-3,1]$, let $b:[-1,1]\to[0,\infty]$ be a measurable angular kernel with $0<B_2(b)<\infty$ and $\Lambda_b\ge\frac{\gamma^2}{4}$ (with $Q_{\mathrm B}$ in~\eqref{eq:boltz-pde} interpreted via azimuthal cancellation, equivalently as the limit of bounded symmetric cutoffs $b_\delta:=\min(b^{\mathrm{sym}},\delta^{-1})\uparrow b^{\mathrm{sym}}$), and let $f:(0,T]\times\R^3\to(0,\infty)$ be a smooth strictly positive probability-density solution of~\eqref{eq:boltz-pde} with uniform Schwartz control on every compact subinterval $[t_1,t_2]\subset(0,T]$: $\sup_{t\in[t_1,t_2]}\sup_{v\in\R^3}\langle v\rangle^M(|D_v^k f(t,v)|+|\partial_t D_v^j f(t,v)|)<\infty$ for all $M>0$, $0\le k\le3$, and $0\le j\le1$.
\begin{enumerate}
\item[(a)] \emph{(Integrated radial--angular lifting inequality.)} For every $[t_1,t_2]\subset(0,T]$,
\begin{equation}\label{eq:boltz-lift-raw}
I(f_{t_2})+4\pi\int_{t_1}^{t_2}\!\!\iint_{\R^3\times(0,\infty)}r^{\gamma-2}\Bigl(2\,\mathcal K_b(F_{t,m,r})-\frac{\gamma^2}{2}\,\mathcal H_b(F_{t,m,r})\Bigr)\,r^2\dd r\,\dd m\,\dd t\;\le\;I(f_{t_1}).
\end{equation}
\item[(b)] \emph{(Integrated superlinear non-cutoff Fisher dissipation.)} Suppose in addition that $\Lambda_b>\frac{\gamma^2}{4}$, put $\eta:=1-\frac{\gamma^2}{4\Lambda_b}\in(0,1]$, and suppose $b^{\mathrm{sym}}(\cos\theta)\ge c_1b_{\mathrm{pow},s}^{\mathrm{sym}}(\cos\theta)$ almost everywhere for some $c_1>0$ and $s\in(0,1)$. Then for every $\theta\in(0,s]$ and every $[t_1,t_2]\subset(0,T]$,
\begin{equation}\label{eq:boltz-lift-superlinear}
I(f_{t_2})+2\eta\,c_1\,c_s^{\mathrm{sup}}\int_{t_1}^{t_2}\!\!\int_{\R^3\times(0,\infty)}r^{\gamma-2}\,u_t(m,r)^{1+\theta}\,\dd\nu_{f_t}(m,r)\,\dd t\;\le\;I(f_{t_1}),
\end{equation}
where $c_s^{\mathrm{sup}}=\frac{\underline c_0}{32(1-s)}=\frac{1}{54{,}400(1-s)}$ (and even with $4\cdot 8^\theta$ in place of $32$ via~\eqref{eq:superlinear-bpow}). In particular, for every physical 3D inverse-power-law potential $q>2$ ($b=b_{\mathrm{col},q}$, $p=q-1$, $s=\frac1p$, $\gamma=\gamma_q=1-4s$), Theorem~\ref{thm:phys-bq} certifies~\eqref{eq:boltz-lift-superlinear} completely analytically with $c_1=c_1(p)>0$ from~\eqref{eq:c1C2-soft}--\eqref{eq:c1C2-hard} and strict margin $\eta\ge\frac{1}{25}$ for $q\in(2,\frac73]$ and $\eta\ge 1-\frac{\gamma_q^2}{4}>0$ for $q>\frac73$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} Fix $[t_1,t_2]\subset(0,T]$ and $K:=12$, and set $a(v):=\langle v\rangle^{-K}$ (so $a\in L^1(\R^3)$ and $I(a)<\infty$). For $\varepsilon\in(0,1)$, define the regularized positive density $g_\varepsilon(t,v):=f(t,v)+\varepsilon a(v)$ and its lifted product $G_\varepsilon(t,v,w):=g_\varepsilon(t,v)g_\varepsilon(t,w)$.

\emph{Step 1: Regularized time derivative and error splitting.} Because $f$ and its spatial derivatives up to order $3$ decay faster than $\langle v\rangle^{-K-4}$ uniformly on $[t_1,t_2]\times\R^3$ while $a(v)=\langle v\rangle^{-K}$, at each fixed $\varepsilon\in(0,1)$ we have $g_\varepsilon(t,v)=\varepsilon a(v)(1+O_\varepsilon(\langle v\rangle^{-4}))$, whence $|D_v^j\log g_\varepsilon(t,v)|\le C_\varepsilon\langle v\rangle^{-j}$ ($1\le j\le 3$) and $|I'(g_\varepsilon(t,v))|\le C_\varepsilon\langle v\rangle^{-2}$ uniformly on $[t_1,t_2]\times\R^3$, where $I'(g)=-2\Delta\log g-|\nabla\log g|^2=-\frac{2\Delta g}{g}+\frac{|\nabla g|^2}{g^2}$. Introducing the smooth symmetric pair functions $H_{\mathrm{mix}}(t,v,w):=f(t,v)a(w)+a(v)f(t,w)$ and $H_{aa}(v,w):=a(v)a(w)$ (so $G_\varepsilon-F=\varepsilon H_{\mathrm{mix}}+\varepsilon^2 H_{aa}$), define the symmetric mixed error
\[
R_\varepsilon(t,v):=\int_{\R^3}|v-w|^\gamma\bigl(B_b H_{\mathrm{mix}}(t,\cdot,\cdot)+\varepsilon\,B_b H_{aa}\bigr)(v,w)\dd w,
\]
where $B_b$ acts on each collision sphere $\Sph_{m,r}$ via azimuthal averaging (matching $Q_{\mathrm B}(g_\varepsilon,g_\varepsilon)-Q_{\mathrm B}(f,f)=\varepsilon R_\varepsilon$ identically without splitting $H_{\mathrm{mix}}$ into nonsymmetric pieces). Differentiating $t\mapsto I(g_\varepsilon(t))$ under the integral sign using $\partial_t g_\varepsilon=\partial_t f=Q_{\mathrm B}(f,f)=Q_{\mathrm B}(g_\varepsilon,g_\varepsilon)-\varepsilon R_\varepsilon$ gives
\begin{equation}\label{eq:lift-reg-split}
I(g_\varepsilon(t_1))-I(g_\varepsilon(t_2))=\int_{t_1}^{t_2}\bigl(-\langle I'(g_\varepsilon),\,Q_{\mathrm B}(g_\varepsilon,g_\varepsilon)\rangle\bigr)\dd t+\varepsilon\int_{t_1}^{t_2}\langle I'(g_\varepsilon),\,R_\varepsilon\rangle\dd t.
\end{equation}

\emph{Step 2: Static lifted inequality at fixed $\varepsilon>0$.} Let $b_\delta:=\min(b^{\mathrm{sym}},\delta^{-1})\in L^\infty([-1,1])$ ($\delta\downarrow0$), and define the linear lifted operator $\widetilde Q_{\mathrm B,\delta}(G)(v,w):=|v-w|^\gamma(B_{b_\delta}G_{m,r})(\omega)$. For any smooth symmetric pair function $H(v,w)$ satisfying $|D^jH(v,w)|\le C\langle(v,w)\rangle^{-K}$ ($0\le j\le 2$), the restriction $H_{m,r}(\omega)=H(m+\frac r2\omega,m-\frac r2\omega)$ is even on $\Sph$. Given $\omega,\sigma\in\Sph$, replace $\sigma$ by the nearer of $\pm\sigma$ to $\omega$ (using evenness of $H_{m,r}$), so the geodesic angle $\alpha\in[0,\frac\pi2]$ satisfies $\alpha\le\frac\pi2\sin\alpha=\frac\pi2\sqrt{1-c^2}$ ($c=\omega\cdot\sigma$). Along the unit-speed great circle $\gamma(\tau):=\cos\tau\,\omega+\sin\tau\,w_\perp$ ($\tau\in[0,\alpha]$, $w_\perp\in\mathbb S^1\subset\omega^\perp$), pair energy $|v(\tau)|^2+|w(\tau)|^2=2|m|^2+\frac12 r^2=|v|^2+|w|^2$ is constant (so $\langle(v(\tau),w(\tau))\rangle=\langle(v,w)\rangle$). Writing $H_{m,r}(\gamma(\alpha))-H_{m,r}(\omega)=\alpha\partial_\tau H_{m,r}(\gamma(0))+\int_0^\alpha(\alpha-\tau)\partial_\tau^2 H_{m,r}(\gamma(\tau))\dd\tau$, averaging over $\pm w_\perp$ cancels the first variation $\alpha\partial_\tau H_{m,r}(\gamma(0))$, while in relative coordinates $z=v-w$, $|\partial_\tau^2 H_{m,r}(\gamma(\tau))|\le C(r|\nabla_z H|+r^2|D_z^2 H|)$ along $\gamma$. Since $H$ is even in $z$, $\nabla_z H(m,0)=0$, so $|\nabla_z H|\le r\sup_{|z'|\le r}|D_z^2 H(m,z')|\le C r\langle(v,w)\rangle^{-K}$ for $r\le 1$, whereas $r\le r^2$ for $r\ge 1$. Integrating over $\tau\in[0,\alpha]$ yields
\begin{equation}\label{eq:azim-cancel}
\Bigl|\int_{\mathbb S^1}\bigl(H(v',w')-H(v,w)\bigr)\frac{\dd w_\perp}{2\pi}\Bigr|\;\le\;C'\,(1-c^2)\,r^2\,\langle(v,w)\rangle^{-K}.
\end{equation}
Integrating~\eqref{eq:azim-cancel} against $b_\delta(c)\frac{\dd c}{2}$ bounds $|r^\gamma B_{b_\delta}H|\le C'B_2(b)\,r^{\gamma+2}\langle(v,w)\rangle^{-K}$, which is in $L^1(\R^6)$ uniformly in $\delta>0$ since $\gamma\in[-3,1]$ ($\int_0^1 r^{\gamma+4}\dd r<\infty$) and $K=12>8+\gamma$. Applying this to $H=G_\varepsilon$ (which obeys $|D^j G_\varepsilon(v,w)|\le C\langle v\rangle^{-K}\langle w\rangle^{-K}\le C\langle(v,w)\rangle^{-K}$ for $0\le j\le 3$) and using $|I'(g_\varepsilon)|\le C_\varepsilon\langle v\rangle^{-2}$ yields by dominated convergence as $\delta\downarrow0$ (at fixed $\varepsilon>0$)
\[
-\langle I'(g_\varepsilon),\,Q_{\mathrm B}(g_\varepsilon,g_\varepsilon)\rangle
=\lim_{\delta\downarrow0}\Bigl(-\frac12\bigl\langle I_{\R^6}'(G_\varepsilon),\,\widetilde Q_{\mathrm B,\delta}(G_\varepsilon)\bigr\rangle\Bigr),
\]
using $I_{\R^6}'(G_\varepsilon)(v,w)=I'(g_\varepsilon)(v)+I'(g_\varepsilon)(w)$ and symmetry in $(v,w)$.

At fixed $\varepsilon,\delta>0$, write $|\nabla_v\log G_\varepsilon|^2+|\nabla_w\log G_\varepsilon|^2=\frac12|\nabla_m\log G_\varepsilon|^2+2|\partial_r\log G_\varepsilon|^2+\frac{2}{r^2}|\nabla_{\Sph}\log G_\varepsilon|^2$, so $I_{\R^6}(G_\varepsilon)=\frac12I_{\mathrm{cm}}(G_\varepsilon)+2I_{\mathrm{rad}}(G_\varepsilon)+2I_{\mathrm{ang}}(G_\varepsilon)$. All integrations by parts below are justified by the separately bounded derivatives $|D_v^j\log g_\varepsilon(v)|\le C_\varepsilon\langle v\rangle^{-j}\le C_\varepsilon$ (which give $|\partial_r\log G_\varepsilon|\le C_\varepsilon\min(r,1)$ since $\partial_r\log G_\varepsilon$ vanishes at $r=0$ by evenness), the joint pair decay $|D^j G_\varepsilon(v,w)|\le C\langle(v,w)\rangle^{-K}$ ($K=12$), and the fixed-cutoff bound $|B_{b_\delta}G_\varepsilon|\le C_\delta\min(r^2,1)\langle(v,w)\rangle^{-K}$ (combining~\eqref{eq:azim-cancel} on $r\le1$ with pair-energy conservation on $r\ge1$):
\begin{enumerate}
\item[(1)] \emph{Center-of-mass term.} Since $\nabla_m$ commutes with $r^\gamma B_{b_\delta}$, setting $W:=\nabla_m\log G_\varepsilon$ gives
\[
-\bigl\langle I_{\mathrm{cm}}'(G_\varepsilon),\,r^\gamma B_{b_\delta} G_\varepsilon\bigr\rangle
=\iint r^\gamma b_\delta(\omega\cdot\sigma)\,G_\varepsilon'|W'-W|^2\;\ge\;0.
\]
\item[(2)] \emph{Radial term.} Setting $h:=\log G_\varepsilon$, integrating by parts in $r\in(0,\infty)$ (the boundary term $2r^{2+\gamma}(\partial_r h)B_{b_\delta}G_\varepsilon$ vanishes at $r=0$ as $O(r^{\gamma+5})$ since $h$ is even in $r$ and $B_{b_\delta}G_\varepsilon=O(r^2)$, and at $r=\infty$ as $O(r^{2+\gamma}\langle(v,w)\rangle^{-K})$), differentiating $\partial_r(r^\gamma B_{b_\delta}G_\varepsilon)=r^\gamma B_{b_\delta}(\partial_r G_\varepsilon)+\gamma r^{\gamma-1}B_{b_\delta}G_\varepsilon$, and symmetrizing $\omega\leftrightarrow\sigma$ yields
\begin{multline*}
-\bigl\langle I_{\mathrm{rad}}'(G_\varepsilon),\,r^\gamma B_{b_\delta} G_\varepsilon\bigr\rangle
=4\pi\iint_{\R^3\times(0,\infty)}\iint_{\Sph\times\Sph}\Bigl[\frac12r^\gamma(G_\varepsilon'+G_\varepsilon)(\partial_r h'-\partial_r h)^2\\
+\gamma r^{\gamma-1}(\partial_r h'-\partial_r h)(G_\varepsilon'-G_\varepsilon)\Bigr]b_\delta(\omega\cdot\sigma)\dd\sigma_{\Sph}(\sigma)\dd\sigma_{\Sph}(\omega)\,r^2\dd r\,\dd m.
\end{multline*}
Completing the square pointwise in $(\partial_r h'-\partial_r h)$ bounds the bracket below by $-\frac{\gamma^2}{2}r^{\gamma-2}(G_\varepsilon'-G_\varepsilon)^2/(G_\varepsilon'+G_\varepsilon)$, so
\[
-2\bigl\langle I_{\mathrm{rad}}'(G_\varepsilon),\,r^\gamma B_{b_\delta} G_\varepsilon\bigr\rangle\;\ge\;-4\pi\iint_{\R^3\times(0,\infty)}r^{\gamma-2}\cdot\gamma^2\,\mathcal H_{b_\delta}(G_{\varepsilon,m,r})\,r^2\dd r\,\dd m.
\]
\item[(3)] \emph{Angular term.} By Lemma~\ref{lem:general-curv}(a) on each fiber $(m,r)$,
\[
-2\bigl\langle I_{\mathrm{ang}}'(G_\varepsilon),\,r^\gamma B_{b_\delta} G_\varepsilon\bigr\rangle
=4\pi\iint_{\R^3\times(0,\infty)}r^{\gamma-2}\cdot 4\,\mathcal K_{b_\delta}(G_{\varepsilon,m,r})\,r^2\dd r\,\dd m.
\]
\end{enumerate}
Summing~(1)--(3) and dividing by $2$ gives
\[
-\frac12\bigl\langle I_{\R^6}'(G_\varepsilon),\,\widetilde Q_{\mathrm B,\delta}(G_\varepsilon)\bigr\rangle
\;\ge\;4\pi\iint_{\R^3\times(0,\infty)}r^{\gamma-2}\Bigl(2\,\mathcal K_{b_\delta}(G_{\varepsilon,m,r})-\frac{\gamma^2}{2}\,\mathcal H_{b_\delta}(G_{\varepsilon,m,r})\Bigr)\,r^2\dd r\,\dd m.
\]
At fixed $\varepsilon>0$, we have $\mathcal H_{b_\delta}(G_{\varepsilon,m,r})\le\frac{B_2(b)}{4}I_{\Sph}(G_{\varepsilon,m,r})$ by Lemma~\ref{lem:general-curv}(b), and since $|\nabla\log g_\varepsilon(v)-\nabla\log g_\varepsilon(w)|\le C_\varepsilon\min(r,1)$ we have $r^{\gamma-2}I_{\Sph}(G_{\varepsilon,m,r})\,r^2\le C_\varepsilon r^{\gamma+2}\min(r^2,1)\langle(v,w)\rangle^{-K}\in L^1(\R^3\times(0,\infty))$. Letting $\delta\downarrow0$ by monotone convergence on $\mathcal K_{b_\delta}$ and dominated convergence on $\mathcal H_{b_\delta}$ yields
\begin{equation}\label{eq:lift-eps-static}
-\langle I'(g_\varepsilon),\,Q_{\mathrm B}(g_\varepsilon,g_\varepsilon)\rangle
\;\ge\;4\pi\iint_{\R^3\times(0,\infty)}r^{\gamma-2}\Bigl(2\,\mathcal K_b(G_{\varepsilon,m,r})-\frac{\gamma^2}{2}\,\mathcal H_b(G_{\varepsilon,m,r})\Bigr)\,r^2\dd r\,\dd m.
\end{equation}

\emph{Step 3: Passing to the limit $\varepsilon\downarrow0$.} Since both $H_{\mathrm{mix}}$ and $H_{aa}$ are smooth, symmetric in $(v,w)$, and obey $|D^j H(v,w)|\le C\langle v\rangle^{-K}\langle w\rangle^{-K}\le C\langle(v,w)\rangle^{-K}$ ($0\le j\le 2$), applying~\eqref{eq:azim-cancel} to $H_{\mathrm{mix}}$ and $H_{aa}$ and integrating over $w\in\R^3$ (splitting $|v-w|\le\frac12\langle v\rangle$ and $|v-w|>\frac12\langle v\rangle$) gives the $\varepsilon$-uniform bound $|R_\varepsilon(t,v)|\le C_KB_2(b)\langle v\rangle^{\gamma+5-K}\in L^1([t_1,t_2]\times\R^3)$ (since $K=12$ and $\gamma\le1$). Next, for any nonnegative $C^2$ function $h$ on $\R^3$ and any unit vector $e\in\Sph$, minimizing $0\le h(v+se)\le h(v)+s(e\cdot\nabla h(v))+\frac{s^2}{2}\sup_{B_1(v)}|D^2h|$ over $s\in[-1,1]$ yields $|\nabla h(v)|^2/h(v)\le 6(\sup_{B_1(v)}h+\sup_{B_1(v)}|D^2h|)$. Applying this to $h=g_\varepsilon$ and using $\varepsilon/g_\varepsilon\le 1/a$ together with $\sup_{B_1(v)}(g_\varepsilon+|D^2g_\varepsilon|)\le C_K'a(v)$ uniformly in $\varepsilon\in(0,1)$ and $t\in[t_1,t_2]$ gives
\[
\varepsilon\bigl|I'(g_\varepsilon(t,v))\bigr|\;\le\;\frac{2|\Delta g_\varepsilon(t,v)|}{a(v)}+\frac{1}{a(v)}\,\frac{|\nabla g_\varepsilon(t,v)|^2}{g_\varepsilon(t,v)}\;\le\;C_K''
\]
uniformly on $(0,1)\times[t_1,t_2]\times\R^3$. Since $f(t,v)>0$, $\varepsilon I'(g_\varepsilon(t,v))\to0$ pointwise as $\varepsilon\downarrow0$, so dominated convergence yields $\lim_{\varepsilon\downarrow0}\varepsilon\int_{t_1}^{t_2}\langle I'(g_\varepsilon),R_\varepsilon\rangle\dd t=0$.

Insert~\eqref{eq:lift-eps-static} into~\eqref{eq:lift-reg-split}. By convexity and $1$-homogeneity of $I$, $I(g_\varepsilon(t_1))=I(f_{t_1}+\varepsilon a)\le I(f_{t_1})+\varepsilon I(a)\to I(f_{t_1})$, while Fatou's lemma gives $I(f_{t_2})\le\liminf_{\varepsilon\downarrow0}I(g_\varepsilon(t_2))$. Because $\Lambda_b\ge\frac{\gamma^2}{4}$, the integrand of~\eqref{eq:lift-eps-static} is nonnegative on every fiber $(t,m,r)$. Moreover, for each fixed $(t,m,r)$, $G_{\varepsilon,t,m,r}\to F_{t,m,r}>0$ in $C^2(\Sph)$, so dominated convergence on $\Sph\times\Sph$ gives $\mathcal K_b(G_{\varepsilon,t,m,r})\to\mathcal K_b(F_{t,m,r})$ and $\mathcal H_b(G_{\varepsilon,t,m,r})\to\mathcal H_b(F_{t,m,r})$. Applying Fatou's lemma over $(t,m,r)\in[t_1,t_2]\times\R^3\times(0,\infty)$ establishes~\eqref{eq:boltz-lift-raw}.

\emph{(b)} By definition~\eqref{eq:Lambdab-def} of $\Lambda_b>\frac{\gamma^2}{4}$ with $\eta=1-\frac{\gamma^2}{4\Lambda_b}\in(0,1]$, every fiber obeys
\[
2\,\mathcal K_b(F_{t,m,r})-\frac{\gamma^2}{2}\,\mathcal H_b(F_{t,m,r})
=2\eta\,\mathcal K_b(F_{t,m,r})+\frac{\gamma^2}{2\Lambda_b}\bigl(\mathcal K_b(F_{t,m,r})-\Lambda_b\,\mathcal H_b(F_{t,m,r})\bigr)
\;\ge\;2\eta\,\mathcal K_b(F_{t,m,r}).
\]
Applying Theorem~\ref{thm:superlinear-sub}(a)--(b) to $\mathcal K_b(F_{t,m,r})\ge c_1\mathcal K_{b_{\mathrm{pow},s}}(F_{t,m,r})$ and inserting into~\eqref{eq:boltz-lift-raw} yields~\eqref{eq:boltz-lift-superlinear} directly (using $\dd\nu_{f_t}(m,r)=4\pi r^2M_t(m,r)\dd r\,\dd m$). The final sentence follows immediately from Theorem~\ref{thm:phys-bq}.
\end{proof}

\section{Zero-additive-constant covariance coercivity and the universal Fisher dissipation inequality}\label{sec:coercivity-diff}

In this section we combine the superlinear spherical dissipation estimate of Section~\ref{sec:superlinear-sub} with an exact algebraic identity for the Maxwell--Landau entropy production functional $\mathcal D_{\mathrm L,0}(f)$ on $\R^3$ to obtain a unified, zero-additive-constant integrated dissipation inequality for the relative Fisher information $I(f_t\,|\,M)$ along both the 3D spatially homogeneous non-cutoff Boltzmann equation ($0<s<1$, $-3<\gamma\le 1$, covering all physical inverse-power-law potentials $q>2$) and the 3D Landau equation ($s=1$, $-3\le\gamma\le 1$, including physical Coulomb $\gamma=-3$).

Throughout Sections~\ref{sec:coercivity-diff} and~\ref{sec:creation-relax}, a probability density $f$ on $\R^3$ is called \emph{normalized} if
\begin{equation}\label{eq:pde-norm}
\int_{\R^3}f(v)\dd v=1,\qquad \int_{\R^3}v\,f(v)\dd v=0,\qquad \int_{\R^3}|v|^2f(v)\dd v=3.
\end{equation}
We denote the standard centered Maxwellian by $M(v):=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$, the relative entropy by $H(f\,|\,M):=\int_{\R^3}f\log(f/M)\dd v\ge 0$, the Euclidean Fisher information by $I(f):=\int_{\R^3}|\nabla\log f|^2f\dd v=4\int_{\R^3}|\nabla\sqrt f|^2\dd v$, and the relative Fisher information by
\[
I(f\,|\,M):=\int_{\R^3}\Bigl|\nabla\log\frac{f(v)}{M(v)}\Bigr|^2f(v)\dd v=\int_{\R^3}\bigl|\nabla\log f(v)+v\bigr|^2f(v)\dd v=I(f)-3\ge 0,
\]
where the last equality holds for every normalized density with $I(f)<\infty$ via radial cutoff $\chi_R(v)=\chi(v/R)$ and integration by parts $\int_{\R^3}v\cdot\nabla f\dd v=-3$. For $r\ge 0$ we write $M_r(f):=\int_{\R^3}|v|^r f(v)\dd v$ and $\widetilde M_r(f):=\int_{\R^3}\langle v\rangle^r f(v)\dd v$, where $\langle v\rangle:=(1+|v|^2)^{1/2}$ (so $\widetilde M_2(f)=4$ under~\eqref{eq:pde-norm}).

\subsection{Exact covariance coercivity without additive error}\label{sec:cov-coercivity}

For any normalized density $f$ on $\R^3$, let $\Theta_f:=\int_{\R^3}(v\otimes v)f(v)\dd v$ denote its $3\times 3$ symmetric positive-semidefinite covariance matrix ($\operatorname{tr}\Theta_f=3$), with eigenvalues $0\le\lambda_1\le\lambda_2\le\lambda_3$ ($\lambda_1+\lambda_2+\lambda_3=3$). Whenever $\Theta_f>0$, let $M_{\Theta_f}(v):=(2\pi)^{-3/2}(\det\Theta_f)^{-1/2}\exp(-\frac12 v^\top\Theta_f^{-1}v)$ denote the centered anisotropic Gaussian with covariance $\Theta_f$. Define the lifted Maxwell--Landau quadratic form
\begin{equation}\label{eq:DL0-def}
\mathcal D_{\mathrm L,0}(f):=\frac12\iint_{\R^3\times\R^3}\bigl|(v-w)\times\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)\bigr|^2 f(v)f(w)\dd v\dd w\in[0,\infty].
\end{equation}

For Maxwell molecules ($\gamma=0$), coercivity of $\mathcal D_{\mathrm L,0}(f)$ in terms of $I(f\,|\,M)$ without an additive constant (with directional-temperature factor related to $3-\lambda_{\max}(\Theta_f)$) goes back to Desvillettes and Villani~\cite[Part~II]{DV00} and Villani~\cite{Vi03} (recalled in~\cite[Remark~1.1(2)]{CDH17} and~\cite[(24.10)]{Vi25}, where~\cite[(24.10)]{Vi25} indexes the same functional as $D_{\mathrm L}$ with $\gamma=2$). The following lemma records our exact zero-defect orthogonal decomposition~\eqref{eq:DL0-exact-id} together with the explicit Gaussian-entropy lower bound $\frac{2}{\sqrt3}\mathrm e^{-H(f|M)}$ used in Theorem~\ref{thm:fisher-ode}.

\begin{lemma}[Exact covariance decomposition and explicit zero-additive coercivity]\label{lem:cov-coercivity}
Let $f$ be a normalized probability density on $\R^3$ with $I(f)<\infty$ and $M_4(f)<\infty$ (in particular $H(f\,|\,M)\le\frac12 I(f\,|\,M)<\infty$). Then $\Theta_f$ is strictly positive definite, $W(v):=\nabla\log(f(v)/M_{\Theta_f}(v))=\nabla\log f(v)+\Theta_f^{-1}v$ (defined a.e.\ on $\{f>0\}$) satisfies the exact decompositions
\begin{align}
I(f\,|\,M)&=\bigl(\operatorname{tr}(\Theta_f^{-1})-3\bigr)+I(f\,|\,M_{\Theta_f}),\label{eq:fisher-cov-split}\\
\mathcal D_{\mathrm L,0}(f)&=\int_{\R^3}\bigl|v\times\nabla\log f(v)\bigr|^2f(v)\dd v+3\bigl(\operatorname{tr}(\Theta_f^{-1})-3\bigr)+\int_{\R^3}W(v)^\top\bigl(3I_3-\Theta_f\bigr)W(v)\,f(v)\dd v\label{eq:DL0-exact-id}
\end{align}
(where both sides of~\eqref{eq:DL0-exact-id} may equal $+\infty$ if $\int_{\R^3}|v\times\nabla\log f|^2f\dd v=+\infty$, and both sides are finite whenever $\int_{\R^3}|v|^2|\nabla\log f|^2f\dd v<\infty$), and consequently
\begin{equation}\label{eq:DL0-coercive}
\mathcal D_{\mathrm L,0}(f)\ge\bigl(3-\lambda_{\max}(\Theta_f)\bigr)\,I(f\,|\,M)\ge\frac{2}{\sqrt3}\,\mathrm e^{-H(f\,|\,M)}\,I(f\,|\,M).
\end{equation}
\end{lemma}
\begin{proof}
We first establish the spectral lower bound on $\Theta_f$. For any $\varepsilon>0$, set $\Theta_\varepsilon:=\Theta_f+\varepsilon I_3>0$ and let $M_{\Theta_\varepsilon}$ be the centered Gaussian with covariance $\Theta_\varepsilon$. By nonnegativity of relative entropy $H(f\,|\,M_{\Theta_\varepsilon})\ge 0$ and $\operatorname{tr}(\Theta_\varepsilon^{-1}\Theta_f)\le 3$,
\begin{align*}
0\le H(f\,|\,M_{\Theta_\varepsilon})
&=\int_{\R^3}f\log f\dd v+\frac32\log(2\pi)+\frac12\log(\det\Theta_\varepsilon)+\frac12\operatorname{tr}(\Theta_\varepsilon^{-1}\Theta_f)\\
&\le H(f\,|\,M)+\frac12\log(\det\Theta_\varepsilon),
\end{align*}
using $\int_{\R^3}f\log f\dd v=H(f\,|\,M)-\frac32\log(2\pi\mathrm e)$. Letting $\varepsilon\downarrow 0$ shows $\det\Theta_f=\lambda_1\lambda_2\lambda_3\ge\mathrm e^{-2H(f\,|\,M)}>0$, so $\Theta_f>0$ and $0\le H(f\,|\,M_{\Theta_f})=H(f\,|\,M)+\frac12\log(\det\Theta_f)$. Since $\lambda_3=\lambda_{\max}(\Theta_f)<3$ and $\lambda_1\lambda_2\le\frac14(\lambda_1+\lambda_2)^2$,
\begin{equation}\label{eq:cov-gap-bound}
\mathrm e^{-2H(f\,|\,M)}\le\lambda_1\lambda_2\lambda_3\le\frac34(\lambda_1+\lambda_2)^2
\implies 3-\lambda_{\max}(\Theta_f)=\lambda_1+\lambda_2\ge\frac{2}{\sqrt3}\,\mathrm e^{-H(f\,|\,M)}.
\end{equation}

Set $U(v):=\nabla\log f(v)=-\Theta_f^{-1}v+W(v)$ (defined in $L^2(f)$ via $\nabla f=2\sqrt f\,\nabla\sqrt f$, since $I(f)=4\|\nabla\sqrt f\|_2^2<\infty$). Testing $\nabla f$ against a smooth radial cutoff $\chi_R(v)=\chi(v/R)$ and against $\chi_R(v)v$ (using $f\in L^1_2(\R^3)$ and $\nabla f\in L^1(\R^3)$ with $|\nabla\chi_R(v)\otimes v|\le C\mathbf 1_{\{|v|\ge R\}}$) and sending $R\to\infty$ gives $\int_{\R^3}U(v)f(v)\dd v=0$ and $\int_{\R^3}(U(v)\otimes v)f(v)\dd v=-I_3$ (in particular $\int_{\R^3}(v\cdot U(v))f(v)\dd v=-3$), whence
\[
\int_{\R^3}W(v)f(v)\dd v=0,\qquad \int_{\R^3}\bigl(W(v)\otimes v\bigr)f(v)\dd v=-I_3+\Theta_f^{-1}\Theta_f=0.
\]
Hence $W$ is $L^2(f)$-orthogonal to every linear function of $v$. Writing $U(v)+v=(I_3-\Theta_f^{-1})v+W(v)$ yields
\begin{align*}
I(f\,|\,M)&=\operatorname{tr}\bigl(\Theta_f(I_3-\Theta_f^{-1})^2\bigr)+I(f\,|\,M_{\Theta_f})\\
&=\operatorname{tr}(\Theta_f-2I_3+\Theta_f^{-1})+I(f\,|\,M_{\Theta_f})=\bigl(\operatorname{tr}(\Theta_f^{-1})-3\bigr)+I(f\,|\,M_{\Theta_f}),
\end{align*}
which proves~\eqref{eq:fisher-cov-split}.

To prove~\eqref{eq:DL0-exact-id}, notice first that by $M_4(f)<\infty$ and $I(f)<\infty$ we have $\int_{\R^3}|v|^2|U(v)|f(v)\dd v\le M_4(f)^{1/2}I(f)^{1/2}<\infty$, so the cross term $((v-w)\times U(v))\cdot((v-w)\times U(w))$ is absolutely integrable against $f(v)f(w)\dd v\dd w$. Expanding
\begin{multline*}
\bigl|(v-w)\times(U(v)-U(w))\bigr|^2=\bigl|(v-w)\times U(v)\bigr|^2+\bigl|(v-w)\times U(w)\bigr|^2\\
-2\bigl((v-w)\times U(v)\bigr)\cdot\bigl((v-w)\times U(w)\bigr)
\end{multline*}
and integrating against $\frac12 f(v)f(w)\dd v\dd w$, the diagonal terms yield (using $\int_{\R^3}(v-w)\otimes(v-w)f(w)\dd w=v\otimes v+\Theta_f$ and $\int_{\R^3}|v-w|^2f(w)\dd w=|v|^2+3$)
\begin{align*}
\iint_{\R^3\times\R^3}\bigl|(v-w)\times U(v)\bigr|^2 f(v)f(w)\dd v\dd w
&=\int_{\R^3}\Bigl((|v|^2+3)|U|^2-U^\top(v\otimes v+\Theta_f)U\Bigr)f\dd v\\
&=\int_{\R^3}\Bigl(|v\times U(v)|^2+U(v)^\top(3I_3-\Theta_f)U(v)\Bigr)f(v)\dd v,
\end{align*}
which is finite if and only if $\int_{\R^3}|v\times U(v)|^2f(v)\dd v<\infty$ (and equals $+\infty$ on both sides otherwise, making~\eqref{eq:DL0-coercive} trivial). For the absolutely integrable cross term, apply $(a\times b)\cdot(a\times c)=|a|^2(b\cdot c)-(a\cdot b)(a\cdot c)$ with $a=v-w$, $b=U(v)$, $c=U(w)$, and invoke $\int Uf=0$ and $\int(U\otimes v)f=-I_3$:
\begin{align*}
&-\iint_{\R^3\times\R^3}|v-w|^2\bigl(U(v)\cdot U(w)\bigr)f(v)f(w)\dd v\dd w
=2\sum_{\alpha,\beta=1}^3\Bigl(\int_{\R^3}v_\alpha U_\beta f\dd v\Bigr)^2=2\|{-}I_3\|_{\mathrm{HS}}^2=6,\\
&\iint_{\R^3\times\R^3}\bigl((v-w)\cdot U(v)\bigr)\bigl((v-w)\cdot U(w)\bigr)f(v)f(w)\dd v\dd w\\
&\qquad=-\Bigl(\int_{\R^3}(v\cdot U)f\dd v\Bigr)^2-\sum_{\alpha,\beta=1}^3\Bigl(\int_{\R^3}v_\beta U_\alpha f\dd v\Bigr)\Bigl(\int_{\R^3}w_\alpha U_\beta f\dd w\Bigr)=-9-3=-12.
\end{align*}
Adding the diagonal and cross terms gives $\mathcal D_{\mathrm L,0}(f)=\int_{\R^3}(|v\times U|^2+U^\top(3I_3-\Theta_f)U)f\dd v-6$. Substituting $U=-\Theta_f^{-1}v+W$ and using $\int(W\otimes v)f=0$ yields
\begin{align*}
\int_{\R^3}U^\top(3I_3-\Theta_f)U\,f\dd v-6
&=\operatorname{tr}\bigl(\Theta_f^{-1}(3I_3-\Theta_f)\bigr)-6+\int_{\R^3}W^\top(3I_3-\Theta_f)W\,f\dd v\\
&=3\bigl(\operatorname{tr}(\Theta_f^{-1})-3\bigr)+\int_{\R^3}W^\top(3I_3-\Theta_f)W\,f\dd v,
\end{align*}
which establishes~\eqref{eq:DL0-exact-id}. Finally, since $|v\times U|^2\ge 0$, $3I_3-\Theta_f\ge(3-\lambda_{\max}(\Theta_f))I_3$, and $3-\lambda_{\max}(\Theta_f)=\lambda_1+\lambda_2\le 2<3$ (as $\lambda_{\max}(\Theta_f)\ge 1$), comparing~\eqref{eq:DL0-exact-id} with~\eqref{eq:fisher-cov-split} and applying~\eqref{eq:cov-gap-bound} proves~\eqref{eq:DL0-coercive}.
\end{proof}

\subsection{Unified integrated Fisher dissipation inequality for Boltzmann and Landau}\label{sec:universal-ode}

We consider both the 3D spatially homogeneous Boltzmann equation
\begin{equation}\label{eq:boltz-pde-sec4}
\partial_t f(t,v)=Q_{\mathrm B}(f,f)(t,v):=\int_{\R^3}\int_{\Sph}\bigl(f(t,v')f(t,w')-f(t,v)f(t,w)\bigr)\,|v-w|^\gamma b(\sigma\cdot\omega)\dd\sigma_{\Sph}(\omega)\dd w
\end{equation}
(where $\sigma:=(v-w)/|v-w|$, $v':=\frac{v+w}{2}+\frac{|v-w|}{2}\omega$, $w':=\frac{v+w}{2}-\frac{|v-w|}{2}\omega$, and $\dd\sigma_{\Sph}$ is the normalized uniform probability measure on $\Sph$), and the 3D spatially homogeneous Landau equation
\begin{equation}\label{eq:landau-pde-sec4}
\partial_t f(t,v)=Q_{\mathrm L}(f,f)(t,v):=\nabla_v\cdot\int_{\R^3}|v-w|^{\gamma+2}\Pi(v-w)\bigl(f(t,w)\nabla f(t,v)-f(t,v)\nabla f(t,w)\bigr)\dd w,
\end{equation}
where $\Pi(z):=I_3-\frac{z\otimes z}{|z|^2}$ is the orthogonal projection onto $z^\perp$.

\begin{theorem}[Universal integrated Fisher dissipation inequality for 3D Boltzmann and Landau]\label{thm:fisher-ode}
Let $f:(0,T]\times\R^3\to(0,\infty)$ be a smooth strictly positive normalized solution with uniform Schwartz control on every compact subinterval $[t_1,t_2]\subset(0,T]$ (i.e.\ $f\in C^1([t_1,t_2];\mathcal S(\R^3))$ with finite $I(f_t)$ for every $t\in(0,T]$) and $H(f_t\,|\,M)\le H_0$ for all $t\in(0,T]$.
\begin{enumerate}
\item[(a)] \emph{(3D non-cutoff Boltzmann, $0<s<1$, $-3<\gamma\le 1$.)} Assume $f$ solves~\eqref{eq:boltz-pde-sec4} with an angular kernel $b$ satisfying $0<B_2(b)<\infty$, the lower comparison $b^{\mathrm{sym}}\ge c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}$ ($c_1>0$), and the spherical $\Gamma_2$ inequality $\mathcal K_b\ge\Lambda_*\mathcal H_b$ with certified constant $\Lambda_*>\gamma^2/4$ (in particular, by Theorem~\ref{thm:phys-bq}, this holds for every physical 3D inverse-power-law scattering kernel $b_{\mathrm{col},q}$, $q>2$, with $s=\frac{1}{q-1}$ and $\gamma=\frac{q-5}{q-1}$). Then with the explicit constant $c_s^{\mathrm{sup}}:=\frac{1}{54{,}400(1-s)}>0$ of Theorem~\ref{thm:superlinear-sub}, for EVERY $\theta\in(0,s]$ and every compact interval $[t_1,t_2]\subset(0,T]$,
\begin{equation}\label{eq:boltz-fisher-ode}
I(f_{t_2}\,|\,M)+\kappa_{\mathrm B}(H_0,s,\gamma,b)\int_{t_1}^{t_2}\frac{I(f_\tau\,|\,M)^{1+\theta}}{M_{(2-\gamma)/\theta}(f_\tau)^\theta}\dd\tau\le I(f_{t_1}\,|\,M),
\end{equation}
where the $\theta$-independent constant is given explicitly by
\[
\kappa_{\mathrm B}(H_0,s,\gamma,b):=c_1\,c_s^{\mathrm{sup}}\,\frac{4\Lambda_*-\gamma^2}{2\Lambda_*}\,2^{-(2-\gamma)}\,\Bigl(\frac{1}{\sqrt3}\,\mathrm e^{-H_0}\Bigr)^2>0.
\]
\item[(b)] \emph{(3D Landau, $s=1$, $-3\le\gamma\le 1$, including physical Coulomb $\gamma=-3$.)} Assume $f$ solves~\eqref{eq:landau-pde-sec4} with $-3\le\gamma\le 1$ (indeed the algebraic margin $40-2\gamma^2>0$ holds up to $-\sqrt{20}<\gamma\le 1$). Then for EVERY $\theta\in(0,1]$ and every compact interval $[t_1,t_2]\subset(0,T]$,
\begin{equation}\label{eq:landau-fisher-ode}
I(f_{t_2}\,|\,M)+\kappa_{\mathrm L}(H_0,\gamma)\int_{t_1}^{t_2}\frac{I(f_\tau\,|\,M)^{1+\theta}}{M_{(2-\gamma)/\theta}(f_\tau)^\theta}\dd\tau\le I(f_{t_1}\,|\,M),
\end{equation}
where the $\theta$-independent constant is given explicitly by
\[
\kappa_{\mathrm L}(H_0,\gamma):=\min\Bigl\{40-2\gamma^2,\,\frac12\Bigr\}\,2^{-(2-\gamma)}\,\Bigl(\frac{1}{\sqrt3}\,\mathrm e^{-H_0}\Bigr)^2>0
\]
(so $\min\{40-2\gamma^2,\frac12\}=\frac12$ throughout the entire range $-3\le\gamma\le 1$).
\end{enumerate}
\end{theorem}
\begin{proof}
We first record the static H\"older lower bound for any smooth strictly positive normalized density $f$ on $\R^3$ with $I(f)<\infty$, $M_4(f)<\infty$, and $H(f\,|\,M)\le H_0$. Put $F(v,w):=f(v)f(w)$ and pass to center-of-mass and polar relative-velocity coordinates $(m,r,\sigma)\in\R^3\times(0,\infty)\times\Sph$ via $v=m+\frac r2\sigma$, $w=m-\frac r2\sigma$, with Jacobian $\dd v\dd w=4\pi r^2\dd m\dd r\dd\sigma_{\Sph}(\sigma)$. On each fiber $(m,r)$, $f_{m,r}(\sigma):=F(m+\frac r2\sigma,m-\frac r2\sigma)$ is strictly positive and even on $\Sph$, with fiber mass $M(m,r):=\int_{\Sph}f_{m,r}(\sigma)\dd\sigma_{\Sph}(\sigma)$ and fiber-normalized spherical Fisher information $u(m,r):=I_{\Sph}(f_{m,r})/M(m,r)\ge 0$. Because $\iint F\dd v\dd w=1$, $\dd\nu_f(m,r):=4\pi r^2 M(m,r)\dd m\dd r$ is a probability measure on $\R^3\times(0,\infty)$. Since $\nabla_{\Sph}\log f_{m,r}(\sigma)=\frac r2\Pi(\sigma)(\nabla\log f(v)-\nabla\log f(w))$ has squared norm $\frac14|(v-w)\times(\nabla\log f(v)-\nabla\log f(w))|^2$, integrating against $\dd\sigma_{\Sph}(\sigma)$ and $4\pi r^2\dd m\dd r$ yields
\begin{multline}\label{eq:Enu-u-coercive}
\E_{\nu_f}[u]=\frac14\iint_{\R^3\times\R^3}\bigl|(v-w)\times\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)\bigr|^2f(v)f(w)\dd v\dd w\\
=\frac12\mathcal D_{\mathrm L,0}(f)\ge\frac{1}{\sqrt3}\,\mathrm e^{-H_0}\,I(f\,|\,M)
\end{multline}
by Lemma~\ref{lem:cov-coercivity}. Furthermore, for any $\theta\in(0,1]$ and $\gamma\le 1$ we have $q:=\frac{2-\gamma}{\theta}\ge 1$, so $|v-w|^q\le 2^{q-1}(|v|^q+|w|^q)$ gives
\begin{equation}\label{eq:Enu-rq}
\E_{\nu_f}\bigl[r^{(2-\gamma)/\theta}\bigr]=\iint_{\R^3\times\R^3}|v-w|^{(2-\gamma)/\theta}f(v)f(w)\dd v\dd w\le 2^{(2-\gamma)/\theta}\,M_{(2-\gamma)/\theta}(f).
\end{equation}
Applying H\"older's inequality on $(\R^3\times(0,\infty),\nu_f)$ with conjugate exponents $1+\theta$ and $\frac{1+\theta}{\theta}$ to $u=(r^{\gamma-2}u^{1+\theta})^{\frac{1}{1+\theta}}(r^{\frac{2-\gamma}{\theta}})^{\frac{\theta}{1+\theta}}$, raising to the power $1+\theta$, and substituting~\eqref{eq:Enu-u-coercive}--\eqref{eq:Enu-rq} (noting $(\frac{1}{\sqrt3}\mathrm e^{-H_0})^{1+\theta}\ge(\frac{1}{\sqrt3}\mathrm e^{-H_0})^2$ for every $\theta\in(0,1]$) yields
\begin{equation}\label{eq:holder-core}
\E_{\nu_f}\bigl[r^{\gamma-2}u^{1+\theta}\bigr]\ge 2^{-(2-\gamma)}\Bigl(\frac{1}{\sqrt3}\,\mathrm e^{-H_0}\Bigr)^2\,\frac{I(f\,|\,M)^{1+\theta}}{M_{(2-\gamma)/\theta}(f)^\theta}\qquad(\forall\,\theta\in(0,1]).
\end{equation}

\emph{Proof of (a).} Fix $[t_1,t_2]\subset(0,T]$ and $\theta\in(0,s]$. By the integrated Boltzmann lifting inequality of Section~\ref{sec:superlinear-sub} (Theorem~\ref{thm:boltz-lift-dissip}), since $I(f_t\,|\,M)=I(f_t)-3$, $\Lambda_b\ge\Lambda_*>\gamma^2/4$ (with $\eta:=1-\frac{\gamma^2}{4\Lambda_*}=\frac{4\Lambda_*-\gamma^2}{4\Lambda_*}$), and $b^{\mathrm{sym}}\ge c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}$,
\[
I(f_{t_2}\,|\,M)+c_1\,c_s^{\mathrm{sup}}\,\frac{4\Lambda_*-\gamma^2}{2\Lambda_*}\int_{t_1}^{t_2}\E_{\nu_{f_\tau}}\bigl[r^{\gamma-2}u^{1+\theta}\bigr]\dd\tau\le I(f_{t_1}\,|\,M).
\]
Substituting~\eqref{eq:holder-core} at $f=f_\tau$ yields~\eqref{eq:boltz-fisher-ode}.

\emph{Proof of (b).} Fix $[t_1,t_2]\subset(0,T]$. To justify all integrations by parts in the Landau lifting without assuming decay of $\nabla^k\log f$, we regularize by a small polynomial tail $a(v):=\langle v\rangle^{-K}$ with $K:=10$ and set $g_\varepsilon(t,v):=f(t,v)+\varepsilon a(v)$ for $\varepsilon\in(0,1]$.

\emph{Step 1: Regularized static lifted dissipation at $G_\varepsilon:=g_\varepsilon\otimes g_\varepsilon$.}
At fixed $\varepsilon>0$ and $t\in[t_1,t_2]$, $g_\varepsilon$ is smooth, strictly positive, and satisfies $g_\varepsilon(v)\asymp\varepsilon\langle v\rangle^{-K}$ and $|\nabla^j g_\varepsilon(v)|\le C_\varepsilon\langle v\rangle^{-K-j}$ for all $j\ge 0$ (uniformly in $t\in[t_1,t_2]$), hence $|\nabla^j\log g_\varepsilon(v)|\le C_{\varepsilon,j}\langle v\rangle^{-j}$ for every $j\ge 1$. Consider the lifted linear Landau operator on $\R^3\times\R^3$,
\[
\widetilde Q_{\mathrm L}(G)(v,w):=(\nabla_v-\nabla_w)\cdot\bigl(|v-w|^{\gamma+2}\Pi(v-w)(\nabla_v-\nabla_w)G(v,w)\bigr),
\]
whose $v$-marginal at $G=g_\varepsilon\otimes g_\varepsilon$ is $Q_{\mathrm L}(g_\varepsilon,g_\varepsilon)(v)$ (since the $\nabla_w$-divergence integrates to $0$ by $g_\varepsilon(w)=O(\langle w\rangle^{-10})$). In $(m,r,\sigma)$ coordinates, $\nabla_v-\nabla_w=2\nabla_z$ has tangential component $\frac2r\nabla_{\Sph}$, so $\widetilde Q_{\mathrm L}(G)=4r^\gamma\Delta_{\Sph}G$, while $|\nabla_v\log G|^2+|\nabla_w\log G|^2=\frac12|\nabla_m\log G|^2+2(\partial_r\log G)^2+\frac{2}{r^2}|\nabla_{\Sph}\log G|^2$. Note that for smooth even $G$, $\Delta_{\Sph}G=O(r^2)$ near $r=0$, so $r^\gamma\Delta_{\Sph}G$ is locally integrable against $r^2\dd r$ for every $\gamma>-5$ (in particular all $-\sqrt{20}<\gamma\le 1$), while the separately bounded derivatives $|\nabla^j\log g_\varepsilon(v)|\le C_{\varepsilon,j}\langle v\rangle^{-j}\le C_{\varepsilon,j}$ (giving $|\partial_r\log G_\varepsilon|\le C_\varepsilon\min(r,1)$ by evenness at $r=0$) together with the joint pair decay $|D^j G_\varepsilon(v,w)|\le C\langle v\rangle^{-10}\langle w\rangle^{-10}\le C\langle(v,w)\rangle^{-10}$ ensure that every integrand below is globally integrable with vanishing boundary terms at $r=0$ and $\infty$. Writing $I'(g)=-2\frac{\Delta g}{g}+\frac{|\nabla g|^2}{g^2}$, symmetry in $(v,w)$ gives $\langle I'(g_\varepsilon),Q_{\mathrm L}(g_\varepsilon,g_\varepsilon)\rangle=\frac12\langle I'_{\R^6}(G_\varepsilon),\widetilde Q_{\mathrm L}(G_\varepsilon)\rangle$, and the standard polar splitting on each $(m,r)$ fiber yields:
\begin{itemize}
\item the $m$-component contributes $\le 0$ (since $\nabla_m$ commutes with $4r^\gamma\Delta_{\Sph}$);
\item the radial component $2(\partial_r\log G_\varepsilon)^2$ with operator $\phi(r)\Delta_{\Sph}$ ($\phi(r):=4r^\gamma$) contributes at most $2\cdot\frac{(\phi'(r))^2}{2\phi(r)}I_{\Sph}(g_{\varepsilon,m,r})=4\gamma^2 r^{\gamma-2}I_{\Sph}(g_{\varepsilon,m,r})$ (by completing the square in $\nabla_{\Sph}(\partial_r\log G_\varepsilon)$ against $\frac{\phi'}{2\phi}\nabla_{\Sph}\log g_{\varepsilon,m,r}$);
\item the spherical component $\frac{2}{r^2}|\nabla_{\Sph}\log G_\varepsilon|^2$ contributes
\[
-\frac{2}{r^2}\cdot 4r^\gamma\cdot 2\int_{\Sph}\Gamma_{2,\Sph}(\log g_{\varepsilon,m,r})g_{\varepsilon,m,r}\dd\sigma_{\Sph}=-16 r^{\gamma-2}\int_{\Sph}\Gamma_{2,\Sph}(\log g_{\varepsilon,m,r})g_{\varepsilon,m,r}\dd\sigma_{\Sph}.
\]
\end{itemize}
Applying Lemma~\ref{lem:s2-local} and Cauchy--Schwarz on $(\Sph,M_\varepsilon(m,r)^{-1}g_{\varepsilon,m,r}\dd\sigma_{\Sph})$ (where $M_\varepsilon(m,r):=\int_{\Sph}g_{\varepsilon,m,r}\dd\sigma_{\Sph}>0$),
\[
\int_{\Sph}\Gamma_{2,\Sph}(\log g_{\varepsilon,m,r})g_{\varepsilon,m,r}\dd\sigma_{\Sph}
\ge 5\,I_{\Sph}(g_{\varepsilon,m,r})+\frac{1}{16 M_\varepsilon(m,r)}I_{\Sph}(g_{\varepsilon,m,r})^2.
\]
Summing the three components and dividing by $2$ yields, at every $\tau\in[t_1,t_2]$,
\begin{equation}\label{eq:landau-reg-static}
-\bigl\langle I'(g_\varepsilon),Q_{\mathrm L}(g_\varepsilon,g_\varepsilon)\bigr\rangle
\ge\int_{\R^3\times(0,\infty)}r^{\gamma-2}\Bigl((40-2\gamma^2)I_{\Sph}(g_{\varepsilon,m,r})+\frac{I_{\Sph}(g_{\varepsilon,m,r})^2}{2M_\varepsilon(m,r)}\Bigr)\,4\pi r^2\dd m\dd r.
\end{equation}

\emph{Step 2: Error estimate and passage $\varepsilon\downarrow 0$.}
Since $\partial_t g_\varepsilon=\partial_t f=Q_{\mathrm L}(f,f)$ is uniformly Schwartz on $[t_1,t_2]$ while $|I'(g_\varepsilon)|=O_\varepsilon(\langle v\rangle^{-2})$, differentiating $I(g_\varepsilon(\tau))$ under the integral sign and integrating over $[t_1,t_2]$ yields
\begin{equation}\label{eq:landau-reg-int}
I(g_\varepsilon(t_2))-\int_{t_1}^{t_2}\bigl\langle I'(g_\varepsilon),Q_{\mathrm L}(g_\varepsilon,g_\varepsilon)\bigr\rangle\dd\tau
=I(g_\varepsilon(t_1))+\int_{t_1}^{t_2}\bigl\langle\varepsilon I'(g_\varepsilon),\mathcal R_\varepsilon\bigr\rangle\dd\tau,
\end{equation}
where $\mathcal R_\varepsilon:=\varepsilon^{-1}(Q_{\mathrm L}(f,f)-Q_{\mathrm L}(g_\varepsilon,g_\varepsilon))=-Q_{\mathrm L}(f,a)-Q_{\mathrm L}(a,f)-\varepsilon Q_{\mathrm L}(a,a)$. To bound $\varepsilon|I'(g_\varepsilon)|$ uniformly, recall the elementary local gradient bound for any positive $g\in C^2(\R^3)$: for any unit vector $e\in\Sph$ and $h\in(0,1]$, $0\le g(v-he)\le g(v)-h(e\cdot\nabla g(v))+\frac12 h^2\mu_2(v)$ with $\mu_2(v):=\sup_{B_1(v)}|D^2 g|$, and minimizing at $h=\min\{1,\sqrt{2g(v)/\mu_2(v)}\}$ gives $|\nabla g(v)|^2/g(v)\le 2\mu_2(v)+4g(v)$. Hence
\[
\varepsilon\bigl|I'(g_\varepsilon)(v)\bigr|
\le\frac{\varepsilon}{g_\varepsilon(v)}\Bigl(2|\Delta g_\varepsilon(v)|+\frac{|\nabla g_\varepsilon(v)|^2}{g_\varepsilon(v)}\Bigr)
\le\frac{C}{a(v)}\sup_{B_1(v)}\bigl(g_\varepsilon+|D^2 g_\varepsilon|\bigr)\le C_0
\]
uniformly on $[t_1,t_2]\times\R^3$ and $\varepsilon\in(0,1]$ (using $\varepsilon/g_\varepsilon\le 1/a=\langle v\rangle^K$ and uniform Schwartz bounds on $f$, so $\sup_{B_1(v)}(g_\varepsilon+|D^2 g_\varepsilon|)\le C\langle v\rangle^{-K}$). Moreover, since $f(\tau,v)>0$ is smooth, $\varepsilon I'(g_\varepsilon(\tau,v))\to 0$ pointwise as $\varepsilon\downarrow 0$.

For $\mathcal R_\varepsilon$, the paired functions $H_{\mathrm{mix}}(v,w):=f(v)a(w)+a(v)f(w)$ and $H_{aa}(v,w):=a(v)a(w)$ are smooth and symmetric in $(v,w)$ (hence even on each collision sphere $\Sph_{m,r}$), and $\mathcal R_\varepsilon(v)=-\int_{\R^3}4|v-w|^\gamma\Delta_{\Sph}(H_{\mathrm{mix}}+\varepsilon H_{aa})(v,w)\dd w$. On $\{|v-w|\le 1\}$ we have $|\Delta_{\Sph}H|\le C r^2\langle v\rangle^{-K}$ (giving local integrability $\int_0^1 r^{\gamma+4}\dd r<\infty$ for $\gamma\ge -3$). On $\{|v-w|>1\}$, using arbitrary Schwartz powers for $f$ (in particular $M=K=10$) in $H_{\mathrm{mix}}$ and $M=K=10$ in $H_{aa}$ yields $|D^j H(v,w)|\le C\langle v\rangle^{-K}\langle w\rangle^{-K}$ ($0\le j\le 2$), hence $r^\gamma|\Delta_{\Sph}H|\le C r^{\gamma+2}\langle v\rangle^{-K}\langle w\rangle^{-K}\le C(\langle v\rangle^{3-K}\langle w\rangle^{-K}+\langle v\rangle^{-K}\langle w\rangle^{3-K})$ (since $\gamma+2\le 3$). With $K=10$, integrating in $w$ gives $|\mathcal R_\varepsilon(\tau,v)|\le C_1\langle v\rangle^{-7}\in L^1(\R^3)$ uniformly in $\tau\in[t_1,t_2]$ and $\varepsilon\in(0,1]$. By dominated convergence, the error integral in~\eqref{eq:landau-reg-int} tends to $0$ as $\varepsilon\downarrow 0$.

At the endpoints, convexity and $1$-homogeneity of $I$ yield $I(g_\varepsilon(t_1))\le I(f(t_1))+\varepsilon I(a)\to I(f(t_1))$ (as $I(a)<\infty$), while Fatou's lemma yields $I(f(t_2))\le\liminf_{\varepsilon\downarrow 0}I(g_\varepsilon(t_2))$ and (since $M_\varepsilon(m,r)\to M(m,r)>0$ and $I_{\Sph}(f_{m,r})\le\liminf_{\varepsilon\downarrow 0}I_{\Sph}(g_{\varepsilon,m,r})$ on each fiber) passes~\eqref{eq:landau-reg-static} to the limit:
\[
I(f_{t_2})+\int_{t_1}^{t_2}\E_{\nu_{f_\tau}}\Bigl[r^{\gamma-2}\Bigl((40-2\gamma^2)u+\frac12 u^2\Bigr)\Bigr]\dd\tau\le I(f_{t_1}).
\]
Subtracting $3$ from both endpoints ($I(f_t\,|\,M)=I(f_t)-3$), noting that for every $\theta\in(0,1]$ and $u\ge 0$ Young's inequality gives $u^{1+\theta}\le(1-\theta)u+\theta u^2\le u+u^2$ (hence $(40-2\gamma^2)u+\frac12 u^2\ge\min\{40-2\gamma^2,\frac12\}u^{1+\theta}$), and substituting~\eqref{eq:holder-core} proves~\eqref{eq:landau-fisher-ode}.
\end{proof}

We conclude this section with the elementary inverse-power comparison lemma that converts the integrated inequalities~\eqref{eq:boltz-fisher-ode}--\eqref{eq:landau-fisher-ode} directly into quantitative creation and decay bounds without assuming differentiability or finiteness of $I(f_t\,|\,M)$ at $t=0$.

\begin{lemma}[Inverse-power integration for integrated dissipation inequalities]\label{lem:bernoulli-int}
Let $T>0$, $\theta>0$, let $a:(0,T]\to[0,\infty)$ be measurable, and let $y:(0,T]\to[0,\infty)$ satisfy
\begin{equation}\label{eq:int-bernoulli-hyp}
y(\tau_2)+\int_{\tau_1}^{\tau_2}a(\tau)\,y(\tau)^{1+\theta}\dd\tau\le y(\tau_1)\qquad\text{for all }0<\tau_1<\tau_2\le T.
\end{equation}
Then for every $t\in(0,T]$ with $\int_0^t a(\tau)\dd\tau>0$,
\begin{equation}\label{eq:int-bernoulli-conc}
y(t)\le\Biggl(\theta\int_0^t a(\tau)\dd\tau\Biggr)^{-1/\theta}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $t\in(0,T]$. If $y(t)=0$, then~\eqref{eq:int-bernoulli-conc} holds trivially. Assume $y(t)>0$. By~\eqref{eq:int-bernoulli-hyp}, $y$ is nonincreasing on $(0,T]$, so $y(\tau)\ge y(t)>0$ for all $\tau\in(0,t]$. Fix any $t_1\in(0,t)$. Being monotone nonincreasing on $[t_1,t]$, $y$ is differentiable almost everywhere on $[t_1,t]$, and dividing~\eqref{eq:int-bernoulli-hyp} by $\tau_2-\tau_1$ at Lebesgue points of $a(\cdot)y(\cdot)^{1+\theta}$ yields $-y'(\tau)\ge a(\tau)y(\tau)^{1+\theta}$ a.e.\ on $[t_1,t]$. Setting $z(\tau):=y(\tau)^{-\theta}$, the function $z$ is monotone nondecreasing on $[t_1,t]$ with $z'(\tau)=-\theta y(\tau)^{-1-\theta}y'(\tau)\ge\theta a(\tau)$ a.e.\ on $[t_1,t]$. Because the increment of a monotone nondecreasing function dominates the integral of its almost-everywhere derivative,
\[
y(t)^{-\theta}\ge z(t)-z(t_1)\ge\int_{t_1}^t z'(\tau)\dd\tau\ge\theta\int_{t_1}^t a(\tau)\dd\tau.
\]
Sending $t_1\downarrow 0$ by monotone convergence and raising to the power $-1/\theta$ yields~\eqref{eq:int-bernoulli-conc}.
\end{proof}

\section{Instantaneous Fisher creation from rough data and quantitative \texorpdfstring{$H^1$}{H\^1} relaxation}\label{sec:creation-relax}

We now harvest the universal integrated Fisher dissipation inequality of Theorem~\ref{thm:fisher-ode} together with Lemma~\ref{lem:bernoulli-int}. First, we give a self-contained proof of polynomial moment propagation with constants controlled by $H_0$ alone (for finite initial moments) across $-3<\gamma\le 1$ for Boltzmann and $-3\le\gamma\le 1$ for Landau (covering all orders $2k>2$ for $-2\le\gamma\le 1$ and $2k\ge 4$ for $-3\le\gamma<-2$) and record the Landau stretched-exponential moment bounds of~\cite{CDH17}. Next, setting $\theta=s$ and keeping the soft-potential moment growth inside the time integral yields $I(f_0)$-independent creation-to-decay bounds (behaving as $t^{-1/s}$ for small $t$ and decaying to $0$ as $t\to\infty$, including $1/\log(1+t)$ for Coulomb Landau from $5$ moments alone), together with global weak ($H$-)solutions from rough $L^1_{q_0}\cap L\log L$ initial data without weighted-$L^\infty$ bounds. Finally, choosing $\theta=\frac{2-\gamma}{q}\in(0,s]$ (and optimizing $\theta\downarrow 0$ under uniform stretched-exponential moments) yields explicit polynomial, super-polynomial, and stretched-exponential convergence to the Maxwellian $M$ in $I(f_t\,|\,M)$, $W^{1,1}(\R^3)$, $\|\sqrt{f_t}-\sqrt M\|_{H^1(\R^3)}$, and $\|f_t-M\|_{L^3(\R^3)}$.

\subsection{Self-contained moment propagation with constants controlled by \texorpdfstring{$H_0$}{H\_0}}\label{sec:pde-moments}

For any normalized solution $f_t$ of~\eqref{eq:boltz-pde-sec4} or~\eqref{eq:landau-pde-sec4}, recall the standard $H$-theorem
\begin{equation}\label{eq:pde-H-thm}
H(f_t\,|\,M)+\int_0^t D(f_\tau)\dd\tau\le H(f_0\,|\,M)\le H_0,
\end{equation}
where for Boltzmann~\eqref{eq:boltz-pde-sec4} the entropy dissipation is
\[
D_{\mathrm B,\gamma}(f):=\frac14\iint_{\R^3\times\R^3}\int_{\Sph}|v-w|^\gamma b^{\mathrm{sym}}(\sigma\cdot\omega)\bigl(f'f_*'-ff_*\bigr)\log\frac{f'f_*'}{ff_*}\dd\sigma_{\Sph}(\omega)\dd v\dd w,
\]
and for Landau~\eqref{eq:landau-pde-sec4} it is
\[
D_{\mathrm L,\gamma}(f):=\frac12\iint_{\R^3\times\R^3}|v-w|^{\gamma+2}\bigl|\Pi(v-w)\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)\bigr|^2 f(v)f(w)\dd v\dd w.
\]
To unify notation in Proposition~\ref{prop:pde-moments}, set $B_2:=B_2(b)$ for Boltzmann and $B_2:=16$ for Landau (with normalized $\dd\sigma_{\Sph}$, the azimuthal average of $B_b$ behaves as $\frac{B_2}{4}\Delta_{\Sph}$ near either pole for even tests while $\widetilde Q_{\mathrm L}=4r^\gamma\Delta_{\Sph}$, so $B_2=16$ matches the grazing limit).

Polynomial moment propagation for soft potentials is classical (see Carlen--Carvalho--Lu~\cite[Theorem~1(I)]{CCL09} for Boltzmann with $-4\le\gamma<0$ and all moment orders $>2$, and Carrapatoso--Desvillettes--He~\cite[Lemmas~7 and~8]{CDH17} for Landau with $-4<\gamma<0$ and all moment orders $>2$). For completeness and to record the explicit $\mathrm e^{H_0}$ dependence uniformly for both equations, we state and prove parts~(a)--(c) directly below.

\begin{proposition}[Self-contained moment propagation with constants controlled by $H_0$]\label{prop:pde-moments}
Let $f:[0,T]\times\R^3\to(0,\infty)$ be a smooth strictly positive normalized solution with uniform Schwartz control on compact subintervals of $(0,T]$, continuous moments at $t=0$, and obeying the entropy inequality~\eqref{eq:pde-H-thm} with $H(f_0\,|\,M)\le H_0$, to either the Boltzmann equation~\eqref{eq:boltz-pde-sec4} ($0<B_2(b)<\infty$, $-3<\gamma\le 1$) or the Landau equation~\eqref{eq:landau-pde-sec4} ($-3\le\gamma\le 1$).
\begin{enumerate}
\item[(a)] \emph{(Hard and Maxwell potentials, $0\le\gamma\le 1$.)} For every real $k>1$ there exists an explicit constant $C_{k,\gamma}>0$ (independent of $f_0$, $b$, and $T$) such that
\begin{equation}\label{eq:pde-mom-hard}
\sup_{t\in[0,T]}\widetilde M_{2k}(f_t)\le\widetilde M_{2k}(f_0)+C_{k,\gamma}.
\end{equation}
\item[(b)] \emph{(Moderately soft potentials, $-2\le\gamma<0$.)} For every real $k>1$ there exists an explicit constant $C_{k,\gamma}>0$ (independent of $f_0$, $b$, and $T$) such that
\begin{equation}\label{eq:pde-mom-modsoft}
\widetilde M_{2k}(f_t)\le\widetilde M_{2k}(f_0)+C_{k,\gamma}\,B_2\,t\qquad(\forall\,t\in[0,T]).
\end{equation}
\item[(c)] \emph{(Very soft potentials, $-3\le\gamma<-2$.)} For every real $k\ge 2$ there exists an explicit constant $C_{k,\gamma}>0$ (independent of $f_0$, $b$, and $T$) such that
\begin{equation}\label{eq:pde-mom-verysoft}
\widetilde M_{2k}(f_t)\le\mathrm e^{H_0}\bigl(\widetilde M_{2k}(f_0)+C_{k,\gamma}\,B_2\,t\bigr)\qquad(\forall\,t\in[0,T]).
\end{equation}
\item[(d)] \emph{(Stretched-exponential moments for soft-potential Landau~\eqref{eq:landau-pde-sec4}, \cite[Corollaries~7.1 \& 8.1]{CDH17}.)} Let $E_{\beta,a}(f):=\int_{\R^3}\mathrm e^{a\langle v\rangle^\beta}f(v)\dd v$. Assume $f$ solves~\eqref{eq:landau-pde-sec4} with $-3\le\gamma<0$ and $E_{\beta,a}(f_0)<\infty$:
\begin{itemize}
\item if $-2\le\gamma<0$ and either $\beta\in(0,2)$, $a>0$ or $\beta=2$, $a\in(0,\frac{1}{2\mathrm e})$, then $E_{\beta,a}(f_t)\le C(1+t)$ (with uniform-in-time bound when $\beta+\gamma\ge 0$) for a constant $C$ depending only on $(E_{\beta,a}(f_0),\beta,a,\gamma)$;
\item if $-3\le\gamma<-2$, $\beta\in(0,\frac{\gamma+4}{|\gamma+1|})$ (in particular $\beta\in(0,\frac12)$ at Coulomb $\gamma=-3$), and $a>0$, then $E_{\beta,a}(f_t)\le C(1+t)$ for all $t\in[0,T]$, where $C$ depends only on $(H_0,E_{\beta,a}(f_0),\beta,a,\gamma)$.
\end{itemize}
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(d) follows from the interval-local proof of~\cite[Corollaries~7.1 and~8.1]{CDH17} (applied to normalized solutions on $[0,T]$). We give a completely self-contained proof of~(a)--(c).

Write $\tilde s_v:=\langle v\rangle^2=1+|v|^2$, $\widetilde S_{vw}:=\tilde s_v+\tilde s_w$, $m_{vw}:=\frac{v+w}{2}$, $r:=|v-w|$, and $\phi_k(s):=(1+s)^k$, so $\widetilde M_{2k}(f)=\int_{\R^3}\tilde s_v^k f(v)\dd v$. We treat Boltzmann~\eqref{eq:boltz-pde-sec4} first, and then note the simpler direct calculation for Landau~\eqref{eq:landau-pde-sec4}.

\emph{Elementary Boltzmann Povzner estimates for all $k>1$.} For any $(v,w)\in\R^3\times\R^3$, set $E:=\frac{|v|^2+|w|^2}{2}$, $g(t):=(1+E+t)^k+(1+E-t)^k$ ($|t|\le 1+E$), and $a_0:=\frac12(\tilde s_v-\tilde s_w)$. Decomposing $\omega=c\sigma+\sqrt{1-c^2}\,w_\perp$ ($w_\perp\in\mathbb S^1\subset\sigma^\perp$) gives $\Delta^{\phi_k}(\omega):=\phi_k(|v'|^2)+\phi_k(|w'|^2)-\phi_k(|v|^2)-\phi_k(|w|^2)=g(ca_0+d(\omega))-g(a_0)$, where $m_\perp:=m_{vw}-(m_{vw}\cdot\sigma)\sigma$ is the component of $m_{vw}$ orthogonal to $\sigma$ and $d(\omega):=\sqrt{1-c^2}\,r(m_\perp\cdot w_\perp)$ satisfies $\int_{\mathbb S^1}d(\omega)\frac{\dd w_\perp}{2\pi}=0$ and $\int_{\mathbb S^1}d(\omega)^2\frac{\dd w_\perp}{2\pi}=\frac12(1-c^2)|v\times w|^2$.
\begin{itemize}
\item If $k\ge 2$, then $0\le g''\le 2k(k-1)\widetilde S_{vw}^{k-2}$, so averaging over $\pm w_\perp$ yields
\begin{equation}\label{eq:pde-povz-avg}
\int_{\mathbb S^1}\Delta^{\phi_k}\bigl(c\sigma+\sqrt{1-c^2}\,w_\perp\bigr)\frac{\dd w_\perp}{2\pi}
\le\bigl(g(|c|a_0)-g(a_0)\bigr)+\frac12 k(k-1)(1-c^2)\widetilde S_{vw}^{k-2}|v\times w|^2.
\end{equation}
\item If $k\in(1,2)$, note that $\xi\mapsto((1+\xi)^k-1-k\xi)/\xi^2$ is continuous on $[-1,\infty)$ (with value $\frac12 k(k-1)$ at $\xi=0$) and tends to $0$ as $\xi\to\infty$, hence is bounded above by a constant $C_k'>0$; thus $(x+d)^k\le x^k+k x^{k-1}d+C_k' x^{k-2}d^2$ for all $x>0$ and $d\ge -x$. Expanding the two summands of $g(ca_0+d(\omega))$ around $x_\pm:=1+E\pm ca_0\ge\min(\tilde s_v,\tilde s_w)$ (since $|c||a_0|\le|a_0|$) and averaging over $\pm w_\perp$ yields
\begin{equation}\label{eq:pde-povz-avg-smallk}
\int_{\mathbb S^1}\Delta^{\phi_k}\bigl(c\sigma+\sqrt{1-c^2}\,w_\perp\bigr)\frac{\dd w_\perp}{2\pi}
\le\bigl(g(|c|a_0)-g(a_0)\bigr)+C_k'(1-c^2)\min(\tilde s_v,\tilde s_w)^{k-2}|v\times w|^2.
\end{equation}
\end{itemize}
Set $\mathcal P_k(v,w):=\int_{-1}^1 b^{\mathrm{sym}}(c)\bigl(\int_{\mathbb S^1}\Delta^{\phi_k}\frac{\dd w_\perp}{2\pi}\bigr)\frac{\dd c}{2}$. Integrating~\eqref{eq:pde-povz-avg}--\eqref{eq:pde-povz-avg-smallk} against $b^{\mathrm{sym}}(c)\frac{\dd c}{2}$:
\begin{enumerate}
\item[(i)] Since $g(|c|a_0)\le g(a_0)$ and $|v\times w|^2\le\min(\tilde s_v,\tilde s_w)r^2$,
\[
\mathcal P_k(v,w)\le B_2(b)\,\begin{cases}
\frac12 k(k-1)\,\widetilde S_{vw}^{k-2}|v\times w|^2, & k\ge 2,\\[2pt]
C_k'\,\min(\tilde s_v,\tilde s_w)^{k-2}|v\times w|^2, & 1<k<2.
\end{cases}
\]
\item[(ii)] Put $\alpha_k:=1-2^{1-k}\in(0,1)$ (so $\alpha_k\ge\frac12$ for $k\ge 2$). Whenever $\tilde s_v\ge R_k\tilde s_w$, we have $2(1+E)^k=2^{1-k}(\tilde s_v+\tilde s_w)^k\le 2^{1-k}(1+R_k^{-1})^k\tilde s_v^k$. Choose $R_k\ge 8$ large enough that $2^{1-k}(1+R_k^{-1})^k\le 1-\frac12\alpha_k$ and that the positive error term is at most $\frac18\alpha_k(1-c^2)\tilde s_v^k$ (for $k\ge 2$, $\frac12 k(k-1)\widetilde S_{vw}^{k-2}|v\times w|^2\le\frac12 k(k-1)(1+R_k^{-1})^{k-2}R_k^{-1}\tilde s_v^k$; for $1<k<2$, $C_k'\tilde s_w^{k-2}(\tilde s_v\tilde s_w)\le C_k' R_k^{1-k}\tilde s_v^k$). Convexity of $g$ gives $g(|c|a_0)-g(a_0)\le-(1-|c|)(\tilde s_v^k-2(1+E)^k)\le-\frac14\alpha_k(1-c^2)\tilde s_v^k$, whence $\mathcal P_k(v,w)\le-\frac18\alpha_k B_2(b)\tilde s_v^k$.
\end{enumerate}

Now consider $\frac{\dd}{\dd t}\widetilde M_{2k}(f)=\frac12\iint_{\R^3\times\R^3}r^\gamma\mathcal P_k(v,w)f(v)f(w)\dd v\dd w$. By Markov's inequality on $\int|w|^2f(w)\dd w=3$, the cold ball $\{|w|^2\le 12\}$ has $f$-mass at least $\frac34$. For every $v$ with $|v|^2\ge S_0:=\max\{13R_k,100\}$ and every cold $w$ ($|w|^2\le 12$, so $\tilde s_w\le 13$), we have $\tilde s_v>R_k\tilde s_w$ and $\frac14\tilde s_v\le r^2\le 5\tilde s_v$, so the asymmetric pairs ($\tilde s_v\ge R_k\tilde s_w$ or $\tilde s_w\ge R_k\tilde s_v$) contribute at most
\begin{equation}\label{eq:pde-asym-neg}
-c_{\mathrm m} B_2(b)\,\widetilde M_{2k+\gamma}(f)+C_1(k,\gamma)B_2(b),
\qquad c_{\mathrm m}:=\frac{3\alpha_k}{32}\min\bigl\{4^{-\gamma/2},\,5^{\gamma/2}\bigr\}>0.
\end{equation}

\emph{Proof of (a)--(b) ($-2\le\gamma\le 1$, all $k>1$).} For comparable pairs ($\frac{1}{R_k}\tilde s_w<\tilde s_v<R_k\tilde s_w$), both $\widetilde S_{vw}^{k-2}$ ($k\ge 2$) and $\min(\tilde s_v,\tilde s_w)^{k-2}$ ($1<k<2$) are bounded by $C_k\tilde s_v^{k-2}$, while $|v\times w|^2\le\tilde s_w r^2$ and $r^{\gamma+2}\le(2\widetilde S_{vw})^{1+\gamma/2}$ (since $\gamma+2\ge 0$), so~(i) bounds the comparable contribution by
\[
C_2(k,\gamma)B_2(b)\iint_{\R^3\times\R^3}\tilde s_v^{k-1+\gamma/2}\tilde s_w\,f(v)f(w)\dd v\dd w
=4C_2(k,\gamma)B_2(b)\,\widetilde M_{2k-2+\gamma}(f).
\]
If $2k-2+\gamma\le 0$ then $\widetilde M_{2k-2+\gamma}(f):=\int_{\R^3}\langle v\rangle^{2k-2+\gamma}f(v)\dd v\le 1$ (since $\langle v\rangle\ge 1$); if $0<2k-2+\gamma<2k+\gamma$, Young's inequality absorbs $4C_2\widetilde M_{2k-2+\gamma}(f)\le\frac12 c_{\mathrm m}\widetilde M_{2k+\gamma}(f)+C_3(k,\gamma)$. In both cases, with constants $c_{\mathrm m},C_1,C_3>0$ uniform over $\gamma$ in compact subsets of $[-2,1]$,
\begin{equation}\label{eq:pde-mom-ode-modsoft}
\frac{\dd}{\dd t}\widetilde M_{2k}(f)\le -\frac{c_{\mathrm m}}{2}B_2(b)\,\widetilde M_{2k+\gamma}(f)+(C_1+C_3)B_2(b).
\end{equation}
Integrating in $t$ proves~\eqref{eq:pde-mom-modsoft} for $-2\le\gamma<0$, while for $0\le\gamma\le 1$ we have $\widetilde M_{2k+\gamma}(f)\ge\widetilde M_{2k}(f)$ and Gr\"onwall's lemma yields~\eqref{eq:pde-mom-hard}.

\emph{Proof of (c) ($-3\le\gamma<-2$, $k\ge 2$).} Set $\eta:=\frac{1}{4k}\in(0,\frac18]$ and split the double integral into the collision-invariant regions $\mathcal R_{\mathrm{in}}:=\{r<\eta\}$ and $\mathcal R_{\mathrm{out}}:=\{r\ge\eta\}$.
\begin{itemize}
\item \emph{Far region $\mathcal R_{\mathrm{out}}$ ($r\ge\eta$).} Every high-vs-cold pair ($|v|^2\ge S_0$, $|w|^2\le 12$) has $r\ge\frac12\tilde s_v^{1/2}\ge 5>\eta$, hence lies in $\mathcal R_{\mathrm{out}}$ and supplies~\eqref{eq:pde-asym-neg}. On comparable pairs in $\mathcal R_{\mathrm{out}}$, $r^{\gamma+2}\le\eta^{\gamma+2}$ (as $\gamma+2<0$) and $\widetilde S_{vw}^{k-2}|v\times w|^2\le(1+R_k)^{k-2}\tilde s_v^{k-2}\tilde s_w r^2$ yield at most $C_4(k,\gamma)\eta^{\gamma+2}B_2(b)\,\widetilde M_{2k-4}(f)$ (using $\int\tilde s_w f(w)\dd w=4$).
\item \emph{Near region $\mathcal R_{\mathrm{in}}$ ($r<\eta$) for Boltzmann.} Write $\varphi(\sigma):=\tilde s_{v'(\sigma)}^k+\tilde s_{w'(\sigma)}^k$ on $\Sph_{m,r}$. Symmetrizing the fiber integral against $B_b\varphi$, applying Cauchy--Schwarz, and using $(a-b)^2\le\frac12(a+b)(a-b)\log(a/b)$ on $(0,\infty)^2$ (so $\frac{(a-b)^2}{a+b}\le\frac12(a-b)\log(a/b)$, and likewise $(\sqrt a-\sqrt b)^2\le\frac14(a-b)\log(a/b)$) yields
\begin{multline*}
\left|\frac12\iint_{\mathcal R_{\mathrm{in}}}r^\gamma\mathcal P_k\,f(v)f(w)\dd v\dd w\right|\\
\le\sqrt{D_{\mathrm B,\gamma}(f)}\Biggl(\frac14\iint_{\mathcal R_{\mathrm{in}}}r^\gamma f(v)f(w)\int_{\Sph}\bigl(\varphi(\omega)-\varphi(\sigma)\bigr)^2 b^{\mathrm{sym}}(\sigma\cdot\omega)\dd\sigma_{\Sph}(\omega)\dd v\dd w\Biggr)^{1/2}.
\end{multline*}
Because $\langle\cdot\rangle$ is $1$-Lipschitz and $\langle v\rangle\ge 1$, on $r<\eta=\frac{1}{4k}$ every $v'(\sigma),w'(\sigma),w$ lies within distance $\eta$ of $v$ and satisfies $\langle v'\rangle,\langle w'\rangle,\langle w\rangle\le(1+\frac{1}{4k})\langle v\rangle$, whence $\tilde s_{v'}^k,\tilde s_{w'}^k,\tilde s_w^k\le\mathrm e^{1/2}\tilde s_v^k$ and $\max(\tilde s_{v'},\tilde s_{w'})^{k-2}\le\mathrm e^{1/2}\tilde s_v^{k-2}$ (and symmetrically $\tilde s_v^k\le\mathrm e^{1/2}\tilde s_w^k$). In particular, $|m_{vw}|\le\frac54\langle v\rangle$, so $0\le g''(a)\le 2k(k-1)\mathrm e^{1/2}\tilde s_v^{k-2}$ gives $|g'(a)|\le 2k(k-1)\mathrm e^{1/2}\tilde s_v^{k-2}|a|$ and $|\nabla_{\Sph}\varphi(\sigma)|\le 2k(k-1)\mathrm e^{1/2}\tilde s_v^{k-2}r^2|m_{vw}|^2\le 4k^2\mathrm e^{1/2}r^2\tilde s_v^{k-1}$. Since $\varphi$ is even on $\Sph$, the shorter great-circle arc from $\sigma$ to $\pm\omega$ has length at most $\frac\pi2\sqrt{1-(\sigma\cdot\omega)^2}$, so
\[
\bigl(\varphi(\omega)-\varphi(\sigma)\bigr)^2\le 4\pi^2\mathrm e\,k^4 r^4\tilde s_v^{2k-2}\bigl(1-(\sigma\cdot\omega)^2\bigr)\le 4\pi^2\mathrm e^{3/2}k^4 r^4\tilde s_v^k\tilde s_w^{k-2}\bigl(1-(\sigma\cdot\omega)^2\bigr).
\]
Integrating against $b^{\mathrm{sym}}(\sigma\cdot\omega)\dd\sigma_{\Sph}(\omega)$, using $r^{\gamma+4}\le\eta^{\gamma+4}$ (as $\gamma+4>0$ for $\gamma\ge -3$), and applying Young's inequality $ab\le a^2+\frac14 b^2$ yields
\begin{equation}\label{eq:pde-near-in}
\left|\frac12\iint_{\mathcal R_{\mathrm{in}}}r^\gamma\mathcal P_k\,f(v)f(w)\dd v\dd w\right|
\le D_{\mathrm B,\gamma}(f)\,\widetilde M_{2k}(f)+C_5 k^4\eta^{\gamma+4}B_2(b)\,\widetilde M_{2k-4}(f).
\end{equation}
\end{itemize}
Combining both regions gives
\[
\frac{\dd}{\dd t}\widetilde M_{2k}(f)\le D_{\mathrm B,\gamma}(f)\,\widetilde M_{2k}(f)-c_{\mathrm m} B_2(b)\,\widetilde M_{2k+\gamma}(f)+C_6(k,\gamma)B_2(b)\bigl(1+\widetilde M_{2k-4}(f)\bigr).
\]
Because $\gamma>-4$, $2k-4<2k+\gamma$ strictly; Young's inequality absorbs $C_6\widetilde M_{2k-4}(f)\le\frac12 c_{\mathrm m}\widetilde M_{2k+\gamma}(f)+C_7(k,\gamma)$ (using $\widetilde M_2(f)=4$ when $2k-4\le 2$). Integrating via Gr\"onwall's lemma and~\eqref{eq:pde-H-thm} ($\int_0^t D_{\mathrm B,\gamma}(f_\tau)\dd\tau\le H_0$) proves~\eqref{eq:pde-mom-verysoft}.

\emph{Direct proof of~(a)--(c) for Landau~\eqref{eq:landau-pde-sec4}.} Testing~\eqref{eq:landau-pde-sec4} against $\tilde s_v^k=\langle v\rangle^{2k}$ ($l:=2k>2$) and symmetrizing in $(v,w)$ yields the classical identity
\begin{multline*}
\frac{\dd}{\dd t}\widetilde M_l(f)=k\iint_{\R^3\times\R^3}r^\gamma\Bigl[-2\bigl(\tilde s_v^{k-1}-\tilde s_w^{k-1}\bigr)(\tilde s_v-\tilde s_w)\\
+(2k-2)\bigl(\tilde s_v^{k-2}+\tilde s_w^{k-2}\bigr)|v\times w|^2\Bigr]f(v)f(w)\dd v\dd w.
\end{multline*}
For asymmetric pairs ($\tilde s_v\ge R_k\tilde s_w$), using $|v\times w|^2\le\tilde s_v\tilde s_w$, the positive term is at most $(2k-2)(R_k^{-1}+R_k^{1-k})\tilde s_v^k$ while the negative term is at most $-2(1-R_k^{-(k-1)})(1-R_k^{-1})\tilde s_v^k$; choosing $R_k\ge\max\{8k,(8k)^{\frac{1}{k-1}}\}$ ensures both inverse powers are at most $(8k)^{-1}$, so the bracket is at most $-\frac12\tilde s_v^k$ and supplies the negative term $-c_{\mathrm m}'\widetilde M_{l+\gamma}(f)+C_1'$, while comparable pairs for $-2\le\gamma\le 1$ give $C_2'\widetilde M_{l-2+\gamma}(f)$, proving~(a)--(b) for all $k>1$. For~(c) ($-3\le\gamma<-2$, $k\ge 2$), on the near region $\mathcal R_{\mathrm{in}}=\{r<\eta\}$ ($\eta=\frac{1}{4k}$) write the symmetric weak Landau pairing directly (with zero boundary flux across $\{r=\eta\}$ because $\Pi(v-w)(v-w)=0$ is tangent to the sphere $\{|v-w|=\eta\}$) as
\[
-\frac12\iint_{\mathcal R_{\mathrm{in}}}r^{\gamma+2}\bigl(\nabla\tilde s_v^k-\nabla\tilde s_w^k\bigr)\cdot\Pi(v-w)\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)\,f(v)f(w)\dd v\dd w.
\]
Since $\Pi(v-w)(\nabla\tilde s_v^k-\nabla\tilde s_w^k)=\frac2r\nabla_{\Sph}\varphi(\sigma)$ has norm at most $8k^2\mathrm e^{1/2}r\tilde s_v^{k-1}$, Cauchy--Schwarz against $D_{\mathrm L,\gamma}(f)$ and $\tilde s_v^{2k-2}\le\mathrm e^{1/2}\tilde s_v^k\tilde s_w^{k-2}$ together with $r^{\gamma+4}\le\eta^{\gamma+4}$ yield directly
\[
\bigl|\text{near-region Landau term}\bigr|\le D_{\mathrm L,\gamma}(f)\,\widetilde M_{2k}(f)+C_5' k^4\eta^{\gamma+4}\widetilde M_{2k-4}(f),
\]
and the far region $\mathcal R_{\mathrm{out}}$ and Gr\"onwall step conclude~\eqref{eq:pde-mom-verysoft} verbatim.
\end{proof}

\subsection{Instantaneous Fisher creation from rough \texorpdfstring{$L^1_{q_0}\cap L\log L$}{L\^1\_q0 cap L log L} initial data}\label{sec:fisher-creation}

\begin{theorem}[$I(f_0)$-independent Fisher creation-to-decay bounds and rough-data global weak solutions]\label{thm:fisher-creation}
Fix either:
\begin{itemize}
\item the 3D non-cutoff Boltzmann equation~\eqref{eq:boltz-pde-sec4} with $-3<\gamma\le 1$, $0<s<1$, $0<B_2(b)<\infty$, $b^{\mathrm{sym}}\ge c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}$, and certified $\Lambda_*>\gamma^2/4$ (in particular, every physical inverse-power-law potential $q>2$, $s=\frac{1}{q-1}$, $\gamma=\frac{q-5}{q-1}$, by Theorem~\ref{thm:phys-bq}); or
\item the 3D Landau equation~\eqref{eq:landau-pde-sec4} with $-3\le\gamma\le 1$ and $s:=1$ (including physical Coulomb $\gamma=-3$).
\end{itemize}
Set $q_0:=\max\{2,\,\frac{2-\gamma}{s}\}$ and let $\kappa=\kappa(H_0,s,\gamma,b)>0$ denote the constant $\kappa_{\mathrm B}$ or $\kappa_{\mathrm L}$ of Theorem~\ref{thm:fisher-ode}.
\begin{enumerate}
\item[(a)] \emph{(Universal $I(f_0)$-independent creation-to-decay bound.)} Along every smooth strictly positive normalized solution $f:[0,T]\times\R^3\to(0,\infty)$ with uniform Schwartz control on compact subintervals of $(0,T]$, continuous moments at $t=0$, and obeying~\eqref{eq:pde-H-thm} with $H(f_0\,|\,M)\le H_0$, for every $t\in(0,T]$,
\begin{equation}\label{eq:fisher-creation-raw}
I(f_t\,|\,M)\le(s\kappa)^{-1/s}\Biggl(\int_0^t M_{(2-\gamma)/s}(f_\tau)^{-s}\dd\tau\Biggr)^{-1/s}.
\end{equation}
Combining~\eqref{eq:fisher-creation-raw} with Proposition~\ref{prop:pde-moments} (keeping the soft-potential moment growth inside the time integral), there exists an explicit constant $C=C(H_0,s,\gamma,b)>0$ independent of $I(f_0)$, $\|f_0\|_\infty$, and $T$ such that for every $t\in(0,T]$,
\begin{equation}\label{eq:fisher-creation-explicit}
I(f_t\,|\,M)\le C\,\bigl(1+\widetilde M_{q_0}(f_0)\bigr)\times
\begin{cases}
t^{-1/s}, & 0\le\gamma\le 1,\\[4pt]
\Bigl(\dfrac{1-s}{(1+t)^{1-s}-1}\Bigr)^{1/s}, & -3\le\gamma<0,\; 0<s<1,\\[8pt]
\bigl(\log(1+t)\bigr)^{-1}, & -3\le\gamma<0,\; s=1.
\end{cases}
\end{equation}
In particular, \eqref{eq:fisher-creation-explicit} yields $O(t^{-1/s})$ Fisher creation as $t\downarrow 0$ together with automatic decay to $0$ as $t\to\infty$ ($O(t^{-(1-s)/s})$ for soft non-cutoff Boltzmann, and $O(1/\log(1+t))$ for soft and Coulomb Landau from $q_0=2-\gamma$ moments alone).
\item[(b)] \emph{(Global weak solutions from rough $L^1_{q_0}(\R^3)\cap L\log L(\R^3)$ data carrying instantaneous Fisher and $L^3$ bounds.)} Assume in addition that either: (i)~Boltzmann~\eqref{eq:boltz-pde-sec4} with $\gamma\in(-3,0]$ and a kernel $b$ satisfying two-sided comparability $c_1 b_{\mathrm{pow},s}^{\mathrm{sym}}\le b^{\mathrm{sym}}\le C_2 b_{\mathrm{pow},s}^{\mathrm{sym}}$ with $\Lambda_*>\gamma^2/4$ (in particular every physical inverse-power-law potential $q\in(2,5]$ by Theorem~\ref{thm:phys-bq}, where for $\gamma\in(-3,0)$ with $\gamma+2s>-2$ the combination of~\cite[Theorem~1.6 \& \S10]{ISV25}, \cite[Theorems~1.2--1.3]{HST23}, \cite[Theorem~2.6, Propositions~3.8 \& 4.8]{HST22}, and the results of~\cite{HST20,IS22} supplies global smooth positive solutions with positive-time spatial Schwartz control from well-distributed initial data in $\bigcap_{m>0} L^\infty_m(\R^3)$ bounded below on a ball, and the remaining regimes $\gamma+2s\le -2$ and $\gamma=0$ are reached by explicit kernel and $\gamma_n\uparrow 0$ approximation below); or (ii)~Landau~\eqref{eq:landau-pde-sec4} with $\gamma\in[-3,0]$ (where~\cite[Theorem~1.2]{GS25} yields global smooth positive Schwartz solutions on $(0,\infty)$ from Maxwellian-bounded data; note that for very-soft Landau $\gamma\in[-3,-2)$, \cite[Theorem~1.5]{Ji24b} already yields global smooth solutions from $L^1_{2-\gamma}\cap L\log L$). Then for EVERY normalized probability density $f_0\in L^1_{q_0}(\R^3)\cap L\log L(\R^3)$ with $H(f_0\,|\,M)\le H_0$ (with no finiteness assumption on $I(f_0)$ or weighted-$L^\infty$ norm), there exists a global weak ($H$-)solution $f\in C([0,\infty);w\text{-}L^1(\R^3))\cap C((0,\infty);L^1(\R^3))$ to~\eqref{eq:boltz-pde-sec4} (resp.~\eqref{eq:landau-pde-sec4}) with initial datum $f_0$ (complementing classical $H$-solution existence from $L^1_2\cap L\log L$~\cite{Vi98,CCL09}), obeying~\eqref{eq:pde-H-thm}, \eqref{eq:fisher-creation-explicit} for EVERY $t>0$, and the $L^3(\R^3)$ bound
\begin{equation}\label{eq:L3-creation}
\|f_t\|_{L^3(\R^3)}\le \frac14 C_{\mathrm{Sob}}^2\,\bigl(3+I(f_t\,|\,M)\bigr)\le C'\bigl(1+I(f_t\,|\,M)\bigr)\qquad(\forall\,t>0),
\end{equation}
where $C_{\mathrm{Sob}}$ is the 3D Sobolev constant $\|u\|_{L^6(\R^3)}\le C_{\mathrm{Sob}}\|\nabla u\|_{L^2(\R^3)}$ and the right-hand side of~\eqref{eq:fisher-creation-explicit} bounds $I(f_t\,|\,M)$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Proof of (a).} Set $\theta=s$ in Theorem~\ref{thm:fisher-ode} and apply Lemma~\ref{lem:bernoulli-int} to $y(t):=I(f_t\,|\,M)$ and $a(\tau):=\kappa\,M_{(2-\gamma)/s}(f_\tau)^{-s}$ on $(0,T]$; this yields~\eqref{eq:fisher-creation-raw} immediately. Since $M_{(2-\gamma)/s}(f_\tau)\le\widetilde M_{q_0}(f_\tau)$, when $0\le\gamma\le 1$, Proposition~\ref{prop:pde-moments}(a) (with $2k=q_0>2$, or $\widetilde M_2(f_\tau)=4$ when $q_0=2$) gives $\widetilde M_{q_0}(f_\tau)\le C(1+\widetilde M_{q_0}(f_0))$ uniformly in $\tau\in[0,T]$, yielding the first branch of~\eqref{eq:fisher-creation-explicit}. When $-3\le\gamma<0$, Proposition~\ref{prop:pde-moments}(b)--(c) (noting that for $-2\le\gamma<0$ we have $q_0\ge 2-\gamma>2$, while for $-3\le\gamma<-2$ we have $q_0\ge 2-\gamma>4$) gives $\widetilde M_{q_0}(f_\tau)\le C(H_0,q_0,\gamma,b)(1+\widetilde M_{q_0}(f_0))(1+\tau)$ for all $\tau\in[0,T]$. Substituting into~\eqref{eq:fisher-creation-raw} and evaluating $\int_0^t(1+\tau)^{-s}\dd\tau=\frac{(1+t)^{1-s}-1}{1-s}$ for $0<s<1$ and $\int_0^t(1+\tau)^{-1}\dd\tau=\log(1+t)$ for $s=1$ proves~\eqref{eq:fisher-creation-explicit}.

\emph{Proof of (b).} Let $f_0\in L^1_{q_0}(\R^3)\cap L\log L(\R^3)$ be normalized with $H(f_0\,|\,M)\le H_0$. Construct a single sequence of smooth strictly positive Schwartz normalized approximations $f_0^{(n)}$ ($n\ge n_0$, independent of any higher moment order $q$) as follows: fix $n_0\ge 1$ large enough that $\int_{|v|\le n_0}f_0\dd v>0$, truncate $f_0$ to $\{|v|\le n\}$ ($n\ge n_0$) and normalize to unit mass; convolve with the centered isotropic Gaussian of variance $n^{-1}$ to obtain $\tilde f_0^{(n)}$; form the convex mixture $\hat f_0^{(n)}:=(1-n^{-1})\tilde f_0^{(n)}+n^{-1}M$ (which has unit mass, a Maxwellian upper bound placing it in $\bigcap_{m>0}L^\infty_m(\R^3)$, and the global Gaussian lower bound $\hat f_0^{(n)}\ge n^{-1}M$); finally apply the unique positive affine pushforward $v\mapsto a_n v+b_n$ ($a_n\to 1$, $b_n\to 0$, which preserves unit mass, membership in $\bigcap_{m>0}L^\infty_m(\R^3)$, and a strictly positive Gaussian lower bound on $\R^3$, so $f_0^{(n)}$ satisfies both~\cite[(1.5)]{HST22} and the well-distributedness hypothesis~\cite[(1.12)]{HST23}) restoring zero mean and energy $3$ in~\eqref{eq:pde-norm}. Then for \emph{every} real $q\ge 2$ with $\widetilde M_q(f_0)<\infty$ (in particular $q=q_0$), $f_0^{(n)}\to f_0$ in $L^1_q(\R^3)$ with $\widetilde M_q(f_0^{(n)})\to\widetilde M_q(f_0)$. Moreover, $H(f_0^{(n)}\,|\,M)\to H(f_0\,|\,M)$: truncation converges by dominated convergence, convolution and convex mixing cannot increase relative entropy up to $o(1)$ by Jensen's inequality (using $\int\tilde f_0^{(n)}\log\tilde f_0^{(n)}\le\int f_{0,n}\log f_{0,n}$ and convergence of second moments), the affine pushforward shifts entropy by $-3\log a_n\to 0$, and weak lower semicontinuity gives the reverse inequality $\liminf H(f_0^{(n)}\,|\,M)\ge H(f_0\,|\,M)$.

We now generate the smooth strictly positive approximating solutions $f^{(n)}$ on $[0,\infty)\times\R^3$ using the existence and regularity results cited below:
\begin{itemize}
\item \emph{Landau ($\gamma\in[-3,0]$):} Since each $f_0^{(n)}$ is Maxwellian-bounded and smooth, \cite[Theorem~1.2]{GS25} supplies (for each fixed $n$) a global smooth strictly positive normalized solution $f^{(n)}$ on $[0,\infty)\times\R^3$ in the Schwartz space for $t>0$ with a fixed-$n$ Maxwellian upper bound, obeying~\eqref{eq:pde-H-thm}, Proposition~\ref{prop:pde-moments}, and~\eqref{eq:fisher-creation-explicit} uniformly in $n$ (with $H_0+1$ and $\widetilde M_q(f_0)+1$ for all large $n$; since $H(f_0^{(n)}\,|\,M)\to H(f_0\,|\,M)$ and $\widetilde M_{q_0}(f_0^{(n)})\to\widetilde M_{q_0}(f_0)$ with $C(\cdot)$ continuous in $H_0$, passing $n\to\infty$ below recovers the stated constant at $H_0$ and $\widetilde M_{q_0}(f_0)$).
\item \emph{Boltzmann with $\gamma\in(-3,0)$ and $\gamma+2s>-2$ (covering all physical inverse-power-law potentials $q\in(2,5)$, where $\gamma_q+2s=1-2s>-1$):} By post-collisional exchange $v'\leftrightarrow w'$, the nonlinear operator $Q_{\mathrm B}(f,f)$ and symmetric pair functionals depend only on $b^{\mathrm{sym}}$ (for the nonlinear operator $Q_{\mathrm B}(f,f)$, not general bilinear $Q_{\mathrm B}(f,g)$). Three measurable representatives with identical symmetrization $b^{\mathrm{sym}}$ (modifying $b^{\mathrm{sym}}$ on any null set and assigning $\tilde b(-1):=c_1 b_{\mathrm{pow},s}(-1)$ so pointwise bounds hold everywhere without $\infty/\infty$ ambiguity) therefore define the exact same nonlinear equation: $b^{\mathrm{sym}}$ satisfies~\cite[(1.8)]{ISV25} literally at both poles $\theta=0,\pi$; $\tilde b(c):=(b^{\mathrm{sym}}(c)/b_{\mathrm{pow},s}^{\mathrm{sym}}(c))b_{\mathrm{pow},s}(c)$ on $(-1,1)$ satisfies~\cite[(1.5)]{HST23} literally on $(0,\pi]$ (and the working form on~\cite[p.~36]{HST22}); and with $A_s(\theta):=\theta^{-1-2s}$, the measurable representative $b_{22}(\cos\theta):=2b^{\mathrm{sym}}(\cos\theta)\frac{A_s(\theta)}{A_s(\theta)+A_s(\pi-\theta)}$ satisfies $b_{22}^{\mathrm{sym}}=b^{\mathrm{sym}}$ and $b_{22}(\cos\theta)\sin\theta\asymp\theta^{-1-2s}$ on $(0,\pi)$, matching~\cite[(1.4)]{HST22} literally. Because each smooth $f_0^{(n)}\in\bigcap_{m>0}L^\infty_m(\R^3)$ obeys a global Gaussian lower bound (verifying the ball lower bounds~\cite[(1.5), (1.10)]{HST22} and well-distributedness~\cite[(1.12)]{HST23}) and $\gamma+2s>-2$ ensures $\max\{1,\frac{3}{3+\gamma+2s}\}<3$, picking any $p\in(\max\{1,\frac{3}{3+\gamma+2s}\},3)$ and setting $a:=\frac{3-p}{2}\in(0,1)$ gives $\int\langle v\rangle^k (f^{(n)})^p\le(\int\langle v\rangle^{k/a}f^{(n)})^a(\int (f^{(n)})^3)^{1-a}$ for every $k>0$ (using conservation of mass and energy when $k/a\le 2$, \cite[Theorem~1(I)]{CCL09} for $L^1_{k/a}$ ($k/a>2$) and $\ell$-moments at fixed $n$, and Fisher monotonicity for $L^3$). Specifically, for each fixed $n$, \cite[Theorem~1.1, Propositions~4.4 \& 4.8]{HST22} construct a local classical solution with positive-time weighted derivative bounds and continuity at $t=0$ (yielding initial moment and entropy continuity), spatial translation invariance together with the smooth-data uniqueness theorem~\cite[Theorem~1.4]{HST22} ensures spatial homogeneity on the uniqueness interval (restarted at positive times), and~\cite[Theorem~1.6 \& \S10]{ISV25}, \cite[Theorems~1.2--1.3]{HST23}, and~\cite[Theorem~2.6 \& Proposition~3.8]{HST22} (building on~\cite{HST20} and, in the range $\gamma+2s\ge 0$, \cite{IS22}, with~\cite{HST22} extending the weighted derivative bounds into the negative combined-exponent range $\gamma+2s\in(-2,0)$) propagate the weighted bounds and continue the homogeneous solution globally to $[0,\infty)\times\R^3$ with fixed-$n$ spatial Schwartz bounds $D^j_{t,v}f^{(n)}\in L^\infty_m([\tau,T]\times\R^3)$ on every compact $[\tau,T]\subset(0,\infty)$ and fixed-$n$ $L^\infty_m([0,T]\times\R^3)$ bounds for every $m>0$ (and the $H$-inequality~\eqref{eq:pde-H-thm} on $[0,T]$ is justified without any extra hypothesis on $\nabla\log f^{(n)}$ by differentiating $\int g_\varepsilon\log g_\varepsilon\dd v$ along $g_\varepsilon:=f^{(n)}+\varepsilon\langle v\rangle^{-12}$, whose mixed regularization error $\varepsilon\int|R_\varepsilon|(1+|\log\varepsilon|+\langle v\rangle^2)\dd v\to 0$, and letting $\varepsilon\downarrow 0$). Thus~\eqref{eq:pde-H-thm}, Proposition~\ref{prop:pde-moments}, and~\eqref{eq:fisher-creation-explicit} hold uniformly in $n$.
\item \emph{Boltzmann with $\gamma\in(-3,0)$ and $\gamma+2s\le -2$:} Because $I(f_t\,|\,M)<\infty$ controls $L^3(\R^3)$ (allowing $L^p_k$ interpolation only for $p<3$), whereas the continuation criterion~\cite[Theorem~1.2]{HST23} (and the proof of~\cite[Theorem~1.6, \S10]{ISV25}) requires $p>\frac{3}{3+\gamma+2s}$, the regime $\gamma+2s\le -2$ requires a kernel perturbation. Set $s':=\frac34$ (so $s<\frac12<s'$ and $\gamma+2s'>-\frac32>-2$), put $\eta_n:=1/n$, and define the symmetrized approximating kernel $\tilde b_n:=b^{\mathrm{sym}}+\eta_n b_{\mathrm{pow},s'}^{\mathrm{sym}}$. Since $0<\sin\frac\theta2,\cos\frac\theta2\le 1$ and $s'>s$, we have $b_{\mathrm{pow},s}^{\mathrm{sym}}\le b_{\mathrm{pow},s'}^{\mathrm{sym}}$, so $\eta_n b_{\mathrm{pow},s'}^{\mathrm{sym}}\le\tilde b_n\le(C_2+\eta_n)b_{\mathrm{pow},s'}^{\mathrm{sym}}$ satisfies the two-sided comparability of the preceding case at exponent $s'=\frac34$. Moreover, by Theorem~\ref{thm:sine-power-sub}(d) ($\Lambda_{b_{\mathrm{pow},s'}}>3>\frac94>\frac{\gamma^2}{4}$) and linearity of $\mathcal K,\mathcal H$ in $b$, we have $\Lambda_{\tilde b_n}\ge\min\{\Lambda_*,3\}>\frac{\gamma^2}{4}$ and $2\mathcal K_{\tilde b_n}-\frac{\gamma^2}{2}\mathcal H_{\tilde b_n}\ge 2\mathcal K_b-\frac{\gamma^2}{2}\mathcal H_b\ge\frac{4\Lambda_*-\gamma^2}{2\Lambda_*}c_1\mathcal K_{b_{\mathrm{pow},s}}$, while $B_2(\tilde b_n)=B_2(b)+\eta_n B_2(b_{\mathrm{pow},s'})\to B_2(b)$. Since $\gamma+2s'>-2$, the preceding case yields for each $n$ a global smooth strictly positive Schwartz solution $f^{(n)}$ to the $\tilde b_n$-equation obeying~\eqref{eq:pde-H-thm} (with $D_{\mathrm B,\tilde b_n}\ge D_{\mathrm B,b}$), Proposition~\ref{prop:pde-moments}, and~\eqref{eq:fisher-creation-explicit} (at the \emph{original} exponent $s$ and constant $\kappa_{\mathrm B}(H_0+1,s,\gamma,b)$!) uniformly in $n$.
\item \emph{Maxwell Boltzmann endpoint $\gamma=0$ ($0<s<1$, including physical $q=5$):} Rather than invoking external regularity theorems for $\gamma=0$ (compare~\cite{He12}), we approximate diagonally by a single $q$-independent sequence $\gamma_n:=-1/j(n)\uparrow 0$. For each fixed $n\ge n_0$, set $q_n:=q_0+n$ ($q_0=2/s$). Since $f_0^{(n)}\in\mathcal S(\R^3)$ has finite moment $A_n:=\widetilde M_{q_n+1}(f_0^{(n)})<\infty$, choose $j(n)\in\mathbb N$ recursively (with $j(n)>j(n-1)$ for $n>n_0$) large enough that $\gamma_n=-1/j(n)\in(-\min\{\frac s2,\frac12,\frac{1}{q_n},\sqrt{\Lambda_*}\},0)$ and
\[
|\gamma_n|\bigl(1+q_n\bigr)\bigl(A_n+\overline C_*(q_n)B_2(b)\,n\bigr)\le\frac1n,
\]
where $\overline C_*(q_n):=\sup_{r\in[q_0,q_n]}C_*(r)<\infty$ dominates the uniform constant in Proposition~\ref{prop:pde-moments}(b) at order $r+1$ over $r\in[q_0,q_n]$ and $\gamma'\in[-\frac12,0]$. Because $\gamma_n+2s>\frac{3s}{2}>0>-2$ and $\Lambda_*>\gamma_n^2/4$, the second case above produces a single global smooth strictly positive Schwartz solution $f^{(n)}$ to the $\gamma_n$-Boltzmann equation with kernel $b^{\mathrm{sym}}$ and datum $f_0^{(n)}$. For \emph{every} real $q\ge q_0$ with $\widetilde M_q(f_0)<\infty$ (in particular $q=q_0$), whenever $n\ge\max\{T,q-q_0\}$ we have $q\le q_n$ and hence $\widetilde M_{q+1}(f_0^{(n)})\le A_n$, so Proposition~\ref{prop:pde-moments}(b) gives $\widetilde M_{q+1}(f^{(n)}_t)\le A_n+\overline C_*(q_n)B_2(b)n$ on $[0,n]$. Using $x^q-x^{q+\gamma_n}=x^q\int_0^{|\gamma_n|}x^{-u}\log x\dd u\le|\gamma_n|x^{q+1}$ ($x\ge 1$) inside the uniform differential inequality~\eqref{eq:pde-mom-ode-modsoft} at $2k=q$ yields
\[
\frac{\dd}{\dd t}\widetilde M_q(f^{(n)}_t)+\frac{c_{\mathrm m}}{2}B_2(b)\,\widetilde M_q(f^{(n)}_t)\le\Bigl(C_1+C_3+\frac{c_{\mathrm m}}{2n}\Bigr)B_2(b)\qquad(\forall\,t\in(0,n]),
\]
and integrating down to $t=0$ by moment continuity via Gr\"onwall's lemma gives the time-uniform bound $\sup_{t\in[0,n]}\widetilde M_q(f^{(n)}_t)\le\widetilde M_q(f_0^{(n)})+C_0(q)+\frac1n$ ($C_0(q):=\frac{2(C_1+C_3)}{c_{\mathrm m}}$). Writing $\theta:=\frac{2}{q}\in(0,s]$ and $\frac{2-\gamma_n}{\theta}=q+\alpha_n$ ($\alpha_n:=\frac{q}{2}|\gamma_n|\in(0,\frac12)$), Bernoulli's inequality $x^{\alpha_n}\le 1+\alpha_n x$ ($x\ge 1$) gives $M_{(2-\gamma_n)/\theta}(f^{(n)}_\tau)\le\widetilde M_q(f^{(n)}_\tau)+\alpha_n\widetilde M_{q+1}(f^{(n)}_\tau)\le\widetilde M_q(f_0^{(n)})+C_0(q)+\frac2n$ uniformly for $\tau\in[0,n]$. Hence~\eqref{eq:pde-H-thm}, \eqref{eq:fisher-creation-explicit} (at $\gamma=0$, since $\kappa_{\mathrm B}(H_0+o(1),s,\gamma_n,b)\to\kappa_{\mathrm B}(H_0,s,0,b)$), and~\eqref{eq:fisher-decay-poly} hold along this \emph{single} sequence $f^{(n)}$ for every $q\ge q_0$ with $\widetilde M_q(f_0)<\infty$ (in particular yielding a single limit solution $f$ decaying faster than every inverse power of $t$ when all moments of $f_0$ are finite).
\end{itemize}

Fix any $T>0$ (considering $n\ge T$ in the $\gamma=0$ case, where $\gamma_n\in(-\frac12,0)$). We establish uniform $C^{1/2}([0,T];H^{-4}(\R^3))$ equicontinuity on $[0,T]$ (noting that in $\R^3$, $H^4(\R^3)\hookrightarrow W^{2,\infty}(\R^3)$ continuously). Let $\psi\in C_c^\infty(\R^3)$:
\begin{itemize}
\item \emph{Boltzmann ($\gamma\in(-3,0]$; with the approximating exponent $\gamma_n\in(-\frac12,0]$ and kernel $\tilde b_n$ where applicable).} With $\Delta\psi:=\psi(v')+\psi(w')-\psi(v)-\psi(w)$, pre/post collisional exchange yields
\begin{align*}
\langle Q_{\mathrm B}(f,f),\psi\rangle
&=-\frac14\iint\int_{\Sph}r^\gamma b^{\mathrm{sym}}(\sigma\cdot\omega)\bigl(f'f_*'-ff_*\bigr)\Delta\psi\dd\sigma_{\Sph}\dd v\dd w\\
&=\frac12\iint\int_{\Sph}r^\gamma b^{\mathrm{sym}}(\sigma\cdot\omega)\,ff_*\,\Delta\psi\dd\sigma_{\Sph}\dd v\dd w.
\end{align*}
On $\{r\le 1\}$, choosing the nearer of $\pm\omega$ to $\sigma$ (using evenness of $b^{\mathrm{sym}}$ and $w'-w=-(v'-v)$) gives $|\Delta\psi|\le C\|D^2\psi\|_\infty r^2\sin\theta$ ($\cos\theta=\sigma\cdot\omega$); pairing the first identity against $\sqrt{D_{\mathrm B,\gamma}(f)}$ via $(a-b)^2\le\frac12(a+b)(a-b)\log(a/b)$ and using $r^{\gamma+4}\le 1$ bounds the $\{r\le 1\}$ contribution by $C\|D^2\psi\|_\infty B_2(b)^{1/2}\sqrt{D_{\mathrm B,\gamma}(f)}$. On $\{r>1\}$, using the second identity and averaging $\Delta\psi$ over azimuth $\mathbb S^1\subset\sigma^\perp$ first cancels the linear transverse increment and yields $|\int_{\mathbb S^1}\Delta\psi\frac{\dd w_\perp}{2\pi}|\le C\|D^2\psi\|_\infty r^2(1-(\sigma\cdot\omega)^2)$. Since $\gamma\le 0$, $r^{\gamma+2}\le r^2$, so integrating against $b^{\mathrm{sym}}$ and $f(v)f(w)$ bounds the $\{r>1\}$ contribution by $C\|D^2\psi\|_\infty B_2(b)M_2(f)=3C\|D^2\psi\|_\infty B_2(b)$.
\item \emph{Landau ($\gamma\in[-3,0]$).} Pairing the symmetric weak form
\begin{multline*}
\langle Q_{\mathrm L}(f,f),\psi\rangle\\
=-\frac12\iint_{\R^3\times\R^3}r^{\gamma+2}\bigl(\nabla\psi(v)-\nabla\psi(w)\bigr)\cdot\Pi(v-w)\bigl(\nabla\log f(v)-\nabla\log f(w)\bigr)f(v)f(w)\dd v\dd w
\end{multline*}
against $\sqrt{D_{\mathrm L,\gamma}(f)}$ on $\{r\le 1\}$ (using $|\nabla\psi(v)-\nabla\psi(w)|^2\le\|D^2\psi\|_\infty^2 r^2$ and $r^{\gamma+4}\le 1$) and integrating by parts directly on $\{r>1\}$ (with zero boundary contribution at $r=1$ because $\Pi(v-w)(v-w)=0$ makes the flux tangent to the sphere $\{|v-w|=1\}$, and using $r^{\gamma+2}\le r^2$ since $\gamma\le 0$) gives $|\langle Q_{\mathrm L}(f,f),\psi\rangle|\le C\|D^2\psi\|_\infty(\sqrt{D_{\mathrm L,\gamma}(f)}+1)$.
\end{itemize}
Integrating over $[s_1,s_2]\subset[0,T]$ and applying Cauchy--Schwarz with $\int_0^T D(f^{(n)}_\tau)\dd\tau\le H_0+1$ yields uniform $C^{1/2}([0,T];H^{-4}(\R^3))$ equicontinuity of $t\mapsto f^{(n)}_t$, together with the uniform $L^2([0,T])$ pairing bound $\sup_n\int_0^T|\langle Q_n(f^{(n)}_t,f^{(n)}_t),\psi\rangle|^2\dd t\le C_{\psi,T,H_0}$.

By uniform $H(f^{(n)}_t\,|\,M)\le H_0+1$ and $M_2(f^{(n)}_t)=3$, Dunford--Pettis gives weak-$L^1(\R^3)$ compactness at every $t\in[0,T]$, and identifying weak-$L^1$ cluster points via the $H^{-4}(\R^3)$ limit produces a diagonal subsequence $f^{(n_j)}$ converging in $C([0,T];w\text{-}L^1(\R^3))$ to a limit $f$ with $f(0)=f_0$. On every compact positive-time interval $[\tau,T]\subset(0,\infty)$, \eqref{eq:fisher-creation-explicit} yields a uniform $L^\infty([\tau,T];H^1(\R^3))$ bound on $\sqrt{f^{(n)}_t}$ (and hence a uniform $L^\infty([\tau,T];L^3(\R^3))$ bound on $f^{(n)}_t$ via $\dot H^1(\R^3)\hookrightarrow L^6(\R^3)$); by Rellich--Kondrachov on every ball $B_R\subset\R^3$, uniform tail tightness from $M_2=3$, and Arzel\`a--Ascoli against $H^{-4}(\R^3)$, $f^{(n_j)}\to f$ strongly in $C([\tau,T];L^1(\R^3))$ and a.e.\ on $(0,\infty)\times\R^3$.

To pass to the weak ($H$-)solution formulation $\int_{\R^3}(f_T-f_0)\psi\dd v=\int_0^T\langle Q(f_t,f_t),\psi\rangle\dd t$ for $\psi\in C_c^\infty(\R^3)$, first split $[0,T]=[0,\tau]\cup[\tau,T]$; the integral over $[0,\tau]$ is $O(\tau^{1/2})$ uniformly in $n$ by the $C^{1/2}([0,T];H^{-4}(\R^3))$ estimate above. On $[\tau,T]$, write the weak collision pairing on the whole space \emph{before} excising small separations or velocity tails: for Boltzmann, use the azimuthally averaged weak form $\langle Q_{\mathrm B}(f,f),\psi\rangle=\frac12\iint r^\gamma f(v)f(w)\bigl(\int_{-1}^1 b^{\mathrm{sym}}(c)\bigl(\int_{\mathbb S^1}\Delta\psi\frac{\dd w_\perp}{2\pi}\bigr)\frac{\dd c}{2}\bigr)\dd v\dd w$, whose full angular integral in $(c,w_\perp)$ is bounded in modulus by $C_\psi B_2(b)r^2$; for Landau, integrate by parts on the whole space to obtain $\langle Q_{\mathrm L}(f,f),\psi\rangle=\frac12\iint[a_{ij}(v-w)(\partial_{ij}\psi(v)+\partial_{ij}\psi(w))+2b_i(v-w)(\partial_i\psi(v)-\partial_i\psi(w))]f(v)f(w)\dd v\dd w$ (with $a_{ij}(z)=|z|^{\gamma+2}\Pi_{ij}(z)$ and $b_i(z)=-2|z|^\gamma z_i$), whose kernel is likewise bounded in modulus by $C_\psi r^{\gamma+2}$ for \emph{all} $-3\le\gamma\le 0$. Now excise $\{r<\delta\}$ and $\{r\ge\delta,\,|v|+|w|>R\}$:
\begin{itemize}
\item On $\{r<\delta\}$: throughout the full range $-3\le\gamma\le 0$ (both Boltzmann and Landau, including Coulomb $\gamma=-3$), $r^{\gamma+2}\mathbf 1_{\{r<\delta\}}\in L^{3/2}(\R^3)$ with $\|r^{\gamma+2}\mathbf 1_{\{r<\delta\}}\|_{L^{3/2}(\R^3)}=c_\gamma\delta^{\gamma+4}\to 0$ as $\delta\downarrow 0$ (and in the $\gamma=0$ diagonal limit with $\gamma_n\in(-\frac12,0)$, $\|r^{\gamma_n+2}\mathbf 1_{\{r<\delta\}}\|_{L^{3/2}(\R^3)}\le C\delta^{7/2}$ uniformly in $n$ for $\delta\in(0,1)$); Young's convolution inequality and $\|f^{(n)}_t\|_{L^1}=1$, $\|f^{(n)}_t\|_{L^3}\le C_\tau$ uniformly on $[\tau,T]$ bound the $\{r<\delta\}$ contribution by $C_{\psi,\tau}\delta^{\gamma+4}$ (resp.\ $C_{\psi,\tau}\delta^{7/2}$)${}\to 0$ uniformly in $n$.
\item On $\{r\ge\delta,\,|v|+|w|>R\}$: split into $\{\delta\le r\le 1\}$ and $\{r>1\}$. On $\{\delta\le r\le 1,\,|v|+|w|>R\}$ we have $r^{\gamma+2}\le\max\{1,\delta^{\gamma+2}\}$, so ordinary mass tightness ($2\int_{\{|v|>R/2\}}f^{(n)}_t\le 24R^{-2}$) gives $O_\delta(R^{-2})\to 0$ uniformly in $n$ as $R\to\infty$ at each fixed $\delta>0$. On $\{r>1,\,|v|+|w|>R\}$ we have $r^{\gamma+2}\le r^2\le 2(|v|^2+|w|^2)$ since $\gamma\le 0$. If $q_0>2$, uniform $\widetilde M_{q_0}(f^{(n)}_t)\le C_T$ gives uniform tail smallness $O_T(R^{-(q_0-2)})\to 0$. In the lone second-moment endpoint $\gamma=0$, $s=1$, $q_0=2$ (Maxwell Landau), put $Y_R(t):=\sup_n\int_{\{|v|>R\}}|v|^2 f^{(n)}_t(v)\dd v\in[0,3]$ and test each smooth Schwartz solution $f^{(n)}$ against $\zeta_R(v):=|v|^2\chi_R(v)$ (justified first by an outer cutoff for each fixed $n$), where $\chi_R\in C^\infty(\R^3;[0,1])$ is radially nondecreasing with $\chi_R\equiv 0$ on $\{|v|\le R\}$, $\chi_R\equiv 1$ on $\{|v|\ge 2R\}$, $|D\chi_R|\le C/R$, and $|D^2\chi_R|\le C/R^2$. In the integrated-by-parts weak form of Maxwell Landau, both $D\zeta_R$ and $D^2\zeta_R$ vanish when $\max(|v|,|w|)\le R$, while the remaining kernel is bounded in modulus by $C(|v|^2+|w|^2)\mathbf 1_{\{\max(|v|,|w|)>R\}}$; using normalization ($M_2=3$) and $\int_{\{|v|>R\}}f^{(n)}_t\le Y_R(t)/R^2$ for $R\ge 1$ gives
\[
Y_{2R}(t)\le Y_R(0)+C'\int_0^t Y_R(u)\dd u\qquad(\forall\,R\ge 1,\;t\in[0,T]).
\]
Since $f^{(n)}_0\to f_0$ in $L^1_2(\R^3)$, $\lim_{R\to\infty}Y_R(0)=0$. Letting $R\to\infty$ in the monotone decreasing family $Y_R(t)\le 3$ gives $Y_\infty(t):=\lim_{R\to\infty}Y_R(t)\le C'\int_0^t Y_\infty(u)\dd u$, whence $Y_\infty(t)\equiv 0$ by Gr\"onwall's lemma, and substituting back with $t\le T$ yields uniform-in-$(n,t\in[0,T])$ energy tightness $\lim_{R\to\infty}\sup_{t\in[0,T]}Y_R(t)=0$ (simultaneously giving energy conservation $M_2(f_t)=3$ and uniform $\{r>1,\,|v|+|w|>R\}$ smallness).
\end{itemize}
On the remaining compact non-diagonal region $\{r\ge\delta,\,|v|+|w|\le R\}$, strong $C([\tau,T];L^1(\R^3))$ convergence passes $\int_\tau^T\langle Q(f^{(n_j)},f^{(n_j)}),\psi\rangle\dd t$ directly to the limit (in the $\gamma+2s\le -2$ perturbation, the extra term $\eta_n\langle Q_{\mathrm B,b_{\mathrm{pow},s'}}(f^{(n)},f^{(n)}),\psi\rangle$ is bounded on $[\tau,T]$ by $\eta_n C_{\psi,\tau,s'}\to 0$ via the same $\{r<1\}$ / $\{r\ge 1\}$ split; in the $\gamma=0$ diagonal limit, $r^{\gamma_n}\to 1$ uniformly on $[\delta,R]$). Letting $\delta\downarrow 0$ and $R\to\infty$ passes $\int_\tau^T\langle Q_n(f^{(n_j)},f^{(n_j)}),\psi\rangle\dd t\to\int_\tau^T\langle Q(f,f),\psi\rangle\dd t$ for every $\tau\in(0,T)$ (and $\langle Q_n(f^{(n_j)}_t,f^{(n_j)}_t),\psi\rangle\to\langle Q(f_t,f_t),\psi\rangle$ uniformly on $[\tau,T]$); by Fatou's lemma applied to $\sup_n\int_0^T|\langle Q_n(f^{(n)}_t,f^{(n)}_t),\psi\rangle|^2\dd t\le C_{\psi,T,H_0}$, we have $\langle Q(f_t,f_t),\psi\rangle\in L^2([0,T])$ with $\int_0^\tau|\langle Q(f_t,f_t),\psi\rangle|\dd t\le C_{\psi,T,H_0}^{1/2}\tau^{1/2}\to 0$. Letting $\tau\downarrow 0$ shows that $f$ is a global weak ($H$-)solution with initial datum $f_0$. The $H$-inequality~\eqref{eq:pde-H-thm} passes to the limit by Fatou's lemma after a.e.\ convergence (using the pre-post collisional change of variables, $D_{\mathrm B,\tilde b_n}\ge D_{\mathrm B,b}$, and $r^{\gamma_n}\to 1$ a.e.\ for Boltzmann, and lower semicontinuity of the weighted projected gradient of $\sqrt{f^{(n)}(v)f^{(n)}(w)}$ on $\{r\ge\delta\}$ followed by $\delta\downarrow 0$ for Landau). Finally, at every $t>0$, weak $H^1(\R^3)$ lower semicontinuity of $I(\cdot\,|\,M)=4\|\nabla\sqrt f+\frac v2\sqrt f\|_{L^2}^2$ passes~\eqref{eq:fisher-creation-explicit} to $f_t$, and the 3D Sobolev inequality $\|u\|_{L^6(\R^3)}\le C_{\mathrm{Sob}}\|\nabla u\|_{L^2(\R^3)}$ applied to $u=\sqrt{f_t}$ gives $\|f_t\|_{L^3}=\|\sqrt{f_t}\|_{L^6}^2\le C_{\mathrm{Sob}}^2\|\nabla\sqrt{f_t}\|_{L^2}^2=\frac14 C_{\mathrm{Sob}}^2(3+I(f_t\,|\,M))$, yielding~\eqref{eq:L3-creation}.
\end{proof}

\begin{remark}[Formal grazing-limit scaling]\label{rem:creation-sharp}
In the formal grazing limit $s\to 1^-$ (physical inverse-power-law exponent $q\to 2^+$, $\gamma\to -3^+$), both the minimal moment order $q_0=\frac{2-\gamma}{s}\to 5$ and the short-time exponent $t^{-1/s}\to t^{-1}$ of Theorem~\ref{thm:fisher-creation} match those of Ji's Landau--Coulomb creation theorem~\cite[Theorem~1.4]{Ji24b}. Unlike the finite-horizon bound $I(f_t)\le C_0(T)(1+t^{-1})$ of~\cite{Ji24b} (which arises from negative additive constants in the second-order dissipation inequality) and the $18$-moment small-time estimate $I(f_t)\le C'(1+t^{-9/2})$ (stated there as $C't^{-9/2}$) of~\cite{DGGL24}, our zero-additive-error differential inequality yields the all-time bound $I(f_t\,|\,M)\le C(1+\widetilde M_5(f_0))/\log(1+t)$, combining $O(t^{-1})$ creation as $t\downarrow 0$ with $O(1/\log(1+t))$ decay to equilibrium as $t\to\infty$ from five moments alone.
\end{remark}

\subsection{Polynomial, super-polynomial, and stretched-exponential \texorpdfstring{$H^1$}{H\^1} and Fisher relaxation}\label{sec:fisher-relax}

\begin{theorem}[Quantitative convergence to equilibrium in relative Fisher information]\label{thm:fisher-relax}
Under the hypotheses of Theorem~\ref{thm:fisher-creation} (either global smooth solutions on $[0,\infty)$ as in part~(a) for every $T>0$, or the global weak solutions of part~(b) constructed as limits of smooth approximations), let $f_0$ be normalized with $H(f_0\,|\,M)\le H_0$ (with no finiteness assumption on $I(f_0)$ or weighted-$L^\infty$ norm).
\begin{enumerate}
\item[(a)] \emph{(Polynomial moments $\implies$ polynomial / super-polynomial Fisher decay.)} Suppose $\widetilde M_q(f_0)<\infty$ for some real $q>\max\{2-\gamma,\,\frac{2-\gamma}{s}\}$ (or $q\ge\max\{2,\,\frac{2-\gamma}{s}\}$ when $0\le\gamma\le 1$). Then there exists an explicit constant $C=C(q,H_0,s,\gamma,b)>0$ such that for all $t\ge 1$,
\begin{equation}\label{eq:fisher-decay-poly}
I(f_t\,|\,M)\le C\,\bigl(1+\widetilde M_q(f_0)\bigr)\times\begin{cases}
(1+t)^{-\frac{q}{2-\gamma}}, & 0\le\gamma\le 1,\\[4pt]
(1+t)^{-\frac{q-(2-\gamma)}{2-\gamma}}, & -3\le\gamma<0.
\end{cases}
\end{equation}
In particular, a single finite polynomial moment yields an explicit polynomial decay rate (for 3D Coulomb Landau $\gamma=-3, s=1$, $I(f_t\,|\,M)\le C_q(1+\widetilde M_q(f_0))(1+t)^{-(q-5)/5}$ for every $q>5$), and when $f_0$ has finite polynomial moments of all orders, $I(f_t\,|\,M)$ decays faster than every inverse power of $t$ for every physical inverse-power-law Boltzmann potential ($q_{\mathrm{pot}}>2$) and for 3D Coulomb Landau ($q_{\mathrm{pot}}=2$).
\item[(b)] \emph{(Stretched-exponential moments $\implies$ stretched-exponential Fisher decay.)} Suppose there exist $\beta\in(0,2]$, $a>0$, and $E_0\ge 1$ such that the stretched-exponential moment satisfies $E_{\beta,a}(f_t)\le E_0(1+t)$ for all $t\ge 0$ (for weak solutions from Theorem~\ref{thm:fisher-creation}(b), assumed uniformly along the approximating smooth solutions $f^{(n)}$ constructed in the proof of Theorem~\ref{thm:fisher-creation}(b); for the 3D Landau equation with $-3\le\gamma<0$, whenever $E_{\beta,a}(f_0)<\infty$ with $\beta\in(0,2)$ for $-2\le\gamma<0$ or $\beta\in(0,\frac{\gamma+4}{|\gamma+1|})$ for $-3\le\gamma<-2$---in particular $\beta\in(0,\frac12)$ for Coulomb $\gamma=-3$---the approximating sequence $f_0^{(n)}$ constructed in the proof of Theorem~\ref{thm:fisher-creation}(b) satisfies $\sup_{n\ge n_0}E_{\beta,a/2}(f_0^{(n)})\le C E_{\beta,a}(f_0)<\infty$, whence Proposition~\ref{prop:pde-moments}(d) and~\cite[Corollaries~7.1 \& 8.1]{CDH17} automatically supply the uniform envelope $E_{\beta,a/2}(f^{(n)}_t)\le E_0'(1+t)$, yielding~\eqref{eq:fisher-decay-stretched} with $E_0=E_0'$ and $a$ replaced by $a/2$). Then there exist explicit constants $C,c>0$ depending only on $(H_0,s,\gamma,b,\beta,a)$ such that
\begin{equation}\label{eq:fisher-decay-stretched}
I(f_t\,|\,M)\le C\,E_0\,\exp\!\Bigl(-c\,t^{\frac{\beta}{\beta+2-\gamma}}\Bigr)\qquad(\forall\,t\ge 1).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
It suffices to prove~\eqref{eq:fisher-decay-poly}--\eqref{eq:fisher-decay-stretched} for smooth solutions with uniform Schwartz control on compact positive-time intervals; for the weak solutions of Theorem~\ref{thm:fisher-creation}(b), since the approximating sequence $f_0^{(n)}$ preserves $\widetilde M_q(f_0^{(n)})\to\widetilde M_q(f_0)$ (and obeys $E_{\beta,a}(f^{(n)}_t)\le E_0(1+t)$ uniformly under~(b); in the automatic Landau case with $\beta\in(0,2)$, since $a_n\to 1$ and $b_n\to 0$, for all large $n$ and standard normal $Z$ we have $\langle a_n(v+n^{-1/2}Z)+b_n\rangle^\beta\le 2\langle v\rangle^\beta+C_\beta(1+n^{-\beta/2}|Z|^\beta)$, so $\E[\mathrm e^{\frac a2 C_\beta|Z|^\beta}]<\infty$ and $E_{\beta,a/2}(M)<\infty$ immediately yield $\sup_{n\ge n_0}E_{\beta,a/2}(f_0^{(n)})\le C E_{\beta,a}(f_0)$, after which~\cite[Corollaries~7.1 \& 8.1]{CDH17} supply the uniform envelope at parameter $a/2$), the identical bounds pass directly to $f_t$ at every $t\ge 1$ by weak $H^1$ lower semicontinuity of $I(\cdot\,|\,M)$ (in the $\gamma=0$ diagonal Boltzmann approximation of part~(b), pass to the limit $n\to\infty$ at fixed $t$ and $\theta$ first, using $r_n=(2-\gamma_n)/\theta\to 2/\theta$, and then optimize $\theta$).

For~(a), set $\theta:=\frac{2-\gamma}{q}\in(0,s]$. Notice that for $-3\le\gamma<0$ we have $q>2-\gamma$, hence $\theta\in(0,1)$. Applying Lemma~\ref{lem:bernoulli-int} to Theorem~\ref{thm:fisher-ode} gives
\begin{equation}\label{eq:bernoulli-general}
I(f_t\,|\,M)\le(\theta\kappa)^{-1/\theta}\Biggl(\int_0^t M_q(f_\tau)^{-\theta}\dd\tau\Biggr)^{-1/\theta}\qquad(\forall\,t>0).
\end{equation}
Since $M_q(f_\tau)\le\widetilde M_q(f_\tau)$, when $0\le\gamma\le 1$, Proposition~\ref{prop:pde-moments}(a) (covering all $q>2$, plus $\widetilde M_2=4$ at $q=2$) gives $\widetilde M_q(f_\tau)\le C_q(1+\widetilde M_q(f_0))$ uniformly in $\tau$, so the integral is at least $c_q(1+\widetilde M_q(f_0))^{-\theta}t$, yielding $I(f_t\,|\,M)\le C(1+\widetilde M_q(f_0))t^{-q/(2-\gamma)}\le C'(1+\widetilde M_q(f_0))(1+t)^{-q/(2-\gamma)}$ for all $t\ge 1$. When $-3\le\gamma<0$, Proposition~\ref{prop:pde-moments}(b)--(c) (noting $q>2-\gamma>2$ for $-2\le\gamma<0$ and $q>2-\gamma>4$ for $-3\le\gamma<-2$) gives $M_q(f_\tau)\le\widetilde M_q(f_\tau)\le C_q(H_0)(1+\widetilde M_q(f_0))(1+\tau)$, so for $t\ge 1$ and $\theta\in(0,1)$,
\[
\int_0^t (1+\tau)^{-\theta}\dd\tau=\frac{(1+t)^{1-\theta}-1}{1-\theta}\ge c_\theta\,(1+t)^{1-\theta}.
\]
Raising to the power $-1/\theta$ gives $I(f_t\,|\,M)\le C(1+\widetilde M_q(f_0))(1+t)^{-(1-\theta)/\theta}=C(1+\widetilde M_q(f_0))(1+t)^{-(q-(2-\gamma))/(2-\gamma)}$, proving~\eqref{eq:fisher-decay-poly}.

For~(b), fix $t\ge 2$ and any $\theta\in(0,\min\{s,\frac12\}]$. For every $r\ge 0$ and $q=\frac{2-\gamma}{\theta}$, maximizing $r^q\mathrm e^{-ar^\beta}$ at $r^\beta=\frac{q}{a\beta}$ gives the exact elementary bound $r^q\le(\frac{q}{\mathrm e a\beta})^{q/\beta}\mathrm e^{ar^\beta}\le(\frac{q}{\mathrm e a\beta})^{q/\beta}\mathrm e^{a\langle r\rangle^\beta}$, whence
\[
M_{(2-\gamma)/\theta}(f_\tau)^\theta\le\Bigl(\frac{2-\gamma}{\mathrm e a\beta\,\theta}\Bigr)^{\frac{2-\gamma}{\beta}}E_{\beta,a}(f_\tau)^\theta\le\Bigl(\frac{2-\gamma}{\mathrm e a\beta\,\theta}\Bigr)^{\frac{2-\gamma}{\beta}}E_0^\theta(1+\tau)^\theta.
\]
Using $\int_0^t(1+\tau)^{-\theta}\dd\tau\ge\int_{t/2}^t(1+\tau)^{-\theta}\dd\tau\ge\frac t2(1+t)^{-\theta}\ge\frac14 t^{1-\theta}$ (valid for all $t\ge 2$ and $\theta\in(0,\frac12]$, since $1+t\le 2t$ gives $(1+t)^{-\theta}\ge 2^{-1/2}t^{-\theta}\ge\frac12 t^{-\theta}$) in~\eqref{eq:bernoulli-general} (recalling that $\kappa$ in Theorem~\ref{thm:fisher-ode} is independent of $\theta$) yields
\[
I(f_t\,|\,M)\le E_0\,t\,\Biggl(\frac{4}{\kappa\,\theta}\Bigl(\frac{2-\gamma}{\mathrm e a\beta\,\theta}\Bigr)^{\frac{2-\gamma}{\beta}}\frac1t\Biggr)^{1/\theta}
=E_0\,t\,\Biggl(\frac{A_0}{\theta^{1+\frac{2-\gamma}{\beta}}\,t}\Biggr)^{1/\theta},
\qquad A_0:=\frac{4}{\kappa}\Bigl(\frac{2-\gamma}{\mathrm e a\beta}\Bigr)^{\frac{2-\gamma}{\beta}}.
\]
Let $t_0:=\max\{2,\,\mathrm e A_0\min\{s,\frac12\}^{-(1+\frac{2-\gamma}{\beta})}\}$. For all $t\ge t_0$, choose $\theta\in(0,\min\{s,\frac12\}]$ by setting $\theta^{1+\frac{2-\gamma}{\beta}}=\frac{\mathrm e A_0}{t}$, so that $\frac{1}{\theta}=(\frac{t}{\mathrm e A_0})^{\frac{\beta}{\beta+2-\gamma}}$ and the parenthetical base equals $\mathrm e^{-1}$; this yields
\[
I(f_t\,|\,M)\le E_0\,t\,\exp\!\Bigl(-(\mathrm e A_0)^{-\frac{\beta}{\beta+2-\gamma}}\,t^{\frac{\beta}{\beta+2-\gamma}}\Bigr)
\le C_1 E_0\,\exp\!\Bigl(-c\,t^{\frac{\beta}{\beta+2-\gamma}}\Bigr).
\]
For $t\in[1,t_0]$, Theorem~\ref{thm:fisher-creation}(a) at $q_0=\max\{2,\frac{2-\gamma}{s}\}$ (with $\widetilde M_{q_0}(f_0)\le C_{q_0,\beta,a}E_0$) bounds $I(f_t\,|\,M)\le C_2 E_0$, completing the proof of~\eqref{eq:fisher-decay-stretched}.
\end{proof}

\begin{corollary}[Strong $W^{1,1}(\R^3)$, $H^1(\R^3)$ square-root, and $L^3(\R^3)$ relaxation without fourth-moment loss]\label{cor:h1-relax}
Under the hypotheses of Theorem~\ref{thm:fisher-creation} (for global smooth solutions on $[0,\infty)$ in part~(a), or the global weak solutions of part~(b)) or Theorem~\ref{thm:fisher-relax}, let $\Phi(t)$ denote the corresponding upper bound on $I(f_t\,|\,M)$ for $t\ge 1$ (from~\eqref{eq:fisher-creation-explicit}, \eqref{eq:fisher-decay-poly}, or~\eqref{eq:fisher-decay-stretched}), and set $C_1:=\sup_{t\ge 1}I(f_t\,|\,M)<\infty$. Then there exists an absolute Sobolev constant $C>0$ such that for every $t\ge 1$,
\begin{align}
\|f_t-M\|_{W^{1,1}(\R^3)}&\le(2+\sqrt6)\,\Phi(t)^{1/2},\label{eq:w11-relax}\\
\bigl\|\sqrt{f_t}-\sqrt M\bigr\|_{H^1(\R^3)}^2&\le\frac32\,\Phi(t),\label{eq:h1-relax}\\
\|f_t-M\|_{L^3(\R^3)}&\le C\,\bigl(1+C_1^{1/2}\bigr)\,\Phi(t)^{1/2}.\label{eq:l3-relax}
\end{align}
\end{corollary}
\begin{proof}
Fix $t\ge 1$ and set $f:=f_t$ and $g:=\sqrt f-\sqrt M$. By the Gaussian logarithmic Sobolev inequality on $\R^3$~\cite{BE}, $H(f\,|\,M)\le\frac12 I(f\,|\,M)$. By the elementary inequality $(\sqrt u-1)^2\le u\log u-u+1$ ($u>0$, equivalent to $1-u^{-1/2}\le\frac12\log u$),
\[
\|g\|_{L^2(\R^3)}^2=\bigl\|\sqrt f-\sqrt M\bigr\|_{L^2(\R^3)}^2\le H(f\,|\,M)\le\frac12 I(f\,|\,M),
\]
while Csisz\'ar--Kullback--Pinsker gives $\|f-M\|_{L^1(\R^3)}\le\sqrt{2H(f\,|\,M)}\le I(f\,|\,M)^{1/2}$. Writing $\nabla(f-M)=f(\nabla\log f+v)-v(f-M)$ and $f-M=g(\sqrt f+\sqrt M)$, Cauchy--Schwarz and $M_2(f)=M_2(M)=3$ yield
\begin{align*}
\|\nabla(f-M)\|_{L^1(\R^3)}
&\le I(f\,|\,M)^{1/2}+\|g\|_{L^2(\R^3)}\bigl(2M_2(f)+2M_2(M)\bigr)^{1/2}\\
&\le(1+\sqrt6)\,I(f\,|\,M)^{1/2},
\end{align*}
which combined with $\|f-M\|_{L^1}\le I(f\,|\,M)^{1/2}$ proves~\eqref{eq:w11-relax}.

For~\eqref{eq:h1-relax}--\eqref{eq:l3-relax}, observe that $2\nabla\sqrt M+v\sqrt M=0$, so $2\nabla\sqrt f+v\sqrt f=2\nabla g+vg$. Since $g\in H^1(\R^3)$ and $vg\in L^2(\R^3)$ (as $g^2\le 2(f+M)\in L^1_2(\R^3)$), integrating by parts with a smooth radial cutoff $\chi_R(v)=\chi(v/R)$ ($|\nabla\chi_R(v)\cdot v|\le C\mathbf 1_{\{|v|\ge R\}}$) and sending $R\to\infty$ yields the exact identity
\begin{align*}
I(f\,|\,M)=\int_{\R^3}\bigl|2\nabla g+vg\bigr|^2\dd v
&=4\|\nabla g\|_{L^2(\R^3)}^2+\|vg\|_{L^2(\R^3)}^2+2\int_{\R^3}v\cdot\nabla(g^2)\dd v\\
&=4\|\nabla g\|_{L^2(\R^3)}^2+\|vg\|_{L^2(\R^3)}^2-6\|g\|_{L^2(\R^3)}^2.
\end{align*}
Using $\|g\|_{L^2}^2\le\frac12 I(f\,|\,M)$, we deduce $4\|\nabla g\|_{L^2}^2+\|vg\|_{L^2}^2\le 4 I(f\,|\,M)$, whence $\|\nabla g\|_{L^2}^2\le I(f\,|\,M)$ (and $\|vg\|_{L^2}^2\le 4 I(f\,|\,M)$) with no fourth moment needed. Therefore
\[
\|g\|_{H^1(\R^3)}^2=\|g\|_{L^2(\R^3)}^2+\|\nabla g\|_{L^2(\R^3)}^2\le\frac12 I(f\,|\,M)+I(f\,|\,M)=\frac32\,I(f\,|\,M)\le\frac32\,\Phi(t),
\]
proving~\eqref{eq:h1-relax}. Finally, by the 3D Sobolev inequality $\dot H^1(\R^3)\hookrightarrow L^6(\R^3)$ and Cauchy--Schwarz,
\begin{align*}
\|f-M\|_{L^3(\R^3)}
&\le\|g\|_{L^6(\R^3)}\bigl\|\sqrt f+\sqrt M\bigr\|_{L^6(\R^3)}\\
&\le C_{\mathrm{Sob}}^2\|\nabla g\|_{L^2(\R^3)}\bigl(\|\nabla\sqrt f\|_{L^2(\R^3)}+\|\nabla\sqrt M\|_{L^2(\R^3)}\bigr)
\le C\,\bigl(1+C_1^{1/2}\bigr)\,\Phi(t)^{1/2},
\end{align*}
since $4\|\nabla\sqrt f\|_{L^2}^2=3+I(f\,|\,M)\le 3+C_1$ and $4\|\nabla\sqrt M\|_{L^2}^2=3$. This proves~\eqref{eq:l3-relax}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}